\documentclass[11pt,a4paper]{article}
\usepackage[a4paper,margin=23.5mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{needspace,enumitem,xurl}
\usepackage[noadjust]{cite}
\usepackage{microtype}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning}
\definecolor{PathInk}{HTML}{103E68}
\definecolor{GuideInk}{HTML}{344C61}
\definecolor{BallInk}{HTML}{B74713}
\definecolor{PaperInk}{HTML}{161A20}
\definecolor{MeshInk}{HTML}{377C88}
\definecolor{SheetInk}{HTML}{E4F2F2}
\definecolor{SeaInk}{HTML}{067F8C}
\definecolor{SeaMid}{HTML}{68BEC3}
\definecolor{SeaMist}{HTML}{C7E8E8}
\definecolor{SeaDeep}{HTML}{387E94}
\definecolor{WarmMist}{HTML}{FFE0BA}
\pgfdeclareradialshading{Qsphere}{\pgfqpoint{-10bp}{10bp}}{%
 color(0bp)=(white);color(7bp)=(SheetInk!80);
 color(15bp)=(SeaMist);color(21bp)=(SeaMid!78);
 color(24.3bp)=(SeaDeep!76);color(26bp)=(SeaDeep!76);color(50bp)=(SeaDeep!76)}
\pgfdeclarehorizontalshading{Qcone}{100bp}{%
 color(0bp)=(SeaDeep);color(25bp)=(SeaDeep!87);
 color(31bp)=(SeaMid!93);color(44bp)=(SeaMist);
 color(54bp)=(SeaMist!85);color(69bp)=(SeaMid!85);
 color(75bp)=(SeaDeep!90);color(100bp)=(SeaDeep!90)}
\pgfdeclareverticalshading{Qinner}{100bp}{%
 color(0bp)=(SheetInk);color(25bp)=(SheetInk!70);
 color(43bp)=(SeaMist);color(66bp)=(SeaMid!90);
 color(75bp)=(SeaDeep!67);color(100bp)=(SeaDeep!67)}
\usepackage{caption}
\usepackage[unicode,hidelinks,hyperfootnotes=false]{hyperref}
\usepackage{bookmark}
\setlist[enumerate]{label=\textup{(\arabic*)},leftmargin=2.3em,itemsep=2pt,topsep=3pt}
\numberwithin{equation}{section}
\newcommand{\step}[1]{\par\smallskip\Needspace{3\baselineskip}\noindent\textbf{#1}\enspace\ignorespaces}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{mainthm}[theorem]{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{claim}{Claim}[section]

\newtheorem{question}{Problem}
\theoremstyle{definition}
\newtheorem{introdef}{Definition}[section]
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\AddToHook{env/mainthm/before}{\Needspace{9\baselineskip}}
\AddToHook{env/lemma/before}{\Needspace{5\baselineskip}}
\AddToHook{env/proposition/before}{\Needspace{6\baselineskip}}
\AddToHook{env/corollary/before}{\Needspace{6\baselineskip}}
\AddToHook{env/definition/before}{\Needspace{4\baselineskip}}
\AddToHook{env/theorem/before}{\Needspace{6\baselineskip}}
\AddToHook{env/introdef/before}{\Needspace{4\baselineskip}}
\AddToHook{env/example/before}{\Needspace{5\baselineskip}}
\AddToHook{env/claim/before}{\Needspace{4\baselineskip}}
\AddToHook{env/question/before}{\Needspace{3\baselineskip}}
\AddToHook{env/proof/before}{\Needspace{3\baselineskip}}
\AddToHook{env/remark/before}{\Needspace{4\baselineskip}}
\makeatletter
\newcommand{\resultmark}[1]{%
  \bookmark[level=2,dest=\@currentHref]{Theorem \thetheorem\space #1}\ignorespaces}
\makeatother
\usepackage{fancyhdr}
\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}%
 {-3.2ex plus .65ex minus .2ex}{1.65ex plus .2ex}%
 {\normalfont\large\bfseries\color{PaperInk}}}
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}%
 {-2.7ex plus .5ex minus .2ex}{1.1ex plus .2ex}%
 {\normalfont\normalsize\bfseries\color{PaperInk}}}
\renewcommand{\@seccntformat}[1]{\csname the#1\endcsname\enspace}
\makeatother
\fancypagestyle{paper}{%
  \fancyhf{}
  \fancyhead[R]{\footnotesize\color{PaperInk}\textit{Removable sets for solid mappings}}
  \fancyfoot[C]{\small\thepage}
  \renewcommand{\headrulewidth}{.32pt}
  \renewcommand{\headrule}{\hbox to\headwidth{\color{GuideInk!52}\leaders\hrule height \headrulewidth\hfill}}}
\makeatletter
\renewcommand{\@maketitle}{%
  \newpage\null\vskip .65em%
  \begin{center}
    {\fontsize{18}{23}\selectfont\bfseries\color{PaperInk}\@title\par}
    \vskip 1.3em
    {\large\lineskip .5em%
      \begin{tabular}[t]{c}\@author\end{tabular}\par}
  \end{center}
  \par\vskip .95em}
\makeatother
\renewenvironment{abstract}{%
  \par\small\begin{list}{}{\leftmargin=1.3em\rightmargin=1.3em
    \topsep=2pt\parsep=0pt\itemsep=0pt}\item\relax
  \noindent\textbf{Abstract.}\enspace\ignorespaces
}{\par\end{list}\vspace{.55em}}
\newenvironment{frontmatterinfo}{%
  \begin{small}\begin{list}{}{\leftmargin=1.3em\rightmargin=1.3em
    \topsep=0pt\parsep=0pt\itemsep=0pt}\item\relax
}{\par\end{list}\end{small}}

\newcommand{\Va}{V\"ais\"al\"a}
\newcommand{\R}{\mathbb R}
\newcommand{\cl}{\overline}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\codim}{\operatorname{codim}}
\newcommand{\dens}{\operatorname{dens}}
\newcommand{\hdim}{\dim_{\mathrm{Hilb}}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\id}{\operatorname{id}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\eps}{\varepsilon}
\newcommand{\ph}{\varphi}
\newcommand{\net}{\mathcal N}
\newcommand{\osc}{\operatorname{osc}}

\hypersetup{bookmarksnumbered=true,pdftitle={Removable sets for solid mappings in Banach spaces},pdfauthor={Ti Ren Huang, Bian Yao Kai}}
\title{Removable sets for solid mappings in Banach spaces}
\author{Ti Ren Huang$^{1,\ast}$, Bian Yao Kai$^2$\\[0.6em]
\small $^1$School of Science, Zhejiang Sci-Tech University, Hangzhou 310018, China\\
\small $^2$School of Mathematical Sciences, East China Normal University, Shanghai 200241, China\\[0.3em]
\footnotesize E-mail\enspace \href{mailto:htiren@zstu.edu.cn}{htiren@zstu.edu.cn}\qquad
\href{mailto:bianyaokai0322@163.com}{bianyaokai0322@163.com}.}
\date{}

\begin{document}

\maketitle
\begingroup
\renewcommand{\thefootnote}{\ensuremath{\ast}}
\footnotetext{Corresponding author\enspace Ti Ren Huang}
\endgroup

\begin{abstract}
We answer the first part of \Va's Problem~12 in the negative
and, up to an inversion, the second in the affirmative.
In the unit ball of $\ell^2$ we construct a bi-Lipschitz
counterexample with bounded image, showing that a closed subspace
of codimension two need not be removable.
Let $G$ be a proper domain in a Banach space $X$.
If $\dim X\ge3$, then every closed line segment in $G$ is removable
for solid mappings without poles. If $X$ is an infinite-dimensional
Hilbert space and $F$ is a closed affine subspace of codimension
at least two meeting $G$, then $G\cap F$ is removable for this
class of mappings if and only if $\hdim F<\hdim X$.
\end{abstract}

\begin{frontmatterinfo}
\end{frontmatterinfo}

\section{Introduction}\label{sec:intro}

Let $G$ be a proper domain in a real Banach space $X$ and let $F$
be a closed affine subspace of codimension at least two meeting $G$.
We prove that if $F$ is finite dimensional, then every solid mapping
on $G\setminus F$ without poles in $G\cap F$ extends to a solid
mapping on $G$. When $X$ is an infinite-dimensional Hilbert space,
we prove that this extension property holds if and only if the
Hilbert dimension of $F$ is strictly smaller than that of $X$.

In 1969, \Va~\cite{V69} studied the removability of relatively
closed sets of $(n-1)$-dimensional Hausdorff measure zero for
quasiconformal mappings in domains in $\R^n$. For solid mappings
in Banach spaces, \Va~\cite[Theorem~2.7]{V91} proved removability
of an isolated point, allowing the value $\infty$ there.
In 1999 he asked the following question.

\begin{question}[{\Va~\cite[Section~13.2]{V99}}]\label{q:vaisala}
Let $G$ be a proper domain in a real Banach space $X$.
\begin{enumerate}
\item If $F$ is a closed affine subspace of $X$ of codimension at
least two, is $G\cap F$ removable for solid mappings?
\item If $\dim X\ge3$, is a closed line segment in $G$ removable
for solid mappings?
\end{enumerate}
\end{question}

The answer to \textup{(1)} is negative. In Example~\ref{ex:two}
we take $G$ to be the unit ball of $\ell^2$ and $F$ a closed
linear subspace of codimension two. We construct a bi-Lipschitz
homeomorphism of $G\setminus F$ onto a bounded domain $D'$.
Its unique continuous extension to $G$ is still bi-Lipschitz
onto its image, but the image is not open. Thus $G\cap F$ is
nonremovable even up to an inversion. More generally, such a
counterexample exists whenever $G$ in Theorem~\ref{thm:affine}
is bounded and $F$ has the same Hilbert dimension as the ambient space.

The answer to \textup{(2)} is affirmative up to an inversion.
Suppose that $\dim X\ge3$ and let $I$ be a closed line segment
in $G$. Every solid mapping $f$ on $G\setminus I$ without poles
in $I$ extends to a solid mapping on $G$. If $f$ has a pole
in $I$, it is unique and $J\circ f$ has a solid extension to
$G$ for a suitable inversion $J$. In both cases the control
function of the extension depends only on that of $f$.

Throughout, $X$ and $Y$ are real Banach spaces of dimension at least
two. Unless otherwise stated, $G,D$ are proper domains in $X$ and
$G',D'$ are proper domains in $Y$. We write $k_G$ for the
quasihyperbolic metric of $G$ (Definition~\ref{def:qh}).

\begin{introdef}[{\cite{TV,V99}}]\label{def:solid}
Let $\ph:[0,\infty)\to[0,\infty)$ be a homeomorphism with
$\ph(t)\ge t$. A homeomorphism $f:G\to G'$ is \emph{$\ph$-semisolid} if
\begin{equation}\label{eq:solid}
 k_{G'}(f(x),f(y))\le\ph(k_G(x,y))\qquad (x,y\in G).
\end{equation}
If both $f$ and $f^{-1}$ are $\ph$-semisolid, we say that $f$ is
\emph{$\ph$-solid}, or simply \emph{solid}. For $\ph(t)=Mt$ we call
such a mapping \emph{$M$-quasihyperbolic}.
\end{introdef}

By Gehring and Osgood~\cite[Theorem~3]{GO}, quasiconformal mappings
between proper domains in $\R^n$ are solid. Tukia and
\Va~\cite[Theorem~6.12]{TV} characterized quasiconformality in
$\R^n$ by requiring the same control in \eqref{eq:solid} for the
mapping and its inverse on every subdomain. For free quasiconformality
in Banach spaces and its local properties, see~\cite{V90,V91,V92,V99,HLZ24,ZLR21}.

Let $A$ be relatively closed in $G$ and suppose that $D=G\setminus A$
is a dense subdomain. A \emph{solid extension} of a homeomorphism
$f:D\to D'$ is a solid homeomorphism $g:G\to G'$ with $g|_D=f$.
Then $D'=G'\setminus g(A)$, and density gives uniqueness.

\begin{introdef}[{\cite[Section~12.4]{V99}}]\label{def:removable}
Let a class of solid mappings be given. We call $A$ \emph{removable}
for this class if for each $\ph$ there is a control function $\ph_1$,
depending only on $\ph$, such that every $\ph$-solid homeomorphism
$f:D\to D'$ in the class has a $\ph_1$-solid extension to $G$.
Here $Y$ ranges over all real Banach spaces of dimension at least
two and $D'$ over all proper domains in $Y$.
\end{introdef}

A point $a\in A$ is a \emph{pole} of $f$ if $\|f(x)\|\to\infty$
as $D\ni x\to a$. A finite-valued continuous extension therefore
requires that
\begin{equation*}\tag{B}\label{eq:B}
 \liminf_{\substack{x\to a\\x\in D}}\|f(x)\|<\infty
 \qquad (a\in A).
\end{equation*}
Thus \eqref{eq:B} means precisely that $f$ has no poles in $A$.
For $y\ne b$ put
$J_b(y)=(y-b)/\|y-b\|^2$. For every $a\in A$, the inversion
$J_a|_D$ is solid and has a pole at $a$ (Lemma~\ref{lem:inversion}).
Thus a finite-valued extension of $f$ itself may fail to exist even
when $A$ is a singleton.

We call $A$ \emph{removable up to an inversion} if, for each $f$ in
Definition~\ref{def:removable}, either $f$ itself or $J_b\circ f$
for some $b\in Y\setminus D'$ has the indicated extension.

Our first theorem shows that a pole is the only obstruction to a
finite-valued solid extension across a relatively closed subset of
an affine $m$-plane of codimension at least two.

\begin{mainthm}\label{thm:flat}\resultmark{Subsets of affine planes}
Let $A$ be relatively closed in $G$ and contained in an
$m$-dimensional affine subspace of $X$, where $m$ is a nonnegative
integer and $\dim X\ge m+2$. Then $D=G\setminus A$ is a dense
subdomain of $G$. Let $f:D\to D'$ be $\ph$-solid.
\begin{enumerate}
\item If \eqref{eq:B} holds, then $f$ has a $\ph_1$-solid extension to $G$.
\item If \eqref{eq:B} fails, then $f$ has exactly one pole in $A$
and $J_b\circ f$ has a $\ph_1$-solid extension to $G$ for some
$b\in Y\setminus D'$.
\end{enumerate}
In both cases $\ph_1$ depends only on $\ph$ and $m$.
\end{mainthm}

For $m=0$ we recover the one-point theorem. Taking $m=1$ in
Theorem~\ref{thm:flat}, we may replace the segment in
Problem~\ref{q:vaisala}\,\textup{(2)} by any relatively closed
subset of $G$ contained in a line. The control then depends
only on $\ph$, independently of the ambient dimension.

Even for a segment, the extension need not be quasihyperbolic.
For each $M>1$, Example~\ref{ex:optimal} gives an $M$-quasihyperbolic
self-homeomorphism of the unit ball of an infinite-dimensional
Hilbert space with a closed segment removed. Its extension to the
whole ball fails to be $M'$-quasihyperbolic for every finite $M'$.

Our second theorem characterizes the closed affine subspaces
in an infinite-dimensional Hilbert space $H$ for which the answer
to Problem~\ref{q:vaisala}\,\textup{(1)} is affirmative up to an
inversion. For such a subspace $F$, let $\hdim F$ denote the
cardinality of an orthonormal basis of $F-a$, where $a\in F$.

\begin{mainthm}\label{thm:affine}\resultmark{The Hilbert dimension criterion}
Let $G\subsetneq H$ be a domain in an infinite-dimensional real
Hilbert space. Let $F$ be a closed affine subspace of $H$ with
$\codim F\ge2$ and $G\cap F\ne\varnothing$. Put $A=G\cap F$ and
$D=G\setminus F$. Then the following conditions are equivalent.
\begin{enumerate}
\item $\hdim F<\hdim H$.
\item $A$ is removable for solid mappings satisfying \eqref{eq:B}.
\item $A$ is removable for solid mappings up to an inversion.
\item For every bi-Lipschitz homeomorphism of $D$ onto a domain
in a Banach space, the continuous extension to $G$ has open image.
\end{enumerate}
\end{mainthm}

By Theorem~\ref{thm:affine}, one can decide removability for solid
mappings without poles by testing the openness of the extended
image for bi-Lipschitz maps alone. For separable $H$, removability
is equivalent to finite dimensionality of $F$. The same criterion
holds for freely quasiconformal mappings (Remark~\ref{rem:free}).

Even at infinite codimension, removability can depend on the
ambient space. Let $F$ be a separable infinite-dimensional Hilbert space
and let $\Gamma$ be uncountable. Embed $F$ as the first summand in
\[
 H_1=F\oplus_2\ell^2(\mathbb N),\qquad
 H_2=F\oplus_2\ell^2(\Gamma).
\]
The codimension of $F$ is infinite in both spaces. Since
$\hdim F=\hdim H_1<\hdim H_2$, the intersection of $F$ with the
open unit ball is nonremovable in $H_1$ and removable in $H_2$,
allowing an inversion in both cases.

For general infinite-dimensional Banach spaces we give a sufficient
condition for removability. Let $A$ be relatively closed in $G$.
Suppose that the intersection of $A$ with
each closed quasihyperbolic ball in $G$ admits, for every $\eps>0$,
a norm $\eps$-net of cardinality less than the density of $X$
(condition~\eqref{eq:N}). For separable $X$ this means that every
such intersection is compact. By Theorem~\ref{thm:positive} and
Corollary~\ref{cor:pole}, under \eqref{eq:N} every $\ph$-solid
mapping has at most one pole and admits a solid extension up to
an inversion. If \eqref{eq:B} holds, $f$ itself has a solid
extension $g$ with control depending only on $\ph$, and $g(A)$
satisfies \eqref{eq:N} in $g(G)$.

We also obtain sharp distortion estimates for the extension.
Assume \eqref{eq:N} and \eqref{eq:B}. If $f$ is $(M,c)$-coarsely
quasihyperbolic with $c>0$, then the extension is
$(M_1,c)$-coarsely quasihyperbolic, where $M_1$ depends only on
$M$ and $c$. The additive constant $c$ cannot be decreased.
If $f$ is $M$-quasihyperbolic, the extension and its inverse
have the common control function
\begin{equation}\label{eq:introsharp}
 \psi(t)=C(M)\max\{t^{1/M},t\}.
\end{equation}
The exponent $1/M$ is optimal at small distances. Both bounds are
sharp even for a segment in the unit ball of an infinite-dimensional
Hilbert space
(Theorem~\ref{thm:sharp} and Examples~\ref{ex:optimal} and~\ref{ex:additive}).

For ellipsoids in Hilbert space, condition~\eqref{eq:N} is also
necessary. Let $T:Z\to H$ be a bounded linear operator between real
Hilbert spaces, with $H$ infinite dimensional. Let $G\subsetneq H$
be a domain such that $A=G\cap T(\cl B_Z(0,1))$ is nonempty and
$G\setminus A$ is a dense subdomain. By Theorem~\ref{thm:operator},
$A$ is removable up to an inversion if and only if
\begin{equation}\label{eq:introspectral}
 \hdim\bigl(\mathbf 1_{[\eps,\infty)}(|T|)Z\bigr)<\hdim H
 \qquad\text{for every }\eps>0 .
\end{equation}
Here $\mathbf 1_{[\eps,\infty)}(|T|)$ denotes the spectral projection
of $|T|=(T^*T)^{1/2}$ for $[\eps,\infty)$. For separable $H$ this
condition is equivalent to compactness of $T$.

After the preliminaries in Section~\ref{sec:geometry}, we treat
Euclidean domains in Section~\ref{sec:eucl} and infinite-dimensional
Banach spaces in Section~\ref{sec:open}. Sections~\ref{sec:uniform}
and~\ref{sec:half} contain the proofs of Theorems~\ref{thm:flat}
and~\ref{thm:affine}, respectively.

\section{Preliminaries}\label{sec:geometry}

Once a homeomorphic extension is known to exist, its solidity
follows from two local estimates at the deleted set
(Lemma~\ref{lem:transfer}). The main difficulty in infinite
dimensions is to show that the extension has open image.
Under the covering condition~\eqref{eq:N}, we construct paths
in the image domain along which we can either double the
boundary distance or approach a prescribed point
(Proposition~\ref{prop:paths}). Lemma~\ref{lem:chain} controls
the preimages of the resulting sequences.

\subsection{Quasihyperbolic metrics and mappings}\label{sec:defs}
We write $B(x,r)$, $\cl B(x,r)$ and $S(x,r)$ for the open ball,
the closed ball and the sphere with center $x$ and radius $r$,
respectively. Unless otherwise indicated, distances and diameters
refer to the norm metric. For an open set $G\subsetneq X$ put
\[
                  \delta_G(x)=\dist(x,X\setminus G),\qquad x\in X .
\]
Then $\delta_G$ is $1$-Lipschitz. For $x\in G$ it is the distance
from $x$ to the boundary of the component of $G$ containing $x$.
We put $\delta_X\equiv\infty$.

\begin{definition}[{\cite{GO,GP,V90}}]\label{def:qh}
Let $G\subsetneq X$ be a domain. The \emph{quasihyperbolic length}
of a rectifiable path $\gamma$ in $G$ and the \emph{quasihyperbolic
distance} between $x,z\in G$ are defined by
\begin{equation}\label{eq:qh}
 \ell_{k_G}(\gamma)=\int_\gamma\frac{ds}{\delta_G},
 \qquad k_G(x,z)=\inf_{\gamma:x\to z}\ell_{k_G}(\gamma),
\end{equation}
where the infimum is over all rectifiable paths joining $x$ and
$z$ in $G$.
\end{definition}

Since $\delta_{G_0}\le\delta_G$ on each subdomain $G_0$ of $G$,
we have $k_G\le k_{G_0}$ there.
We use $\cl B_{k_G}(x,T)$ and $\diam_{k_G} E$ for the closed
ball and the diameter in this metric. Recall from \cite[Section~2]{V90}
that for $x,z\in G$,
\begin{align}
 \left|\log\frac{\delta_G(x)}{\delta_G(z)}\right|
 &\le \log\left(1+\frac{\|x-z\|}{\min\{\delta_G(x),\delta_G(z)\}}\right)
 \le k_G(x,z),\label{eq:basic}\\
 k_G(x,z)&\le -\log\left(1-\frac{\|x-z\|}{\delta_G(x)}\right)
 \qquad \text{if }\|x-z\|<\delta_G(x).\label{eq:segment}
\end{align}
The first inequality in \eqref{eq:basic} follows from the
$1$-Lipschitz property of $\delta_G$. For the second, parametrize
a joining path by arclength, starting at the endpoint nearer
to $\partial G$, and integrate using
$\delta_G(\gamma(s))\le\delta_G(\gamma(0))+s$.
On the segment $[x,z]$ we have the lower bound $\delta_G(x)-s$,
which gives \eqref{eq:segment}.

It follows that $k_G$ induces the norm topology. Moreover, for
$z\in\cl B_{k_G}(x,T)$, \eqref{eq:basic} gives
\begin{equation}\label{eq:ball}
 e^{-T}\delta_G(x)\le\delta_G(z)\le e^T\delta_G(x),\qquad
 \|z-x\|\le(e^T-1)\delta_G(x).
\end{equation}
Thus every closed $k_G$-ball is closed and bounded in $X$ and
has positive distance from $X\setminus G$. For convexity properties
of these balls see Rasila and Talponen~\cite{RT12}.

\begin{definition}[{\cite[Section~4]{V99}}]\label{def:coarse}
Let $M\ge1$, $c\ge0$ and $\Phi(t)=Mt+c$. A homeomorphism
$f:D\to D'$ is called \emph{$(M,c)$-coarsely quasihyperbolic} if,
for all $x,z\in D$,
\begin{equation}\label{eq:bound}
 k_{D'}(f(x),f(z))\le\Phi(k_D(x,z)),\qquad
 k_D(x,z)\le\Phi(k_{D'}(f(x),f(z))).
\end{equation}
\end{definition}

We shall often use the following consequence of solidity.
If $f$ is $\ph$-solid, then it is $(M,M)$-coarsely quasihyperbolic
with $M=1+\ph(1)$. Indeed, subdivide a path of quasihyperbolic length
$l$ into at most $1+l$ subpaths of quasihyperbolic length at most
one. Apply \eqref{eq:solid} on each subpath and take the infimum
over all paths joining $x$ and $z$. Applying the same argument to
$f^{-1}$ gives
\begin{equation}\label{eq:coarse}
 M^{-1}k_D(x,z)-1\le k_{D'}(f(x),f(z))\le M k_D(x,z)+M.
\end{equation}
For a mapping satisfying \eqref{eq:bound} one may use
$M_0=1+\Phi(1)$ in place of $M$ in \eqref{eq:coarse}.
See also \cite[Theorem~2.2]{V92}.

\begin{definition}[{\cite{V90,V99}}]\label{def:fqc}
A homeomorphism $f:G\to G'$ is \emph{freely $\ph$-quasiconformal}
if $f|_{G_0}:G_0\to f(G_0)$ is $\ph$-solid for every proper subdomain $G_0$
of $G$, with the same function $\ph$.
\end{definition}

If both domains are proper, every freely $\ph$-quasiconformal
mapping $f:G\to G'$ is itself $\ph$-solid
\cite[Theorem~4.7(2)]{V99}. For the counterexamples in
Section~\ref{sec:half}, we shall use the fact that bi-Lipschitz
homeomorphisms between domains are freely quasiconformal.
Indeed, suppose that
\[
    L^{-1}\|x-z\|\le\|f(x)-f(z)\|\le L\|x-z\|
    \qquad(x,z\in G).
\]
Then $f$ is $L^2$-quasihyperbolic on every subdomain
\cite[Theorem~4.8]{V90}. To see this, extend the restriction by
continuity to an $L$-bi-Lipschitz homeomorphism of the closures.
It takes boundary onto boundary, so both arclength and boundary
distance in \eqref{eq:qh} change by factors between $1/L$ and $L$.
For local bi-Lipschitz conditions see \cite{HHW}.

\subsection{Solid extensions and inversion}\label{sec:transfer}\label{sec:invert}
Passing from $D=G\setminus A$ to $G$ changes the boundary distance
near $A$. Away from $A$ we can still estimate $k_D$ along short
segments. Near $A$ we shall instead use the following bounds on
the images and preimages of balls centered at the omitted points.

\begin{lemma}\label{lem:transfer}
Let $g:G\to G'$ be a homeomorphism between proper domains. Suppose
$D=G\setminus A$ is a dense subdomain, and put $D'=g(D)$,
$R_a=\delta_G(a)$ and $\Delta_a=\delta_{G'}(g(a))$. Suppose that
for some $C\ge1$, $\gamma>0$ and $0<t_0<1$, and for all $a\in A$
and $0<t\le t_0$,
\begin{equation}\label{eq:transfer}
 \begin{split}
 g(B(a,tR_a))&\subset\cl B(g(a),Ct^\gamma\Delta_a),\\
 g^{-1}(B(g(a),t\Delta_a))&\subset\cl B(a,Ct^\gamma R_a).
 \end{split}
\end{equation}
If $g|_D:D\to D'$ is $\ph$-solid, then $g$ is $\ph_1$-solid.
If the restriction is $(M,c)$-coarsely quasihyperbolic, then $g$
is coarsely quasihyperbolic. In either case the new control depends
only on $C,\gamma,t_0$ and the original control.
\end{lemma}

\begin{proof}
Write $\Psi(v)=\ph(v)$ in the solid case and $\Psi(v)=Mv+c$ in
the coarse case. Choose $0<u_0<1/16$ so that $7\sqrt{u_0}\le t_0$
and $C(7\sqrt{u_0})^\gamma\le1/4$. Fix $x,z\in G$, put
$R=\delta_G(x)$ and suppose that $\|x-z\|\le uR$ for some
$0<u\le u_0$.

If $\dist(x,A)>\sqrt u R$, then $\delta_D(x)>\sqrt u R$.
Thus $[x,z]\subset D$ and \eqref{eq:segment} gives
$k_D(x,z)\le-\log(1-\sqrt u)\le2\sqrt u$. It follows that
\[
 k_{G'}(g(x),g(z))\le k_{D'}(g(x),g(z))\le\Psi(2\sqrt u).
\]
Otherwise, choose $a\in A$ with $\|x-a\|<2\sqrt u R$.
Since $R_a\ge R-\|x-a\|>R/2$, both points lie in
$B(a,7\sqrt u R_a)$. By \eqref{eq:transfer}, their images lie
within $C(7\sqrt u)^\gamma\Delta_a\le\Delta_a/4$ of $g(a)$.
Applying \eqref{eq:segment} to the two segments from $g(a)$ gives
\[
 k_{G'}(g(x),g(z))\le4C(7\sqrt u)^\gamma.
\]
The second inclusion in \eqref{eq:transfer} gives the same
estimates for $g^{-1}$ with $A$ replaced by $g(A)$.

Put $v_0=\log(1+u_0)$ and
$\omega(u)=\Psi(2\sqrt u)+4C(7\sqrt u)^\gamma$.
For $v=k_G(x,z)\le v_0$ use $u=e^v-1$ by \eqref{eq:ball}.
For $v>v_0$, divide a joining path of quasihyperbolic length
$l$ into at most $1+l/v_0$ pieces of length at most $v_0$,
apply the local estimate to each pair of endpoints and take
the infimum over the joining paths. This gives the bound
$(1+v/v_0)\omega(u_0)$ for $v>v_0$. Thus in the solid case
a common control homeomorphism for $g$ and $g^{-1}$ is
\begin{equation}\label{eq:phi1}
 \ph_1(v)=\omega\bigl(e^{\min\{v,v_0\}}-1\bigr)
              +(v/v_0)\omega(u_0).
\end{equation}
In the coarse case the common upper bound is
$\max\{1,\omega(u_0)/v_0\}v+\omega(u_0)$.
\end{proof}

To treat a pole we shall compose $f$ with an inversion in the
target space. For the quasihyperbolic distortion of inversion,
\Va{} obtained
the bounds $36$ in \cite[Remark~5.14]{V99} and $12$ in
\cite[Section~2.33(2)]{V05}. The following lemma gives the sharp constants.
For related metric transformations see \cite{LPZ22}.

\begin{lemma}\label{lem:inversion}
Let $G\subsetneq X$ be a domain and $b\in X\setminus G$.
Then $J_b:G\to J_b(G)$ is $\Lambda$-quasihyperbolic with
$\Lambda=3(2+\sqrt2)$. For Hilbert spaces one may take $\Lambda=2$.
Both constants are sharp even for balls with $b$ on the boundary.
\end{lemma}

\begin{proof}
By translation we may assume $b=0$. Write $J=J_0$ and put
$\lambda=1-1/\sqrt2$. We first prove that
\begin{equation}\label{eq:invdepth}
 \delta_{J(G)}(J(x))\ge\lambda\,\frac{\delta_G(x)}{\|x\|^2}
 \qquad(x\in G).
\end{equation}
Since $J(rx)=J(x)/r$ for $r>0$, we may rescale $G$ so that
$\|x\|=1$. Then $J(x)=x$ and $d=\delta_G(x)\le1$. For
$v\in B(x,\lambda d)$ set $s=\|v-x\|$ and $t=\|v\|$. As
$|t-1|\le s$ and $t\ge1-s>0$, we have
\[
 \|J(v)-x\|\le s+|t^{-1}-t|
 \le s\left(2+\frac1{1-s}\right)
 <\lambda d(2+\sqrt2)=d .
\]
Thus $J(v)\in G$, so $v\in J(G)$ by involutivity. This proves
\eqref{eq:invdepth}. In a Hilbert space, expanding the squares gives
\[
 \|J(y)-J(z)\|=\frac{\|y-z\|}{\|y\|\|z\|}
 \qquad(y,z\ne0).
\]
Consequently $\|J(v)-x\|\le s/(1-s)<d$ for $s<d/2$ in the
same normalization, so we may take $\lambda=1/2$ there.

In a Banach space, for $0<r=\|y\|\le t=\|z\|$ we have
\begin{equation}\label{eq:invertpair}
 \|J(y)-J(z)\|\le \frac{\|y-z\|}{t^2}+r(r^{-2}-t^{-2})
 \le \frac{3\|y-z\|}{rt},
\end{equation}
where the last inequality follows from $t-r\le\|y-z\|$ and
$r/t\le1$. Put $m=3$ in general and $m=1$ in the Hilbert case. The preceding estimates bound the length of
the image of each subarc of a rectifiable path $\gamma$ in $G$
by its length times the supremum of $m/\|x\|^2$ on that subarc.
Subdividing $\gamma$, passing to the limit and using
\eqref{eq:invdepth}, we obtain
\[
 \ell_{k_{J(G)}}(J\circ\gamma)
 \le\int_\gamma\frac{m\,ds}{\|x\|^2\delta_{J(G)}(J(x))}
 \le \frac{m}{\lambda}\ell_{k_G}(\gamma).
\]
Taking infima and applying the same estimate to $J^{-1}=J$
gives the assertion with $\Lambda=m/\lambda$.

\smallskip
\noindent\emph{Sharpness.} It follows from \eqref{eq:basic} and \eqref{eq:segment}
that $k_G(x,y)\sim\|x-y\|/\delta_G(x)$ as $y\to x$.
In $\ell_\infty^3$ take
\[
 x=(1,\sqrt2-1,1),\qquad z=(\sqrt2,\sqrt2,\sqrt2),\qquad G=B(x,1).
\]
Both $0$ and $z$ belong to $\partial G$. Since $z\ne0$,
$J(z)\in\partial J(G)$. Hence $\|J(z)-x\|=\lambda$ gives equality
in \eqref{eq:invdepth} at $x$. For $x_t=x+t(1,0,-1)$, $0<t<1$, we have $\|x_t\|=1+t$.
The third coordinate and \eqref{eq:invertpair} give
\[
 1-\frac{1-t}{(1+t)^2}\le\|J(x_t)-x\|\le\frac{3t}{1+t}.
\]
Dividing by $t$ and letting $t\downarrow0$ gives
$\|J(x_t)-x\|/t\to3$. Hence
\[
 \lim_{t\downarrow0}\frac{k_{J(G)}(J(x),J(x_t))}{k_G(x,x_t)}
 =\frac{3}{\lambda}=3(2+\sqrt2).
\]
In a Hilbert space let $\|x\|=1$ and $G=B(x,1)$. Since
$2x\in\partial G$ and $J(2x)=x/2$, \eqref{eq:invdepth} gives
$\delta_{J(G)}(x)=1/2$. Taking $x_t=(1+t)x$ gives the limiting
ratio $2$ because $\|J(x_t)-x\|=t/(1+t)$.
\end{proof}

Recall that $J_b^{-1}(w)=b+J_0(w)$. It follows
from Lemma~\ref{lem:inversion} that if $b\notin D'$ and $f$ is
$\ph$-solid, then $J_b\circ f$ is $\psi$-solid with
$\psi(t)=\Lambda\ph(\Lambda t)$. The coarse constants $(M,c)$ may
likewise be replaced by $(\Lambda M,\Lambda c)$.

\subsection{A covering condition}\label{sec:nets}
We now assume that $X$ is infinite dimensional. The construction
of short paths in $G\setminus A$ uses a direction transverse to
a suitable approximation of $A$. We describe the size of this
approximation in terms of the density of $X$.
Let $\mu=\dens X$, where $\dens Z$ denotes the least cardinality
of a dense subset of a metric space $Z$. 

\begin{definition}\label{def:net}
Write $K\in\net_\mu$ if for every $\eps>0$ there is a set $N\subset K$
with $|N|<\mu$ and $K\subset\bigcup_{p\in N}B(p,\eps)$.
A relatively closed set $A$ in $G$ satisfies the covering condition
\eqref{eq:N} if
\begin{equation*}\tag{N}\label{eq:N}
 A\cap\cl B_{k_G}(p,R)\in\net_\mu
 \qquad(p\in G,\ 0<R<\infty).
\end{equation*}
\end{definition}

Two useful sufficient conditions for \eqref{eq:N} are
\begin{align*}
 &A\cap\cl B_{k_G}(p,R)\text{ is compact for all }p\in G
                  \text{ and }0<R<\infty,\tag{P}\label{eq:P}\\
 &\dens X>\aleph_0\quad\text{and}\quad
                    \dens A<\dens X.\tag{D}\label{eq:density}
\end{align*}
Indeed, every compact set has a finite $\eps$-net for each $\eps>0$,
and under \eqref{eq:density} any dense subset of $A$ of cardinality
$\dens A$ serves as an $\eps$-net for all $\eps>0$.
Membership in $\net_\mu$ passes to subsets. Given an $\eps/2$-net
in the original set, choose one point of the subset in each
$\eps/2$-ball that meets it. The resulting points form an
$\eps$-net in the subset. Uniformly continuous images also
preserve membership in $\net_\mu$.

If $X$ is separable, the nets in \eqref{eq:N} are finite.
Since $A\cap\cl B_{k_G}(p,R)$ is closed in $X$ by \eqref{eq:ball},
completeness gives the equivalence of \eqref{eq:N} and \eqref{eq:P}.
In general the cardinal bound on the nets may depend on $\eps$
(Example~\ref{ex:singular}). We shall use only finitely many nets
at a time.

By \eqref{eq:ball}, \eqref{eq:P} holds whenever $A$ lies in a
finite-dimensional affine subspace. It also holds for
$\{(1-2^{-j})e:j\ge1\}$ in the unit ball, where $\|e\|=1$,
since each closed quasihyperbolic ball meets this sequence in
only finitely many points.

For the local results we allow $G=X$. We still assume that $A$ is
relatively closed in $G$, but the open set $D=G\setminus A$ need
not be connected. Fix $a\in A$ and $R>0$, and put $d=\delta_D$ and
$K=A\cap\cl B(a,R)$.
The local assumption is
\begin{equation}\label{eq:local}
 \cl B(a,R)\subset G,\qquad K\in\net_\mu,\qquad\mu=\dens X .
\end{equation}
If $G$ is proper and \eqref{eq:N} holds, then \eqref{eq:local}
holds for $R<\delta_G(a)$, since by \eqref{eq:segment}
\[
 \cl B(a,R)\subset
 \cl B_{k_G}\left(a,\log\frac{\delta_G(a)}{\delta_G(a)-R}\right).
\]

The key observation is that every $N\subset X$ with $|N|<\mu$
has proper closed linear span. Indeed, it is finite dimensional when $N$ is finite and
otherwise has a dense subset of cardinality at most $|N|$, given
by finite rational linear combinations. The same assertion holds
for the closed affine hull.

For the effect of deleting sets from uniform and John domains
see~\cite{HVW,KLSV14,LVW15}. We need a local form of the
quasihyperbolic characterization of uniform domains
\cite{GO,V88,ZR21}. Following Alestalo and \Va{}
\cite[Section~5]{AV}, we choose a direction transverse to the
span of a net in $K$ and translate the joining segment in this
direction.

\begin{lemma}\label{lem:detour}
Suppose that \eqref{eq:local} holds. Any two points
$x,z\in D\cap B(a,R/8)$ can be joined by a polygonal path in
$D\cap B(a,3R/8)$. With $k_D$ taken in their common component,
we have
\begin{equation}\label{eq:detour}
 k_D(x,z)\le 12\log\left(1+
 \frac{\|x-z\|}{\min\{d(x),d(z)\}}\right).
\end{equation}
Moreover, for $0<t<R/8$ there exists $p_t\in D$ with
\begin{equation}\label{eq:pt}
 \|p_t-a\|\le t,\qquad d(p_t)\ge t/16 .
\end{equation}
\end{lemma}

\begin{proof}
Put $l=\|x-z\|$ and $m=\min\{d(x),d(z)\}$. If $l\le m/2$,
then $[x,z]\subset D\cap B(a,R/8)$ and \eqref{eq:segment}
gives $k_D(x,z)\le 2l/m$, which implies
\eqref{eq:detour} since $\log(1+l/m)\ge l/(2m)$.

Suppose $l>m/2$. Let $P$ be the closed linear span of $x,z$
and an $m/32$-net of $K$ of cardinality less than $\mu$.
By Riesz's lemma there is a unit vector $v$ with $\dist(v,P)>3/4$.
Join the successive points
\[
 x,\quad x+lv,\quad z+lv,\quad z .
\]
Figure~\ref{fig:detour}(b) illustrates this path.
Since $l<R/4$, the path lies in $B(a,3R/8)$. Every point of
$D^c\setminus K$ is outside $\cl B(a,R)$, so its distance to the
path is at least $5R/8$.

On the first segment, $d(x+sv)\ge m-s\ge m/2$ for $0\le s\le m/2$.
For $m/2\le s\le l$, the choice of the net gives
\[
 \dist(x+sv,K)\ge s\dist(v,P)-m/32\ge s/2.
\]
Hence $d(x+sv)\ge s/2$ on this part. The same estimates hold
from $z$ on the last segment. Since $[x,z]\subset P$, the middle
segment has boundary distance at least $l/2$. Consequently
\[
 k_D(x,z)\le 2\left(1+\int_{m/2}^{l}\frac{2\,ds}{s}\right)+2
 =4+4\log(2l/m)\le12\log(1+l/m).
\]
For the last inequality, observe that
$3\log(1+s)-\log(2s)$ is increasing for $s\ge1/2$ and that
$3\log(3/2)>1$.

For \eqref{eq:pt}, let $P$ be the closed linear span of $a$ and a
$t/32$-net of $K$ of cardinality less than $\mu$. Choose $v$ as
above. Then $p_t=a+tv$ has distance at least $3t/4-t/32$ from $K$
and at least $R-t$ from $D^c\setminus K$.
\end{proof}

\begin{figure}[htbp]
\centering
% The sphere and the swept segment are independent schematic views.
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,inner sep=1.55pt,
 line join=round,line cap=round,>=Stealth,
 route/.style={draw=PathInk,line width=1.38pt},
 arr/.style={route,-{Stealth[length=5.8pt,width=5.25pt]}},
 guide/.style={draw=GuideInk!82,line width=.53pt,dash pattern=on 2.6pt off 2pt},
 point/.style={circle,draw=white,fill=PathInk,line width=.68pt,inner sep=0pt,minimum size=5.15pt},
 removed/.style={circle,fill=white,draw=BallInk,line width=.94pt,inner sep=0pt,minimum size=5.1pt},
 front/.style={draw=SeaDeep!68,line width=.37pt},
 back/.style={draw=MeshInk!38,line width=.33pt,dash pattern=on 1.65pt off 1.6pt},
 key/.style={text=PathInk,anchor=base}]
 % Orthographic view at elevation 18 degrees. The diameter lies in the page.
 \begin{scope}[shift={(3.37,0)}]
  \def\radS{2.085}
  \shade[shading=Qsphere] (0,0) circle (\radS);
  \begin{scope}
   \clip (0,0) circle (\radS);
   % Meridians. The first and last points are on the apparent contour.
   \foreach \az in {22.5,67.5,112.5,157.5} {
    \pgfmathsetmacro{\hh}{atan(sin(\az)/tan(18))}
    \begin{scope}[x={({\radS*cos(\az)},{-\radS*sin(\az)*sin(18)})},
                  y={(0,{\radS*cos(18)})}]
     \draw[back] ({-cos(\hh)},{sin(\hh)}) arc[start angle=180-\hh,end angle=360-\hh,radius=1];
     \draw[front] ({cos(\hh)},{-sin(\hh)}) arc[start angle=-\hh,end angle=180-\hh,radius=1];
    \end{scope}
   }
   % Parallels with separate visible and hidden arcs.
   \foreach \lat in {-60,-30,0,30,60}{
    \pgfmathsetmacro{\aa}{asin(tan(\lat)*tan(18))}
    \pgfmathsetmacro{\rr}{\radS*cos(\lat)}
    \pgfmathsetmacro{\ry}{\rr*sin(18)}
    \begin{scope}[shift={(0,{\radS*sin(\lat)*cos(18)})}]
     \draw[back] ({\rr*cos(\aa)},{\ry*sin(\aa)})
        arc[start angle=\aa,end angle=180-\aa,x radius=\rr,y radius=\ry];
     \draw[front] ({-\rr*cos(\aa)},{\ry*sin(\aa)})
        arc[start angle=180-\aa,end angle=360+\aa,x radius=\rr,y radius=\ry];
    \end{scope}
   }
  \end{scope}
  \draw[SeaInk!75!PathInk,line width=.85pt] (0,0) circle (\radS);
  \draw[PathInk,line width=1.25pt] (4:\radS) arc[start angle=4,end angle=67,radius=\radS];
  \draw[guide,preaction={draw=white,solid,line width=1.4pt}] (0,0)--(128:\radS)
     node[pos=.625,right=9pt,text=GuideInk] {$t$};
  \draw[white,line width=2.85pt] (-\radS,0)--(\radS,0);
  \draw[BallInk,line width=1.5pt] (-3.06,0)--(3.06,0);
  \foreach \q in {-3.06,3.06} \fill[BallInk] (\q,0) circle[radius=1.75pt];
  \node[right=3pt,text=BallInk] at (3.06,0) {$I$};
  \foreach \q in {-\radS,\radS} \node[removed] at (\q,0) {};
  \node[point,fill=PaperInk] at (0,0) {};
  \node[below=3.5pt] at (0,0) {$a$};
  \node[point] at (128:\radS) {};
  \node[above left=1.8pt,text=PathInk] at (128:\radS) {$y$};
  \foreach \a in {65,44,29,18,10.8,6}
    \node[point,minimum size=4.15pt] at (\a:\radS) {};
  \draw[PathInk,line width=.74pt,-{Stealth[length=5.1pt,width=4.3pt]}]
    (63:2.43) arc[start angle=63,end angle=6,radius=2.43];
  \node[right=1.7pt,text=PathInk] at (35:2.52) {$x_j$};
  \draw[MeshInk,line width=.56pt] (222:\radS)--(-1.91,-1.75)--(-2.18,-1.75)
    node[left=1pt,text=PathInk] {$S(a,t)$};
 \end{scope}
 % The directions of the two coordinate lines of P are foreshortened.
 \begin{scope}[shift={(11.46,-1.10)}]
  \begin{scope}[x={(1cm,-.105cm)},y={(.77cm,1cm)}]
   \shade[top color=SheetInk!35,bottom color=SeaMist!88]
        (-3.32,-.81)--(3.32,-.81)--(3.32,.81)--(-3.32,.81)--cycle;
   \foreach \q in {-2.905,-2.49,...,2.91}
     \draw[SeaDeep!24,line width=.28pt] (\q,-.81)--(\q,.81);
   \foreach \q in {-.54,-.27,...,.55}
     \draw[SeaDeep!24,line width=.28pt] (-3.32,\q)--(3.32,\q);
   \draw[MeshInk!68,line width=.5pt] (-3.32,-.81)--(3.32,-.81)--(3.32,.81)--(-3.32,.81)--cycle;
   \draw[SeaDeep!86,line width=.73pt] (-3.32,-.81)--(3.32,-.81)--(3.32,.81);
   \node[text=GuideInk] at (2.94,.47) {$P$};
  \end{scope}
  \coordinate (X) at (-2.40,.252);
  \coordinate (Z) at (2.04,-.2142);
  \coordinate (T) at (-1.52,3.272);
  \coordinate (U) at (2.92,2.8058);
  \coordinate (M) at (.70,3.0389);
  % The pale sheet is swept out by [x,z]+sv, 0 <= s <= l.
  \shade[top color=SeaMid!62,bottom color=SheetInk!20,opacity=.70]
     (X)--(T)--(U)--(Z)--cycle;
  \draw[white,line width=1.1pt] (X)--(Z);
  \draw[guide] (X)--(Z);
  \foreach \u in {.3333,.6667}
    \draw[SeaDeep!53,line width=.4pt,dash pattern=on 2.3pt off 2.4pt]
      ({-2.40+.88*\u},{.252+3.02*\u})--({2.04+.88*\u},{-.2142+3.02*\u});
  \foreach \p/\q in {-1.68/.18,-.99/-.22,-.86/.26,-.22/-.13,.12/.2,.78/-.19,1.0/.18}{
    \begin{scope}[shift={({\p+.77*\q},{-.105*\p+\q})},rotate=-5.994]
      \path[draw=BallInk!70,fill=WarmMist!87,line width=.48pt]
          (0,0) ellipse[x radius=.255,y radius=.126];
      \node[point,fill=BallInk,minimum size=3.66pt,line width=.4pt] at (0,0) {};
    \end{scope}
  }
  \draw[white,line width=2.75pt] (X)--(T)--(U)--(Z);
  \draw[route] (X)--(T)--(U)--(Z);
  \draw[arr] (-2.048,1.460)--(-1.872,2.064);
  \draw[arr] (-.70,3.1859)--(-.19,3.13235);
  \draw[arr] (2.568,1.5978)--(2.392,.9938);
  \foreach \v in {X,Z,T,U} \node[point] at (\v) {};
  \node[point,fill=SeaInk,minimum size=5.35pt] at (M) {};
  \node[above=2.8pt,text=PathInk] at (M) {$w$};
  \node[below=2.6pt,text=PathInk] at (X) {$x$};
  \node[below=2.6pt,text=PathInk] at (Z) {$z$};
  \node[above=3pt,text=PathInk] at (T) {$x+lv$};
  \node[above=3pt,text=PathInk] at (U) {$z+lv$};
  \draw[GuideInk,line width=.72pt,-{Stealth[length=5pt,width=4.2pt]}]
    (-2.74,1.31)--(-2.40,2.477) node[midway,left=2pt] {$v$};
  \draw[GuideInk!60,line width=.42pt] (2.18,-.2289)--(2.85,-.29925)
       (3.06,2.7911)--(3.73,2.72075);
  \draw[GuideInk,line width=.5pt,{Stealth[length=4.7pt,width=3.6pt]}-{Stealth[length=4.7pt,width=3.6pt]}]
     (2.655,-.23)--(3.515,2.722) node[midway,right=2pt] {$l$};
 \end{scope}
 \node[key] at (3.37,-2.80) {\textbf{(a)}\enspace $k_{G\setminus I}(x_j,y)\to\infty$};
 \node[key] at (11.59,-2.80) {\textbf{(b)}\enspace $d(w)\ge l/2\quad (w\in[x+lv,z+lv])$};
\end{tikzpicture}
\caption{(a) With $y\in S(a,t)\setminus I$ fixed, the points $x_j$ approach an intersection of $S(a,t)$ and $I$ along the sphere.
(b) The orange dots represent points of an $m/32$-net of $K$. The upper edge of the strip swept out by $[x,z]$ as it moves through $lv$ is the middle segment of the path.}\label{fig:detour}
\end{figure}

It follows that if \eqref{eq:local} holds at each $a\in A$ for some $R=R(a)>0$,
then $G_0\setminus A$ is a dense subdomain of every subdomain $G_0$
of $G$. This applies in particular when $A$ is locally compact.
Indeed, for each $a\in A\cap G_0$ decrease $R(a)$, if necessary,
so that $\cl B(a,R(a))\subset G_0$.
Density follows from \eqref{eq:pt}. Cover a path in $G_0$ joining
two points of $G_0\setminus A$ by a finite chain of balls, each
contained in $G_0\setminus A$ or of the form $B(a,R(a)/8)$.
Choose a point outside $A$ in each successive overlap. Segments
and the paths in Lemma~\ref{lem:detour} join the chosen points
and the two endpoints in $G_0\setminus A$.

\subsection{The complement of the image domain}\label{sec:cover}
To construct paths in $D'$ we need an analogue of the transverse
direction used in Lemma~\ref{lem:detour}. At this stage $f$ is
defined only on $D$, so we work directly with $(D')^c$.

Let $D=G\setminus A$ be a domain and let $D'$ be a proper domain
in an infinite-dimensional Banach space $Y$. Suppose that the
homeomorphism $f:D\to D'$ satisfies \eqref{eq:bound}. Write
$d'=\delta_{D'}$. We have
\[
 \dens Y=\dens D'=\dens D=\dens X=\mu.
\]
Indeed, every nonempty open subset of an infinite-dimensional
Banach space has the density of that space. It contains a ball
whose translate to the origin covers the space under countably
many dilations. The middle equality follows from the
homeomorphism $f$.

We first cover a quasihyperbolic ball about $f(x)$ by sets of
bounded quasihyperbolic diameter. The diameter bound is independent
of the radius, provided that $x$ is sufficiently close to $a$.

\begin{lemma}\label{lem:cover}
Assume \eqref{eq:local} and put $D_0=\Phi(12\log 7)$. For $T>0$
let $\eps_T=e^{-\Phi(T)}/32$. If $x\in D\cap B(a,\eps_T R)$, then
$\cl B_{k_{D'}}(f(x),T)$ can be covered by fewer than $\mu$ subsets
of $D'$ of $k_{D'}$-diameter at most $D_0$. If $K$ is compact, the
cover can be taken to be finite.
\end{lemma}

\begin{proof}
Set $S=\Phi(T)$. By \eqref{eq:bound} the inverse image of the
ball lies in $\cl B_{k_D}(x,S)$. For every $z$ in the latter
ball, \eqref{eq:ball} and $d(x)\le\|x-a\|$ imply
\[
 \|z-a\|\le e^S\|x-a\|<R/32,\qquad
 e^{-S}d(x)\le d(z)\le e^S d(x).
\]
Since $a\in K$ and $D^c\setminus K$ is at distance at least
$31R/32$ from $z$, we have $d(z)=\dist(z,K)$.
Cover the range $[e^{-S}d(x),e^Sd(x)]$ by finitely many
intervals $[h,2h]$. In the layer $h\le d(z)\le2h$, choose for
each $z$ a point of $K$ at distance less than $5h/2$ and then
a point of a fixed $h/2$-net within $h/2$ of this point.
Use a net of cardinality less than $\mu$, finite if $K$ is
compact. Two points $z_1,z_2$ assigned to the same net point
lie at distance less than $3h$ from it. Hence
$\|z_1-z_2\|<6h$ and \eqref{eq:detour} gives
$k_D(z_1,z_2)\le12\log 7$. The images of these sets under $f$
form the required cover by \eqref{eq:bound}, since a finite
union of families of cardinality less than $\mu$ still has
cardinality less than $\mu$.
\end{proof}

We now approximate $(D')^c$ near $y=f(x)$ by a proper affine
subspace. Along each segment from $y$ to a nearby point of the
complement, we stop when the boundary distance has decreased
by a fixed factor. All stopping points lie in a single ball to
which Lemma~\ref{lem:cover} applies.

\begin{lemma}\label{lem:approx}
Suppose that \eqref{eq:local} holds. Given $L\ge1$ and
$0<\eta<1$, there is $\eps=\eps(\Phi,L,\eta)>0$ such that,
whenever $x\in D\cap B(a,\eps R)$, $y=f(x)$ and $b=d'(y)$,
one can find a proper closed affine subspace $P'$ of $Y$
through $y$ for which
\begin{equation}\label{eq:approx}
 \dist(w,P')\le\eta b\qquad(w\in (D')^c\cap\cl B(y,Lb)).
\end{equation}
The subspace may be required to contain any prescribed finite
set of points of $Y$. If $K$ is compact, we may take $P'$ to be finite dimensional.
\end{lemma}

\begin{proof}
Choose $\lambda=\eta/(4Le^{D_0})$, put $T=L/\lambda$ and take
$\eps=\eps_T$ in Lemma~\ref{lem:cover}. Choose one representative
from each nonempty member of the resulting cover. Let $P'$ be
the closed affine hull of these representatives, $y$ and the prescribed
points. Since the number of generators is less than $\dens Y$,
$P'$ is proper by the argument in Section~\ref{sec:nets}.
It is finite dimensional when the cover is finite.

For $w\in (D')^c\cap\cl B(y,Lb)$, follow $[y,w]$ to the first point
$u=y+s(w-y)$ at which $d'(u)=\lambda b$. As $d'$ is
$1$-Lipschitz and vanishes at $w$, such a point exists and
\[
 s\ge\frac{1-\lambda}{L},\qquad
 k_{D'}(y,u)\le\frac{\|u-y\|}{\lambda b}\le T .
\]
The representative of a covering set containing $u$ is at norm
distance at most $(e^{D_0}-1)\lambda b$ from $u$, by
\eqref{eq:ball}. Since $y\in P'$ and $\lambda<1/2$, it follows that
\[
 \dist(w,P')=s^{-1}\dist(u,P')
 \le 2L(e^{D_0}-1)\lambda b\le\eta b .
\]
\end{proof}

By moving in a direction transverse to $P'$ we can increase the
boundary distance at a bounded quasihyperbolic cost. The same
construction joins points with comparable boundary distances and
allows us to approach a point that may lie outside $D'$.

\begin{proposition}\label{prop:paths}
Assume \eqref{eq:local}. For $L\ge1$ and $0<c_*\le1$ there is
$\eps=\eps(\Phi,L,c_*)>0$ such that, for $x\in D\cap B(a,\eps R)$,
$y=f(x)$ and $b=d'(y)$, the following assertions hold.
\begin{enumerate}
\item There exists $y_+\in D'$ such that
\begin{equation}\label{eq:double}
 d'(y_+)=2b,\qquad k_{D'}(y,y_+)\le16 .
\end{equation}
\item If $z\in D'$, $\|z-y\|\le Lb$ and $d'(z)\ge c_*b$, then
\begin{equation}\label{eq:join}
 k_{D'}(y,z)\le 4(L+2)/c_* .
\end{equation}
\item If $r/8\le b<2r$ and $z\in Y$ satisfies $\|z-y\|\le Lr$,
there exists $u\in D'$ such that
\begin{equation}\label{eq:approach}
 \|u-z\|\le r/2,\qquad d'(u)\ge r/16,\qquad
 k_{D'}(y,u)\le16+4L .
\end{equation}
\end{enumerate}
In \textup{(1)} alone $\eps$ may be chosen to depend only on $\Phi$.
\end{proposition}

\begin{proof}
Apply Lemma~\ref{lem:approx} with $8L+16$ in place of $L$ and
$\eta=\min\{c_*/100,1/512\}$. In \textup{(2)} and \textup{(3)}
include $z$ in $P'$. By Riesz's lemma there is a unit vector
$v$ with $\dist(v,P'-y)>3/4$. If $p\in P'$ and $s\ge0$, then
for $w\in (D')^c\cap\cl B(y,(8L+16)b)$,
\begin{equation}\label{eq:transverse}
 \|p+sv-w\|\ge\dist(p+sv,P')-\dist(w,P')
 \ge 3s/4-\eta b .
\end{equation}

\textup{(1)}
For $0\le s\le4b$ the points of $(D')^c$ outside the indicated
ball are at distance at least $(8L+12)b$ from $y+sv$. Hence
\[
 d'(y+sv)\ge\max\{b-s,3s/4-b/100\}\ge b/4 .
\]
At $s=4b$ this lower bound exceeds $2b$. Take $y_+$ to be the
first point where the boundary distance equals $2b$. The
quasihyperbolic length up to $y_+$ is at most $4b/(b/4)=16$.
For this part one may take $L=c_*=1$.

\textup{(2)}
Join the successive points $y,y+bv,z+bv,z$. The path lies
in $\cl B(y,(L+1)b)$, so points of $(D')^c$ outside the larger
ball are at distance at least $(7L+15)b$ from the path.
On either end segment, at distance $s$ from $y$ or $z$, the
boundary distance is at least
\[
 \max\{c_*b-s,3s/4-c_*b/100\}\ge c_*b/4 .
\]
On the middle segment \eqref{eq:transverse} gives the lower
bound $b/2$. Since the total length is at most $(L+2)b$,
\eqref{eq:join} follows.

\textup{(3)}
Put $u=z+(r/2)v$ and join $y$ to $u$ through $y+(r/2)v$.
The path lies in $\cl B(y,(L+1/2)r)$. Since $(8L+16)b\ge(L+2)r$,
points outside the larger ball are at distance at least $3r/2$
from the path. Also $\eta b\le r/256$. The boundary distance
on the first segment is at least
\[
 \max\{r/8-s,3s/4-r/256\}\ge r/32
 \qquad(0\le s\le r/2).
\]
On the second segment it is at least $3r/8-r/256>r/4$.
In particular $u\in D'$ and $d'(u)>r/4$. Integrating along
the two segments gives
\[
 k_{D'}(y,u)\le\frac{r/2}{r/32}+\frac{\|z-y\|}{r/4}\le16+4L .
\]
\end{proof}

In Section~\ref{sec:open} we iterate \eqref{eq:double} and
\eqref{eq:approach} and consider the preimages of the points so
obtained. The following lemma bounds the sum of successive norm
distances in such a sequence by its largest boundary distance,
independently of the number of terms.

\begin{lemma}\label{lem:chain}
Let $(x_i)$ be a finite sequence in a proper domain $D$, indexed
by consecutive integers, and put $d=\delta_D$. Suppose that
\eqref{eq:detour} holds for every pair of its terms and that for some $S,\beta>0$ and $B\ge0$,
\begin{equation}\label{eq:chain}
 k_D(x_i,x_{i+1})\le S,\qquad
 k_D(x_i,x_j)\ge\beta |i-j|-B .
\end{equation}
Write $h_i=d(x_i)$. There exist $C_0\ge1$ and $\sigma>0$, depending
only on $S,\beta,B$, such that for each index interval $[l,n]$, with
$H=\max_{l\le i\le n}h_i$,
\begin{align}
 \min\{h_l,h_n\}&\le C_0 e^{-\sigma(n-l)}H,\label{eq:endpoints}\\
 \min\{h_l,h_n\}&\le C_0 h_j\qquad(l\le j\le n),\label{eq:middle}\\
 \sum_{i=l}^n h_i+\sum_{i=l}^{n-1}\|x_{i+1}-x_i\|
 &\le C_0 H.\label{eq:sum}
\end{align}
\end{lemma}

\begin{proof}
Put $N=n-l$ and $b=\min\{h_l,h_n\}$. By \eqref{eq:ball},
$\|x_{i+1}-x_i\|\le(e^S-1)h_i$. Thus \eqref{eq:chain} and
\eqref{eq:detour} yield
\[
 \beta N-B\le k_D(x_l,x_n)
 \le12\log(1+Ne^S H/b).
\]
For $\beta N>B$ this gives $b/H\le Ne^S/(\exp((\beta N-B)/12)-1)$.
Hence \eqref{eq:endpoints} holds with $\sigma=\beta/24$ for all
sufficiently large $N$. The remaining values of $N$ are covered by
increasing $C_0$.

To prove \eqref{eq:middle}, suppose that $h_j<b$. Let $u<j<v$ be the
nearest indices on either side of $j$ such that $h_u,h_v\ge b$. Since
successive boundary distances differ by a factor of at most $e^S$, we
have $\max_{u\le i\le v}h_i\le e^S b$. Applying \eqref{eq:endpoints}
on $[u,v]$ gives $v-u\le\sigma^{-1}\log(C_0e^S)$. Now $h_j\ge
e^{-S(j-u)}b$, as required.

Finally, choose $m$ with $h_m=H$. On the interval with endpoints $i$
and $m$, \eqref{eq:endpoints} gives $h_i\le C_0e^{-\sigma|i-m|}H$.
Hence
\[
 \sum_{i=l}^n h_i+\sum_{i=l}^{n-1}\|x_{i+1}-x_i\|
 \le e^S\sum_{i=l}^n h_i
 \le e^S C_0\left(1+\frac{2}{e^\sigma-1}\right)H.
\]
Enlarging $C_0$ once gives all three estimates.
\end{proof}

\section{Extension in Euclidean domains}\label{sec:eucl}

In Corollary~\ref{cor:fixedn} we prove the finite-dimensional
case of Theorem~\ref{thm:flat} with a control function that may
depend on the ambient dimension. We use a Sobolev removability
condition which applies also to coarsely quasihyperbolic mappings.
We first construct a continuous extension into the sphere and prove
that it is one-to-one. To estimate its quasihyperbolic distortion,
we compare the inner and outer radii of the images of balls centered
on the deleted set.

\begin{theorem}\label{thm:eucl}
Let $G,D'\subsetneq\R^n$ be domains, $n\ge2$, and let $A$ be a
relatively closed subset of $G$ of measure zero. Suppose that
for each ball $B\Subset G$,
\begin{equation*}\tag{S}\label{eq:eSob}
 \begin{gathered}
 u\in W^{1,n}(B\setminus A)\cap L^\infty(B\setminus A)\\
 \Longrightarrow\quad
 \exists\,\widehat u\in W^{1,n}(B),\quad
 \widehat u=u\ \text{ a.e. on }B\setminus A.
 \end{gathered}
\end{equation*}
Then $D=G\setminus A$ is a dense subdomain of $G$, and every
$(M,c)$-coarsely quasihyperbolic homeomorphism $f:D\to D'$ has a
unique extension to a homeomorphism $g$ of $G$ onto a domain in
$\widehat{\R}^n=\R^n\cup\{\infty\}$. Moreover, the following hold.
\begin{enumerate}
\item If \eqref{eq:B} holds, then $g(G)$ is a proper domain in
$\R^n$ and $g$ is coarsely quasihyperbolic.
\item Otherwise $\infty\in g(G)$, and for any finite point
$b\notin g(G)$ the mapping $J_b\circ g$ is coarsely quasihyperbolic
onto a proper domain in $\R^n$, where $J_b(\infty)=0$.
\end{enumerate}
In both cases the constants depend only on $n,M,c$. If $f$ is
$\ph$-solid, then the corresponding extension is $\ph_1$-solid,
where $\ph_1$ depends only on $n$ and $\ph$.
\end{theorem}

Condition~\eqref{eq:eSob} is equivalent to the same condition
without the restriction $u\in L^\infty$. Indeed, the truncations of
$u\in W^{1,n}(B\setminus A)$ at levels $\pm j$ converge to $u$ in
$W^{1,n}(B\setminus A)$. Since $|A|=0$, extending these truncations
to $B$ preserves the norm of each difference. Their limit in
$W^{1,n}(B)$ therefore extends $u$. For the relation between Sobolev
and quasiconformal removability, see \cite{JS,VGR}.

In our application we use the following sufficient condition for
\eqref{eq:eSob}. Suppose that some basis $v_1,\ldots,v_n$ of
$\R^n$ satisfies
\begin{equation*}\tag{Z}\label{eq:eProj}
 \mathcal H^{n-1}(\pi_{v_i^\perp} A)=0 \qquad (1\le i\le n),
\end{equation*}
where $\pi_{v_i^\perp}$ denotes orthogonal projection onto
$v_i^\perp$. Almost every line parallel to $v_i$ misses $A$.
In particular, $|A|=0$. On almost every such line, $u$ has a
locally absolutely continuous representative on the whole
interval cut out by $B$. Integration by parts on these intervals
and Fubini's theorem give the weak derivative in the direction
$v_i$ on $B$. Since the $v_i$ span $\R^n$, this proves
\eqref{eq:eSob}. In particular, $\mathcal H^{n-1}(A)=0$ implies
\eqref{eq:eProj} by the Lipschitz continuity of the projections.

Throughout the proof of Theorem~\ref{thm:eucl} we use two consequences
of \eqref{eq:eSob}. First, $G_0\setminus A$ is a dense subdomain
of every subdomain $G_0$ of $G$. Indeed, if $B\setminus A$ were
disconnected for some ball $B\Subset G_0$, the characteristic
function of a component would extend to a nonconstant Sobolev
function on $B$ with gradient zero almost everywhere. This
contradicts the Poincar\'e inequality. A chain of such balls
gives the assertion, since every nonempty overlap meets $D$.

Second, $S\setminus A$ is dense in each sphere $S\subset G$.
Otherwise $A$ would contain a relatively open patch of $S$.
A sufficiently small ball centered in the patch would meet $D$
on both sides of $S$, since $|A|=0$, and its intersection with
$D$ would be disconnected.

\subsection{Local averages and oscillation on spheres}\label{sec:eavg}

The coarse inequalities \eqref{eq:bound} control the oscillation of
$f$ on balls of radius comparable to the boundary distance. To use
\eqref{eq:eSob} without differentiating $f$, we average $u\circ f$
on such balls. For the inverse stereographic projection this gives
spheres on which the images have small diameter. For a logarithmic
cutoff it gives a bound on the ratio of two radii in the image.

Write $d=\delta_D$, $d'=\delta_{D'}$ and $K=M\log(8/7)+c$. In
this section $C$ denotes a positive constant depending only on
$n,M,c$, which may vary from line to line.
Fix a nonnegative $\eta\in C_c^\infty(B(0,1))$ of integral one
depending only on $n$. For $x\in D$ and $u$ bounded and continuous
on $D'$, set
\begin{equation}\label{eq:eAvg}
 Tu(x)=\int_{B(0,1)}\eta(v)\,u\bigl(f(x+d(x)v/8)\bigr)\,dv,
 \quad E_x=B\bigl(f(x),d'(f(x))/8\bigr).
\end{equation}
We apply $T$ componentwise to vector-valued functions.

\begin{lemma}\label{lem:eaverage}
Let $u$ be bounded and continuous on $D'$. Suppose that for some
nonnegative $P\in L^1(D')$ and every $x\in D$,
\begin{equation}\label{eq:eMajorant}
 \sup_{k_{D'}(z,f(x))\le K}|u(z)-u(f(x))|^n\le\int_{E_x}P(y)\,dy .
\end{equation}
Then $Tu$ extends to a function in $W^{1,n}_{\rm loc}(G)$ with
\begin{equation}\label{eq:eEnergy}
 \int_G|D(Tu)|^n\le C\int_{D'} P,\qquad
 \lim_{D\ni x\to a}|Tu(x)-u(f(x))|=0\quad(a\in A).
\end{equation}
\end{lemma}

\begin{proof}
By \eqref{eq:segment} and \eqref{eq:bound},
\[
 k_{D'}(f(x),f(z))\le K\quad (|z-x|<d(x)/8),\qquad
 k_D(x,f^{-1}(y))\le K\quad(y\in E_x).
\]
For fixed $y\in D'$ and $z=f^{-1}(y)$, the second inequality and
\eqref{eq:ball} yield
\[
 \int_{\{x\in D:\,y\in E_x\}}\frac{dx}{d(x)^n}
 \le \frac{e^{nK}}{d(z)^n}\,|B(z,(e^K-1)d(z))|\le C.
\]
Hence, by Tonelli's theorem,
\begin{equation}\label{eq:eOverlap}
 \int_D d(x)^{-n}\int_{E_x}P(y)\,dy\,dx
 \le C\int_{D'} P(y)\,dy .
\end{equation}

Set $r=d(x)/8$. After the change of variables $z=x+rv$, the
kernel of $T$ is $r^{-n}\eta((z-x)/r)$. Since $r$ is Lipschitz
and locally bounded away from zero, $Tu$ is locally Lipschitz in
$D$. For almost every $x$ the derivative of the kernel with
respect to $x$ has norm at most $Cd(x)^{-n-1}$. Its integral
in $z$ vanishes because the kernel has integral one. Hence
\[
 D(Tu)(x)=\int_D \bigl(u(f(z))-u(f(x))\bigr)
 D_x\!\left[r^{-n}\eta\left(\frac{z-x}{r}\right)\right]\,dz .
\]
The support of the kernel now gives
\begin{equation}\label{eq:eGradient}
 d(x)|D(Tu)(x)|\le C\sup_{|z-x|<d(x)/8}|u(f(z))-u(f(x))| .
\end{equation}
By the first inequality in the proof and \eqref{eq:eMajorant},
the supremum in \eqref{eq:eGradient} is at most
$(\int_{E_x}P)^{1/n}$. Integrating and using \eqref{eq:eOverlap}
gives the energy estimate on $D$. As $Tu$ is bounded,
\eqref{eq:eSob} applies on every ball $B\Subset G$. The extensions
agree a.e.\ on overlaps and preserve the energy since $|A|=0$.

For $y\in E_x$ we have $d(f^{-1}(y))\le e^Kd(x)$. On the other
hand, $d\circ f^{-1}$ has a positive minimum on each compact
subset of $D'$. Thus $E_x$ eventually misses each such subset as
$x\to a\in A$. Since $P$ is integrable, \eqref{eq:eAvg} and
\eqref{eq:eMajorant} give
\[
 |Tu(x)-u(f(x))|^n\le \int_{E_x}P\longrightarrow0 .
\]
\end{proof}

Let $\sigma:\widehat{\R}^n\to S^n\subset\R^{n+1}$ be the inverse
stereographic projection and give $S^n$ the chordal metric.
The average $T\sigma$ need not take values in $S^n$. On the
spheres selected below, the limit in \eqref{eq:eEnergy} will
ensure that the continuous representative of $T\sigma$ takes
values in $S^n$ at the points of $A$.

\begin{lemma}\label{lem:espheres}
For each $a\in A$ there exist $r_j\downarrow0$ and continuous
mappings $P_j:S_j=S(a,r_j)\to S^n$ such that
\[
 P_j|_{S_j\cap D}=\sigma\circ f|_{S_j\cap D},\qquad
 P_j(S_j\cap A)\cap\sigma(D')=\varnothing,\qquad
 \diam P_j(S_j)\to0 .
\]
\end{lemma}

\begin{proof}
Since translations induce uniformly continuous homeomorphisms
of $S^n$, we may suppose that $0\notin D'$. For $y=f(x)$ and $k_{D'}(y,z)\le K$,
\eqref{eq:basic} and $d'(v)\le|v|$ give
$|y-z|\le(e^K-1)d'(y)$ and $e^{-K}|y|\le|z|\le e^K|y|$. Since
\[
 |\sigma(y)-\sigma(z)|=\frac{2|y-z|}{(1+|y|^2)^{1/2}(1+|z|^2)^{1/2}},
\]
and $|v|\le9|y|/8$ for $v\in E_x$, the formula
$|E_x|=|B(0,1)|(d'(y)/8)^n$ gives
\begin{equation}\label{eq:sphericalbound}
 |\sigma(z)-\sigma(y)|
 \le \frac{C d'(y)}{1+|y|^2}
 \le C\left(\int_{E_x}\frac{dv}{(1+|v|^2)^n}\right)^{1/n}.
\end{equation}
Thus \eqref{eq:eMajorant} holds with $P(v)=C(1+|v|^2)^{-n}$.
By Lemma~\ref{lem:eaverage}, $F=T\sigma$ satisfies
\begin{equation}\label{eq:sphericalenergy}
 \int_G|DF|^n=\int_D|DF|^n
 \le C\int_{\R^n}(1+|z|^2)^{-n}\,dz<\infty .
\end{equation}
Furthermore,
\[
 \lim_{D\ni x\to a}|F(x)-\sigma(f(x))|=0\qquad(a\in A).
\]

We recall the spherical form of Morrey's inequality.
If $v\in W^{1,n}(B(a,\rho))$, then for a.e.\ $0<r<\rho$
the restriction of $v$ to $S=S(a,r)$ has a continuous
representative satisfying
\begin{equation}\label{eq:eMorrey}
 (\osc_S v)^n\le C(n)r\int_S |Dv|^n\,d\mathcal H^{n-1},
 \qquad \osc_S v=\sup_{x,z\in S}|v(x)-v(z)|.
\end{equation}
This follows by smooth approximation on annuli and polar integration, which
give convergence along a subsequence in $W^{1,n}$ on almost every sphere.
Morrey's inequality in charts on the unit sphere applies since $n>n-1$
\cite{Koch}. Rescaling gives the factor $r$.

Fix $a\in A$. By \eqref{eq:sphericalenergy}, for $0<\rho<\delta_G(a)$ we have
\[
 \int_0^\rho\left(r\int_{S(a,r)}|DF|^n\,d\mathcal H^{n-1}\right)\frac{dr}{r}<\infty.
\]
As $\int_0^\rho dr/r=\infty$, it follows from \eqref{eq:eMorrey} that there
are $r_j\downarrow0$ such that the continuous representatives $F_j$ of $F$ on
$S_j=S(a,r_j)$ satisfy $\osc_{S_j}F_j\to0$. We may choose the radii so that
$F_j=F$ a.e. on $S_j\setminus A$, and hence everywhere there by continuity.
Put
\[
 P_j(x)=
 \begin{cases}
   \sigma(f(x)),& x\in S_j\setminus A,\\
   F_j(x), & x\in S_j\cap A.
 \end{cases}
\]
At each $b\in S_j\cap A$ the difference $F-\sigma\circ f$ tends to zero along
$S_j\setminus A$. By density, $F_j(b)$ belongs to $S^n$, and by continuity of
$f^{-1}$ it lies outside $\sigma(D')$. Thus $P_j:S_j\to S^n$ is continuous and
\begin{equation}\label{eq:eSmall}
 \diam P_j(S_j)\le\osc_{S_j}F_j+
 2\sup_{D\cap S_j}|F-\sigma\circ f|\longrightarrow0.
\end{equation}
\end{proof}

\subsection{Separation and the continuous extension}\label{sec:esep}

To pass from \eqref{eq:eSmall} to an estimate inside the ball,
we must separate the images of the two sides of the sphere.
We do not yet know whether $P_j$ is one-to-one on $S_j\cap A$.
It suffices to compute the local degree at a single point of
$S_j\cap D$.

\begin{lemma}\label{lem:eSeparate}
Let $\cl B(a,r)\subset G$ and $S=S(a,r)$. Suppose that $P:S\to S^n$ is
continuous, agrees with $\sigma\circ f$ on $S\setminus A$ and satisfies
$P(S\cap A)\cap\sigma(D')=\varnothing$. Then
\[
 \sigma f(B(a,r)\setminus A)
 \quad\text{and}\quad
 \sigma f(D\setminus\cl B(a,r))
\]
lie in distinct components of $S^n\setminus P(S)$.
\end{lemma}

\begin{proof}
The two sets miss $P(S)$ by the assumptions on $P$ and the
injectivity of $f$. Both are connected. Indeed, a path in $G$
joining two points outside $\cl B(a,r)$ can be made to avoid
this ball by replacing the portion between its first and last
contacts with a slightly larger concentric sphere by an arc of
that sphere. Thus $G\setminus\cl B(a,r)$ is a domain. Deleting
$A$ from this domain or from $B(a,r)$ preserves connectedness,
as shown above.

Choose $x_0\in S\cap D$ and put $\nu=(x_0-a)/r$. For small
$\eps>0$, the segment $\gamma(t)=x_0+t\nu$, $|t|\le\eps$, lies
in $D$ and meets $S$ only at $x_0$. We show that the images of
its endpoints lie in distinct components. Take
$z_*\in D\setminus(S\cup\gamma)$. Stereographic coordinates with
pole $\sigma f(z_*)$ are defined on both $P(S)$ and
$\sigma f(\gamma)$. Denote the coordinate expressions of $P$ and
$\sigma\circ f$ by $P_*$ and $f_*$, respectively. The mapping
\begin{equation}\label{eq:cylinder}
 \mathcal F:S\times[-\eps,\eps]\longrightarrow\R^n,\qquad
 \mathcal F(x,t)=P_*(x)-f_*(\gamma(t))
\end{equation}
has precisely one zero, namely $(x_0,0)$.

We compute its local degree modulo two. Since $P_*=f_*$ near $x_0$
on $S$, we may deform $\mathcal F$ in a fixed neighborhood of
$(x_0,0)$ by setting, for $0\le s\le1$,
\begin{equation}\label{eq:diagonal}
 \mathcal F_s(x,t)=f_*(x-st\nu)-f_*\bigl(x_0+(1-s)t\nu\bigr).
\end{equation}
Both arguments stay in a ball about $x_0$ in $D\setminus\{z_*\}$.
By injectivity, $\mathcal F_s(x,t)=0$ if and only if $x=x_0+t\nu$.
As $x$ lies on $S$ and $\gamma$ meets $S$ only at $x_0$, this
forces $t=0$ and $x=x_0$ throughout the homotopy.
For $s=1$ we obtain $f_*(x-t\nu)-f_*(x_0)$. The differential of
$(x,t)\mapsto x-t\nu$ at $(x_0,0)$ sends $(v,h)$ to $v-h\nu$ and
is invertible on $T_{x_0}S\times\R$. Hence $\mathcal F_1$ is a
local homeomorphism, so that the local degree of $\mathcal F$
is one modulo two.

Put $h_\pm(x)=\mathcal F(x,\pm\eps)/|\mathcal F(x,\pm\eps)|$.
The boundary of the relative fundamental class of the cylinder is
the sum, modulo two, of the fundamental classes of its ends.
By excision at the unique zero and naturality of the boundary map,
\begin{equation}\label{eq:degrees}
 \deg_2 h_-+\deg_2 h_+
   =\deg_2(\mathcal F,(x_0,0))=1
   \pmod{2}.
\end{equation}
See \cite[Sections~2.2 and 3.3]{Hatcher} for the degree and fundamental
class. If $\sigma f(\gamma(-\eps))$ and $\sigma f(\gamma(\eps))$ belonged to
the same component of the open complement of $P(S)$, a path in that
complement would join them. Since $n\ge2$, we could make the path avoid the
chart pole by a detour in a small ball. Moving the subtracted point in
\eqref{eq:cylinder} along this path and normalizing would give a homotopy
between $h_-$ and $h_+$. This contradicts \eqref{eq:degrees}.
\end{proof}

We can now extend $f$ continuously across $A$. Fix $a\in A$ and
take $S_j,P_j$ as in Lemma~\ref{lem:espheres}. By \eqref{eq:eSmall},
$P_j(S_j)$ is contained in a closed spherical cap $C_j$ with
$\diam C_j\to0$. Fix two distinct points in $D$. For large $j$
both lie outside $\cl B(a,r_j)$ and at least one of their images
lies outside $C_j$. Since $S^n\setminus C_j$ is connected,
Lemma~\ref{lem:eSeparate} yields
\[
 \sigma f(B(a,r_j)\setminus A)\subset C_j .
\]
Since $\diam C_j\to0$ and $S^n$ is complete, the limit
$g(a)=\lim_{D\ni x\to a}f(x)$ exists in $\widehat{\R}^n$.
Set $g=f$ on $D$. If $x_i\to x$ in $G$, choose $z_i\in D$ with
\[
 |x_i-z_i|+|\sigma g(x_i)-\sigma f(z_i)|<1/i .
\]
Then $z_i\to x$, so $f(z_i)\to g(x)$ and hence $g(x_i)\to g(x)$.
The continuity of $f^{-1}$ gives $g(A)\cap D'=\varnothing$.
In particular,
Lemma~\ref{lem:eSeparate} now applies to $\sigma g|_{S(a,r)}$
for \emph{every} $0<r<\delta_G(a)$.

\subsection{A logarithmic estimate and injectivity}\label{sec:ecut}

If $g$ identifies two distinct points, the separation lemma
forces their common value to occur on every sufficiently small
sphere about either point. We rule this out by comparing two
bounds for the energy of an averaged logarithmic cutoff. The
lower bound depends on the size of the spheres in the source,
whereas the upper bound tends to zero as the ratio of the cutoff
radii tends to infinity. We will use the same comparison in
Section~\ref{sec:enorm}.

\begin{lemma}\label{lem:eRatio}
Let $B_*=B(p,8R)\subset\R^n$, $0<\tau\le1$ and $p_0,p_1\in B(p,4R)$. Suppose
that $v\in W^{1,n}(B_*)\cap C(B_*)$ and that for every $\tau R/4<r<\tau R/2$,
\begin{equation}\label{eq:lowhigh}
 \min_{S(p_0,r)} v\le 1/4,\qquad \max_{S(p_1,r)} v\ge 3/4 .
\end{equation}
Then $\int_{B_*}|Dv|^n\ge c_n\tau^n$ for some $c_n>0$ depending only on $n$.
\end{lemma}

\begin{proof}
Write $v_*$ for the mean of $v$ on $B_*$ and $E=\int_{B_*}|Dv|^n$. If
$v_*\ge1/2$, then on each sphere $S=S(p_0,r)$ in \eqref{eq:lowhigh},
\[
 1/4\le |v(x)-v_*|+\osc_S v\qquad(x\in S).
\]
Raise this inequality to the $n$th power and integrate over the annulus. By
\eqref{eq:eMorrey} and the Poincar\'e inequality,
\begin{align*}
 c(n)(\tau R)^n
 &\le C(n)\int_{B_*}|v-v_*|^n
 + C(n)\int_{\tau R/4}^{\tau R/2} r^n
              \int_{S(p_0,r)}|Dv|^n\,d\mathcal H^{n-1}\,dr\\
 &\le C(n)R^n E .
\end{align*}
If $v_*<1/2$, apply the same argument to $1-v$ on spheres about $p_1$.
\end{proof}

We will also apply this estimate to two continua in $B(p,4R)$,
each of diameter at least $\tau R$. Suppose $v\le1/4$ on the
first and $v\ge3/4$ on the second. In each continuum choose a
pair of points realizing its diameter and take one of them as
the center. By connectedness the distances to this center fill
an interval containing $[0,\tau R]$. Thus \eqref{eq:lowhigh} holds.

\begin{lemma}\label{lem:ering}
Let $p,p_0,p_1,R,\tau$ be as in Lemma~\ref{lem:eRatio}, with
$B(p,8R)\subset G$. Let $w\in\R^n\setminus D'$ and $0<s<S$.
Suppose that, for every $\tau R/4<r<\tau R/2$, the spheres
$S(p_0,r)$ and $S(p_1,r)$ meet, respectively, the sets
\[
 \{x: |g(x)-w|\le s\},\qquad
 \{x: |g(x)-w|\ge S\},\qquad |\infty-w|=\infty .
\]
Then
\begin{equation}\label{eq:ratioexplicit}
 \log(S/s)\le C\tau^{-n/(n-1)} .
\end{equation}
\end{lemma}

\begin{proof}
We may suppose $m=\log(S/s)\ge1$. On $\widehat{\R}^n$ define
\begin{equation}\label{eq:logtest}
 u(y)=\max\{0,\min\{1,m^{-1}\log(|y-w|/s)\}\},
 \qquad u(w)=0,\quad u(\infty)=1 .
\end{equation}
Set $\widetilde u=Tu$ on $D$ and $\widetilde u=u\circ g$ on $A$.
Then $\widetilde u$ is continuous on $G$ and
\begin{equation}\label{eq:eCut}
 \|\widetilde u-u\circ g\|_{L^\infty(G)}\le K/m,
 \qquad \int_G|D\widetilde u|^n\le C m^{1-n}.
\end{equation}

To prove \eqref{eq:eCut}, let $y=f(x)$ and $k_{D'}(y,z)\le K$.
Since $w\notin D'$, \eqref{eq:basic} yields
\[
 \left|\log\frac{|z-w|}{|y-w|}\right|
 \le \log\left(1+\frac{|z-y|}{\min\{d'(y),d'(z)\}}\right)\le K .
\]
Thus $|u(z)-u(y)|\le K/m$, which gives the first bound upon
averaging. For the energy estimate, observe that $u(z)=u(y)$
unless $e^{-K}s\le |y-w|\le e^KS$. In this range the mean value
theorem applied to the logarithm and \eqref{eq:basic} give
\[
 |u(z)-u(y)|\le\frac{e^K|z-y|}{m|y-w|}
              \le\frac{C d'(y)}{m|y-w|}.
\]
For $v\in E_x$ we have $7|y-w|/8\le|v-w|\le9|y-w|/8$. Thus
\eqref{eq:eMajorant} holds with
\[
 P(v)=\frac{C}{m^n|v-w|^n}
 \mathbf{1}_{\{e^{-K-1}s<|v-w|<e^{K+1}S\}}.
\]
Lemma~\ref{lem:eaverage} gives $\widetilde u\in W^{1,n}_{\rm loc}(G)$.
The limit in \eqref{eq:eEnergy} and continuity of $u\circ g$ give
continuity of $\widetilde u$ across $A$. Polar integration gives
\[
 \int_G |D\widetilde u|^n
 \le \frac{C}{m^n}
 \int_{e^{-K-1}s<|z-w|<e^{K+1}S}\frac{dz}{|z-w|^n}
 \le \frac{C(m+2K+2)}{m^n}.
\]
This proves \eqref{eq:eCut}. If $m\ge4K$, the two hypotheses
on the spheres yield \eqref{eq:lowhigh}. Lemma~\ref{lem:eRatio}
now gives $c_n\tau^n\le Cm^{1-n}$, whence \eqref{eq:ratioexplicit}.
For smaller $m$ the conclusion follows by increasing $C$.
\end{proof}

\begin{proposition}\label{prop:eopen}
The extension $g:G\to\widehat{\R}^n$ is a homeomorphism onto a
proper subdomain of $\widehat{\R}^n$.
\end{proposition}

\begin{proof}
Suppose that $g(a)=g(b)=w$ for distinct $a,b\in G$. Since
$g(A)\cap D'=\varnothing$ and $f$ is one-to-one, $a,b\in A$.
For $0<r<\min\{\delta_G(a),|a-b|\}$ we have
\begin{equation}\label{eq:fiber}
 w\in g(S(a,r)).
\end{equation}
Indeed, otherwise $\sigma(w)$ would have a connected neighborhood
disjoint from the compact set $\sigma g(S(a,r))$. Sequences in $D$
converging to $a$ and $b$ show that this neighborhood meets the
images of both sides of the sphere, contrary to
Lemma~\ref{lem:eSeparate}.

Choose $0<R<\min\{\delta_G(a)/8,|a-b|\}$ and fix a
nondegenerate closed ball $Q=\cl B(q,\rho)\subset B(a,R)\cap D$.
Set $p=a$ and $\tau=\min\{1,2\rho/R\}$. For the radii in
Lemma~\ref{lem:ering}, $S(q,r)\subset Q$ and $S(a,r)$ meets
$g^{-1}(w)$.

If $w$ is finite, take $p_0=a$, $p_1=q$ and $S=\dist(w,f(Q))>0$.
Then \eqref{eq:ratioexplicit} holds for every $0<s<S$, which is
impossible as $s\downarrow0$. If $w=\infty$, interchange the
centers, take any $w_0\in\R^n\setminus D'$ in place of $w$ in
Lemma~\ref{lem:ering}, and put $s=\max_{z\in f(Q)}|z-w_0|$.
Now \eqref{eq:ratioexplicit} holds for every $S>s$, again a
contradiction.

Thus $g$ is one-to-one. By invariance of domain in local charts
\cite[Theorem~2B.3]{Hatcher}, $g$ is a homeomorphism onto an open
set. As $G$ is noncompact, its image cannot be the whole sphere.
\end{proof}

\subsection{Boundary distances in the enlarged domains}\label{sec:enorm}

The preceding argument gives a homeomorphism into the sphere.
We still need to show that, after removing a possible pole,
the image is a proper Euclidean domain and that the estimates
in Lemma~\ref{lem:transfer} hold.

If $\infty\in g(G)$, take any finite $b\notin g(G)$ and replace
$g$ by $J_b\circ g$. This at most doubles the coarse constants of
$f$ by Lemma~\ref{lem:inversion}. Retain the notation
$f,g,D',M,c$ for the resulting data and set
$G'=g(G)$, $K=M\log(8/7)+c$. The proof of
Lemma~\ref{lem:ering} applies to these data as well.

\begin{proposition}\label{prop:ecenter}
There are constants $C\ge1$, $\gamma>0$ and $u_0\in(0,1)$, depending
only on $n,M,c$, with the following property. For each $a\in A$ put
\[
 y=g(a),\qquad R=\delta_G(a),\qquad \Delta=\delta_{G'}(y).
\]
Then $\Delta<\infty$ and, for every $0<u\le u_0$,
\begin{equation}\label{eq:eCenter}
 \begin{split}
 g(B(a,uR))&\subset B(y,Cu^\gamma\Delta),\\
 g^{-1}(B(y,u\Delta))&\subset B(a,Cu^\gamma R).
 \end{split}
\end{equation}
\end{proposition}

\begin{proof}
For $0<r<R$ put
\[
 L(r)=\max_{|x-a|=r}|g(x)-y|,\qquad
 l(r)=\min_{|x-a|=r}|g(x)-y|.
\]
Since $g$ is a homeomorphism and $\cl B(a,r)$ is compact,
$\partial g(B(a,r))=g(S(a,r))$. Thus $l(r)$ is the distance from
$y$ to the complement of $g(B(a,r))$, and $L(r)$ is the maximum
of $|g-y|$ on $\cl B(a,r)$. Both functions are nondecreasing and
\begin{equation}\label{eq:esandwich}
 B(y,l(r))\subset g(B(a,r))\subset B(y,L(r)).
\end{equation}
We first compare the outer radius at scale $2r$ with the inner
radius at scale $r$. We then compare $L(R/1024)$ with $\Delta$
and show that $L$ grows by a fixed factor when the radius is
multiplied by a suitable constant.

\setcounter{claim}{0}
\begin{claim}\label{clm:eweak}
There exists $H=H(n,M,c)\ge2$ such that
\begin{equation}\label{eq:eWeak}
 L(2r)\le H l(r)\qquad(0<r\le R/128).
\end{equation}
\end{claim}
\noindent\emph{Proof of Claim~\ref{clm:eweak}.} Join $y$ to a point of
$g(S(a,r))$ at distance $l(r)$ from $y$ by a segment. By \eqref{eq:esandwich}
this segment lies in $g(\cl B(a,r))$. Next, from a point of $g(S(a,2r))$ at
distance $L(2r)$ from $y$, follow the ray away from $y$ to its first exit
from $g(B(a,3r))$. Such an exit exists by compactness of $g(\cl B(a,3r))$.
The inverse images of the two segments are continua in $\cl B(a,3r)$ of
diameter at least $r$ each. On the first continuum $|g-y|\le l(r)$, whereas
on the second $|g-y|\ge L(2r)$. If $L(2r)>l(r)$, apply
Lemma~\ref{lem:ering} to these continua with $w=y\notin D'$,
$p=a$, $R$ replaced by $r$ and $\tau=1$. We obtain
$\log(L(2r)/l(r))\le C$ by \eqref{eq:ratioexplicit}, proving
\eqref{eq:eWeak}. For $L(2r)\le l(r)$ the assertion is immediate.

Put $r_0=R/1024$.
\begin{claim}\label{clm:enorm}
For some $C=C(n,M,c)\ge1$,
\begin{equation}\label{eq:eNormal}
 \Delta<\infty,\qquad C^{-1}\Delta\le L(r_0)\le H\Delta .
\end{equation}
\end{claim}
\noindent\emph{Proof of Claim~\ref{clm:enorm}.} Fix $0<T<\Delta$ and put
$s=L(r_0)$, $S=e^{-K-1}T$. It suffices to bound $m=\log(S/s)$
from above, so assume $m>\max\{1,4K\}$. Use the cutoff
\eqref{eq:logtest} with $w=y$. By \eqref{eq:eCut},
$\widetilde u\le1/4$ on $\cl B(a,r_0)$. If $|g(x)-y|\ge T$,
then $\widetilde u(x)=1$. In fact, for $x\in D$ all the points
in the averaging ball have images at distance at least $e^{-K}T>S$
from $y$, and on $A$ we have $\widetilde u=u\circ g$.

Thus $\widetilde u=1$ outside the compact subset
$K_T=g^{-1}(\cl B(y,T))$ of $G$. Extending $\widetilde u$ by one
on $G^c$ preserves continuity, local Sobolev regularity and energy.
Choose $q\in\partial G$ with $|q-a|=R$. Every sphere centered
at $q$ meets the complement of $K_T$. Indeed, if
$S(q,r)\subset K_T$, radial projection from $q\notin K_T$ would
retract $K_T$ onto $S(q,r)$. This is impossible since $K_T$ is
homeomorphic to a closed ball and a retract of a contractible
space is contractible.

For $r_0/4<r<r_0/2$ we therefore have $\widetilde u\le1/4$ on
$S(a,r)$ and $\max_{S(q,r)}\widetilde u=1$. These are the bounds
in \eqref{eq:lowhigh} with $p=p_0=a$, $p_1=q$ and $\tau=1/1024$.
Lemma~\ref{lem:eRatio} and \eqref{eq:eCut} yield
\[
 c_n 1024^{-n}\le\int_{B(a,8R)} |D\widetilde u|^n\le C m^{1-n}.
\]
Thus $T\le C L(r_0)$ for every $T<\Delta$. Taking the supremum
gives $\Delta\le C L(r_0)<\infty$. The reverse estimate follows
from $L(r_0)\le H l(r_0/2)\le H\Delta$.

Put $P=2e^{M+c}$.

\begin{claim}\label{clm:egrow}
There exists $\theta=\theta(n,M,c)>1$ such that $L(Pt)\ge\theta L(t)$ for $0<t\le r_0/P$.
\end{claim}
\noindent\emph{Proof of Claim~\ref{clm:egrow}.} Fix such a $t$ and choose
$q\in S(a,t)$ with $|g(q)-y|=L(t)$. Follow the ray from $g(q)$ away from $y$
to its first exit $g(z)$ from $g(B(a,Pt))$. Then $|z-a|=Pt$. Put
$h=|g(z)-g(q)|$. We first show that
\begin{equation}\label{eq:exitdepth}
 \delta_{D'}(g(q))\le2h .
\end{equation}
Indeed, otherwise $g(q),g(z)\in D'$, so $q,z\in D$. By
\eqref{eq:segment}, $k_{D'}(g(q),g(z))\le\log2$. Since $d(q)\le t$
and $|q-z|\ge(P-1)t$, we get the contradiction
\[
 \log P\le\log\left(1+\frac{|z-q|}{d(q)}\right)
 \le k_D(q,z)\le M\log 2+c<\log P .
\]

Let $w\in (D')^c$ be a nearest point to $g(q)$. By \eqref{eq:exitdepth} the
segment $[g(q),g(z)]$ is contained in $\cl B(w,3h)$. Its preimage has
diameter at least $(P-1)t\ge Pt/2$. If $|y-w|>3h$, follow the ray from $y$
away from $w$ to its first exit from $g(B(a,Pt))$. The preimage of this
second segment has diameter at least $Pt$, and every point on the segment is
at distance at least $|y-w|$ from $w$. Apply \eqref{eq:ratioexplicit} at
scale $Pt$ with $s=3h$, $S=|y-w|$ and $\tau=1/2$. We obtain $|y-w|\le Ch$,
which also holds when $|y-w|\le3h$. It follows that
$L(t)\le |y-w|+|w-g(q)|\le (C+2)h=C'h$, and hence
\begin{equation}\label{eq:radialgrowth}
 L(Pt)\ge |g(z)-y|=L(t)+h\ge (1+1/C')L(t).
\end{equation}

This proves Claim~\ref{clm:egrow} with $\theta=1+1/C'$.

\smallskip\noindent\emph{Conclusion of the proof of Proposition~\ref{prop:ecenter}.}
Put $\alpha=\log_2 H$ and $\beta=\log_P\theta$.
Iterating \eqref{eq:eWeak} and \eqref{eq:radialgrowth} gives
\[
 l(2^{-j}r_0)\ge H^{-j-1}L(r_0),\qquad
 L(P^{-j}r_0)\le P^{-j\beta}L(r_0)\qquad(j\ge0).
\]
By monotonicity and \eqref{eq:eNormal} there are $c_1,c_2>0$ depending only on $n,M,c$ such that
\begin{equation}\label{eq:twopowers}
 c_1(t/R)^\alpha\Delta\le l(t)\le L(t)
 \le c_2(t/R)^\beta\Delta\qquad (0<t\le r_0).
\end{equation}
For the first inclusion in \eqref{eq:eCenter} take $t=uR$. For the second
take $t=R(u/c_1)^{1/\alpha}$, so that $u\Delta\le l(t)$. Choose
\[
 u_0=\min\{1024^{-1},c_1\,1024^{-\alpha}\},\qquad
 \gamma=\min\{\beta,1/\alpha\},\qquad C=\max\{1,c_2,c_1^{-1/\alpha}\}.
\]
For $0<u\le u_0$ both radii are at most $r_0=R/1024$. The
inclusions in \eqref{eq:eCenter} now follow from \eqref{eq:esandwich}
and \eqref{eq:twopowers}.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:eucl}]
The case $A=\varnothing$ is immediate. Otherwise, the extension
$g$ in Proposition~\ref{prop:eopen} is unique by density. It takes
the value $\infty$ at most once by injectivity and omits this
value precisely when \eqref{eq:B} holds. After the normalization
above, Proposition~\ref{prop:ecenter} gives $\Delta<\infty$ at
each $a\in A$, so $G'$ is a proper domain. The two estimates
in \eqref{eq:eCenter} now allow us to apply Lemma~\ref{lem:transfer}.
This proves both assertions for coarsely quasihyperbolic mappings.

If $f$ is $\ph$-solid, then \eqref{eq:coarse} supplies coarse
constants depending only on $\ph$. When an inversion is needed,
the normalized mapping is solid with control $2\ph(2t)$ by
Lemma~\ref{lem:inversion}. Thus the constants in
\eqref{eq:eCenter}, and hence the control function in
\eqref{eq:phi1}, depend only on $n$ and $\ph$.
\end{proof}

\subsection{Finite-dimensional normed spaces}\label{sec:efinite}

To pass from Euclidean domains to normed spaces, we choose
coordinates in which both changes of norm have bounds depending
only on the dimension.

\begin{corollary}\label{cor:fixedn}
Let $X$ be an $n$-dimensional real normed space, $n\ge2$, $G\subsetneq X$ a
domain and $A$ relatively closed in $G$ with $\mathcal H^{n-1}(A)=0$. Then
$D=G\setminus A$ is a dense subdomain. For every $\ph$-solid homeomorphism
$f:D\to D'$ onto a proper domain in a real Banach space $Y$, the conclusions
\textup{(1)} and \textup{(2)} of Theorem~\ref{thm:flat} hold with control
depending only on $n,\ph$.
\end{corollary}

\begin{proof}
Fix coordinates in $X$ and choose $e_1,\ldots,e_n$ in its closed unit ball so
as to maximize the absolute value of the determinant. If $x=\sum_i x_i e_i$
and $\|x\|\le1$, replacing $e_i$ by $x$ in the determinant gives $|x_i|\le1$.
Hence each coordinate functional has norm one. Since $\|x\|\le\sum_i|x_i|$,
the coordinate mapping $T_X x=(x_1,\ldots,x_n)$ satisfies
\begin{equation}\label{eq:auerbach}
 n^{-1/2}\|x\|\le |T_X x|_2\le n^{1/2}\|x\|.
\end{equation}
Hence $\mathcal H^{n-1}(T_X A)=0$, and \eqref{eq:eProj} gives the asserted
density and connectedness. Since $D'$ is locally compact, $Y$ is finite
dimensional, and invariance of dimension gives $\dim Y=n$. Construct $T_Y$ in
the same way. By \eqref{eq:auerbach} both coordinate changes and their
inverses are $n$-quasihyperbolic on proper domains. Thus $T_Y f T_X^{-1}$ is
solid with control $t\mapsto n\ph(nt)$.

Theorem~\ref{thm:eucl} now gives a homeomorphic extension into
$\widehat{\R}^n$. If it has no pole, returning to the
original norms gives the assertion directly.

Suppose that the extension has a pole. Returning to $Y\cup\{\infty\}$,
choose a finite point $b$ outside the extended image. The change
of coordinates need not commute with inversion. We therefore
form $J_b\circ f$ using the original norm of $Y$. This mapping
has finite limits on $A$ and is solid with control depending
only on $\ph$ by Lemma~\ref{lem:inversion}. Applying the
finite-valued case of Theorem~\ref{thm:eucl} in coordinates to
$J_b\circ f$ gives the required control
and properness of the extended image.
\end{proof}

In particular, this applies to subsets of affine $m$-planes
when $m\le n-2$. In Section~\ref{sec:uniform} we shall estimate the
extension in the original norms, with control depending only
on $m$ and $\ph$.

\section{Removability in infinite-dimensional Banach spaces}\label{sec:open}
In Section~\ref{sec:eucl} we used invariance of domain to show that
the continuous injective extension of $f$ is open. In infinite
dimensions even a bi-Lipschitz extension may fail to be open
(Example~\ref{ex:two}). We show that the covering condition
\eqref{eq:N} gives a quantitative form of openness. This will
yield the infinite-dimensional case of Theorem~\ref{thm:flat}
and the sufficiency of the dimension condition in
Theorem~\ref{thm:affine}. For related results on uniform
domains see \cite{HVW13,ZP23}.

\begin{theorem}\label{thm:positive}
Let $G\subsetneq X$ and $D'\subsetneq Y$ be domains in
infinite-dimensional real Banach spaces. Suppose that $A$ is
relatively closed in $G$ and satisfies \eqref{eq:N}. Then
$D=G\setminus A$ is a dense subdomain of $G$, and a $\ph$-solid
mapping $f:D\to D'$ has a solid extension to $G$ if and only if
\eqref{eq:B} holds.

The extension $g:G\to G'\subsetneq Y$ is unique and $\ph_1$-solid, where
$\ph_1$ depends only on $\ph$. Moreover, $g(A)$ satisfies
\eqref{eq:N} in $G'$. If $f$ is freely $\ph$-quasiconformal, then
$g$ is freely $\ph_1$-quasiconformal.
\end{theorem}

The proof uses two estimates at each $a\in A$. We first bound
the oscillation of $f$ on $D\cap\cl B(a,t)$ and obtain a limit
$g(a)$. We then show that the image of a larger ball about $a$
contains a ball about $g(a)$ of radius comparable to the oscillation
bound. These estimates hold for coarsely quasihyperbolic mappings.
To obtain solidity we need them also for $g^{-1}$ at radii
comparable to $\delta_{G'}(g(a))$. Lemmas~\ref{lem:trace} and
\ref{lem:radius} provide the required covering condition in $G'$.

\subsection{Limits at points of the deleted set}\label{sec:osc}
Throughout this section $X$ and $Y$ are infinite dimensional.
As in Section~\ref{sec:cover}, write $\mu=\dens X=\dens Y$.
In this subsection and the next we allow $G=X$. Let $A$ be relatively
closed in $G$, let $D=G\setminus A$ and $D'$ be proper domains, and
suppose that a homeomorphism $f:D\to D'$ satisfies \eqref{eq:bound} with $\Phi(t)=Mt+c$.
Write $d=\delta_D$, $d'=\delta_{D'}$ and $M_0=1+\Phi(1)$. Fix $a\in A$
and $R>0$ as in \eqref{eq:local}. For $0<t<R/8$, let $p_t$ be
any point as in \eqref{eq:pt}, so that
$\|p_t-a\|\le t$ and $t/16\le d(p_t)\le t$. Put
\begin{equation}\label{eq:wt}
 w_t=f(p_t),\qquad b_t=d'(w_t).
\end{equation}
The difficulty in comparing $f(x)$ with $w_t$ is that
$k_D(x,p_t)$ can be arbitrarily large for $x\in D\cap\cl B(a,t)$.
Starting at $f(x)$, we choose points of $D'$ whose boundary
distances double at each step. We compare $p_t$ with the first
preimage whose distance to $\partial D$ is at least $t$.

Put $S_0=\Phi(16)$. Choose $\eps>0$, depending only on $\Phi$, so that
$e^{S_0}\eps<1/8$ and Proposition~\ref{prop:paths}\,\textup{(1)} applies
in $D\cap B(a,\eps R)$. For $x_0=x$ in this set, write $y_i=f(x_i)$
and choose successive points satisfying
\begin{equation}\label{eq:doubling}
 d'(y_{i+1})=2d'(y_i),\qquad k_{D'}(y_i,y_{i+1})\le16,\qquad
 x_{i+1}=f^{-1}(y_{i+1}).
\end{equation}
Stop at the first $i$ for which $x_i\notin B(a,\eps R)$.
By \eqref{eq:ball} and $d(x_i)\le\|x_i-a\|$, each step satisfies
$\|x_{i+1}-a\|\le e^{S_0}\|x_i-a\|<R/8$. Furthermore,
\eqref{eq:basic}, \eqref{eq:coarse} and \eqref{eq:doubling} give
\[
 k_D(x_i,x_{i+1})\le S_0,\qquad
 k_D(x_i,x_j)\ge M_0^{-1}|i-j|\log 2-1.
\]
All the $x_i$ lie in $B(a,R/8)$, so \eqref{eq:detour} holds for
every pair. Thus Lemma~\ref{lem:chain} applies to every finite part of the
sequence with a constant $C_0$ depending only on $\Phi$.

\begin{lemma}\label{lem:exit}
There exist $c_0,\kappa,\alpha>0$ and $C\ge1$, depending only on
$\Phi$, with the following property. If $\|x-a\|\le t\le\kappa R$ and
the sequence \eqref{eq:doubling} starting at $x$ terminates, then
\begin{equation}\label{eq:high}
 \max_i d(x_i)\ge c_0R
\end{equation}
and
\begin{equation}\label{eq:comparison}
 \|f(x)-w_t\|\le C b_t,\qquad
 d'(f(x))\le C\left(\frac{d(x)}{t}\right)^\alpha b_t.
\end{equation}
\end{lemma}

\begin{proof}
Take $\kappa=c_0=\eps/(2C_0)$. The first and last points are at least
$\eps R/2$ apart, so \eqref{eq:high} follows from \eqref{eq:sum}. Let
$n$ be the least index for which $d(x_n)\ge t$. Such an index exists
by \eqref{eq:high}, and $\max_{0\le i\le n}d(x_i)\le e^{S_0}t$ by
\eqref{eq:ball}. Since $d(p_t)\ge t/16$, \eqref{eq:sum} on $[0,n]$ and
\eqref{eq:detour} give
\begin{equation}\label{eq:cross}
 \|x_n-a\|\le (1+C_0 e^{S_0})t,\qquad
 k_D(x_n,p_t)\le C_1:=12\log\bigl(1+16(2+C_0e^{S_0})\bigr).
\end{equation}
Since $k_{D'}(y_n,w_t)\le\Phi(C_1)$, \eqref{eq:ball} gives
\[
 e^{-\Phi(C_1)}b_t\le d'(y_n)\le e^{\Phi(C_1)}b_t,\qquad
 \|y_n-w_t\|\le(e^{\Phi(C_1)}-1)b_t .
\]
On the other hand, \eqref{eq:doubling} gives
\[
 \|y_0-y_n\|\le(e^{16}-1)\sum_{i=0}^{n-1}d'(y_i)
 \le(e^{16}-1)d'(y_n).
\]
Combining these inequalities gives the first estimate in
\eqref{eq:comparison}. For the second, observe that
$t\le e^{nS_0}d(x)$ and hence
\[
 d'(y_0)=2^{-n}d'(y_n)\le
 e^{\Phi(C_1)}\bigl(d(x)/t\bigr)^\alpha b_t,\qquad
 \alpha=(\log 2)/S_0 .
\]
\end{proof}

\begin{lemma}\label{lem:terminate}
Suppose that $f$ is bounded on $D\cap B(a,R/4)$ or that $f$ admits a
continuous extension $g:G\to Y$. Then every sequence \eqref{eq:doubling}
terminates. In either case, for $0<s\le t\le\kappa R$ we have
\begin{equation}\label{eq:osc}
 \sup_{x\in D\cap\cl B(a,t)}\|f(x)-w_t\|\le Cb_t,\qquad
 b_s\le C(s/t)^\alpha b_t .
\end{equation}
The constants are those of Lemma~\ref{lem:exit}.
\end{lemma}

\begin{proof}
If the sequence is infinite, then
$\|y_i-w\|\ge d'(y_i)=2^id'(y_0)$ for each $w\in Y\setminus D'$.
Consequently $\|y_i\|\to\infty$, excluding boundedness. But
\eqref{eq:sum} gives
\[
 \sum_{i=0}^{n-1}\|x_{i+1}-x_i\|
 \le C_0\max_{0\le i\le n}d(x_i)\le C_0\eps R
 \qquad (n\ge1).
\]
Hence $(x_i)$ converges to a point of $\cl B(a,\eps R)\subset G$,
which precludes a continuous extension. Thus the sequence terminates
in either case. Applying \eqref{eq:comparison} to $x\in D\cap\cl B(a,t)$
and then to $p_s$, with $d(p_s)\le s$, gives \eqref{eq:osc}.
\end{proof}

Condition~\eqref{eq:B} gives only one sequence tending to $a$
with bounded image. We first use this sequence to prove that
$b_t\to0$. The comparison with $w_t$ then gives boundedness
throughout $D\cap B(a,t)$ for small $t$.

\begin{lemma}\label{lem:limit}
If \eqref{eq:B} holds at $a$, then $f$ is bounded on $D\cap B(a,r)$
for some $r>0$ and $\lim_{D\ni x\to a} f(x)$ exists in $\partial D'$.
\end{lemma}

\begin{proof}
First we show that for each $N>0$,
\begin{equation}\label{eq:small}
 x_j\in D,\qquad x_j\to a,\qquad \|f(x_j)\|\le N
 \quad\Longrightarrow\quad d'(f(x_j))\to0 .
\end{equation}
If this fails, pass to a subsequence with $d'(f(x_j))\ge b>0$.
Fix $q\in D'$ and $w\in Y\setminus D'$. Since
$\|f(x_j)-q\|\le N+\|q\|$ and $d'(f(x_j))\le N+\|w\|$,
Proposition~\ref{prop:paths}\,\textup{(2)} applies with
\[
 L=\max\{1,(N+\|q\|)/b\},\qquad
 c_*=\min\{1,d'(q)/(N+\|w\|)\}.
\]
Hence $k_{D'}(f(x_j),q)$ is bounded for all sufficiently large $j$. This
contradicts \eqref{eq:bound} since $k_D(x_j,f^{-1}(q))\to\infty$ by
\eqref{eq:basic}.

By \eqref{eq:B} choose $N\ge1$ and a sequence $\xi_j\to a$ in $D$ with
$\|f(\xi_j)\|\le N$. By \eqref{eq:small}, after decreasing $R$ we may
assume that
\[
 d'(f(x))<N/(4e^{16})\qquad
 (x\in D\cap B(a,R),\ \|f(x)\|\le3N).
\]
For any $x_0\in D\cap B(a,\eps R)$ with $\|y_0\|\le2N$, the sequence
in \eqref{eq:doubling} satisfies $\|y_i\|\le3N$ throughout. Indeed, if
this holds up to $j-1$, then
\[
 \|y_j-y_0\|\le(e^{16}-1)\sum_{i<j}d'(y_i)
 \le 2e^{16}d'(y_{j-1})<N/2.
\]
Thus $\|y_j\|<3N$, completing the induction. Since $d'(y_i)$
doubles at each step, the sequence terminates.

For $0<t\le\kappa R$ start \eqref{eq:doubling} at some
$\xi_j\in\cl B(a,t)$. By Lemma~\ref{lem:exit} there is a least
index $n=n(t)$ with $d(x_n)\ge t$. By \eqref{eq:cross} and
\eqref{eq:ball},
\[
 \|x_n-a\|\le(1+C_0e^{S_0})t,\qquad
 b_t\le e^{\Phi(C_1)}d'(y_n).
\]
Since $\|y_n\|\le3N$, \eqref{eq:small} implies $b_t\to0$ as $t\downarrow0$.

Now choose $t>0$ so small that $3t\le\kappa R$ and $2Cb_{3t}<N$.
We claim that $\|f(z)\|<2N$ for all $z\in D\cap B(a,t)$.
Otherwise, join a point $z$ with $\|f(z)\|\ge2N$ in this set to
$\xi_j\in B(a,t)$ by the polygonal path of Lemma~\ref{lem:detour}.
This path lies in $\cl B(a,3t)$ since the translation has length at
most $2t$. It contains a point $u$ with $\|f(u)\|=2N$.
The constructions starting at $u$ and at $\xi_j$ both terminate.
By \eqref{eq:comparison},
\[
 N\le\|f(u)-f(\xi_j)\|
 \le\|f(u)-w_{3t}\|+\|w_{3t}-f(\xi_j)\|\le2Cb_{3t}<N,
\]
a contradiction. After decreasing $R$ we can apply
Lemma~\ref{lem:terminate}. Thus $\diam f(D\cap B(a,s))\le2Cb_s\to0$
as $s\downarrow0$. Completeness of $Y$ and \eqref{eq:small}
give the desired limit in $\partial D'$.
\end{proof}

\subsection{The homeomorphic extension}\label{sec:homeo}
The estimate \eqref{eq:osc} places $f(D\cap\cl B(a,t))$ in a
ball about $w_t$. For openness we need the reverse inclusion
after enlarging the ball in the source. We first control the
preimages of the points in $D'\cap B(w_t,Lb_t)$. For a point
of this ball outside $D'$ we construct a sequence approaching
it whose preimages converge in $\cl B(a,C_Lt)$.

\begin{lemma}\label{lem:lift}
Assume \eqref{eq:local}. Suppose that $f$ is bounded on $D\cap
B(a,R/4)$ or that $f$ admits a continuous extension $g:G\to Y$.
For each
$L\ge1$ there exist $C_L\ge1$ and $0<\kappa_L\le\kappa$ depending only
on $\Phi,L$, with $C_L\kappa_L<1/8$, such that for $0<t\le\kappa_L R$,
\begin{equation}\label{eq:lift}
 f^{-1}\bigl(D'\cap B(w_t,Lb_t)\bigr)\subset\cl B(a,C_Lt).
\end{equation}
Moreover, for each $z\in B(w_t,Lb_t)\setminus D'$ there is a sequence
$x_j\in D\cap\cl B(a,C_Lt)$ converging to a point $u\in A$ with
$f(x_j)\to z$.
\end{lemma}

\begin{proof}
Fix $z\in B(w_t,Lb_t)$ and put $r_i=2^{-i}b_t$ for $i\in\Z$.
We shall approach $z$ from $w_t$ in steps of decreasing size.
To keep the preimages near $a$, we first prepend a finite sequence
so that \eqref{eq:middle} can be applied at $p_t$.

Start \eqref{eq:doubling} at $p_t$. By Lemma~\ref{lem:terminate}
the sequence is finite. Choose $m$ such that $d(x_m)$ is maximal
and reverse the order up to this index. With $X_i=x_{-i}$ and
$Y_i=f(X_i)$, we obtain from \eqref{eq:high}
\begin{equation}\label{eq:reverse}
 d(X_{-m})\ge c_0R,\qquad X_0=p_t,\qquad
 d'(Y_i)=r_i\quad(-m\le i\le0).
\end{equation}

For the forward sequence start with $Y_0=w_t$. As long as
$X_i$ is sufficiently close to $a$, apply
Proposition~\ref{prop:paths}\,\textup{(3)} with $c_*=1$, $r=r_i$ and target $z$
to obtain
\begin{equation}\label{eq:iterate}
 \|Y_{i+1}-z\|\le r_{i+1},\qquad d'(Y_{i+1})\ge r_{i+1}/8,
 \qquad k_{D'}(Y_i,Y_{i+1})\le16+4L .
\end{equation}
Write $X_{i+1}=f^{-1}(Y_{i+1})$. We stop at the first $j\ge1$ with
$d'(Y_j)\ge2r_j$. In this case $z\in D'$ and $k_{D'}(Y_j,z)\le\log 2$ by
\eqref{eq:segment}. For the preceding steps the bounds on
$\|Y_i-z\|$ and $d'(Y_i)$ follow from \eqref{eq:iterate}.

Each finite sequence so obtained satisfies
\begin{equation}\label{eq:levels}
 r_i/8\le d'(Y_i)\le B_Lr_i\quad(-m\le i\le j),\qquad B_L=2L+6.
\end{equation}
Indeed, $d'(Y_1)\le b_t+Lb_t+r_1=(2L+3)r_1$. For $i\ge2$ we have
$d'(Y_{i-1})<2r_{i-1}$, whence $d'(Y_i)\le 2r_{i-1}+r_{i-1}+r_i=7r_i$.
For $-m\le i<\ell\le j$, \eqref{eq:basic} and \eqref{eq:levels} give
\begin{equation}\label{eq:levsep}
 k_{D'}(Y_i,Y_\ell)\ge\log\frac{d'(Y_i)}{d'(Y_\ell)}
 \ge (\ell-i)\log2-\log(8B_L).
\end{equation}
Thus \eqref{eq:bound} gives the two estimates in \eqref{eq:chain}
for the entire finite sequence of preimages, with
\[
 S=\Phi(16+4L),\qquad \beta=M_0^{-1}\log 2,\qquad
 B=1+M_0^{-1}\log(8B_L).
\]
Let $C_2$ be the corresponding constant in Lemma~\ref{lem:chain}.
Choose $\eps_1>0$ so that $e^S\eps_1<1/8$ and
Proposition~\ref{prop:paths}\,\textup{(3)} applies whenever
$\|X_i-a\|<\eps_1R$. Choose $\kappa_L\le\kappa$ so small that
\begin{equation}\label{eq:scale}
 C_2\kappa_L<c_0,\qquad (1+C_2^2)\kappa_L<\eps_1 .
\end{equation}

We verify that the construction can be continued until the
stopping condition is met, possibly indefinitely. For this it
suffices to prove inductively that $\|X_j-a\|<\eps_1R$ for $j\ge0$.
This holds for $X_0=p_t$ by \eqref{eq:scale}. If it holds up
to $j-1$, then $\|X_j-a\|\le e^S\|X_{j-1}-a\|<R/8$ by
\eqref{eq:ball}. Thus \eqref{eq:detour} holds for every pair
of terms from $-m$ to $j$. For each $1\le i\le j$, applying
\eqref{eq:middle} at $0$ on $[-m,i]$ yields
\[
 \min\{d(X_{-m}),d(X_i)\}\le C_2d(X_0)\le C_2t<c_0R .
\]
In view of \eqref{eq:reverse}, this implies $d(X_i)\le C_2t$ for $0\le
i\le j$. Hence \eqref{eq:sum} on $[0,j]$ yields
\begin{equation}\label{eq:stay}
 \sum_{i=0}^{j-1}\|X_{i+1}-X_i\|\le C_2^2t,\qquad
 \|X_j-a\|\le(1+C_2^2)t<\eps_1R .
\end{equation}
This completes the induction.

If the sequence terminates at $j$, then $k_D(X_j,f^{-1}(z))\le\Phi(1)$.
By \eqref{eq:ball} and \eqref{eq:stay} we may take
$C_L=1+C_2^2+C_2e^{\Phi(1)}$ in \eqref{eq:lift}, decreasing $\kappa_L$
further so that $C_L\kappa_L<1/8$.

Otherwise \eqref{eq:iterate} and \eqref{eq:levels} give $Y_j\to z$ and
$d'(Y_j)\to0$. Hence $z\notin D'$. The first estimate in
\eqref{eq:stay} makes $(X_j)$ a Cauchy sequence with limit $u\in\cl
B(a,C_Lt)\subset G$. If $u\in D$, continuity gives $z=f(u)\in D'$, a
contradiction. Thus $u\in A$.
\end{proof}

Suppose \eqref{eq:B} holds at $a$ and denote the limit in
Lemma~\ref{lem:limit} by $g(a)$. Then for every sequence $(x_j)$ in
$D$,
\begin{equation}\label{eq:uniqueapproach}
 f(x_j)\to g(a)\quad\Longrightarrow\quad x_j\to a .
\end{equation}
Indeed, decrease $R$ so that $f$ is bounded on $D\cap B(a,R/4)$. Take
$L=C+2$ with $C$ as in \eqref{eq:osc}. Since $\|g(a)-w_t\|\le Cb_t$,
for each fixed $0<t\le\kappa_L R$ we have $f(x_j)\in B(w_t,Lb_t)$ for
all large $j$. Now \eqref{eq:lift} gives $\limsup_j\|x_j-a\|\le C_Lt$.
Let $t\to0$ to obtain \eqref{eq:uniqueapproach}. We use this
local implication again in Section~\ref{sec:pole}.

\begin{proposition}\label{prop:homeo}
Suppose that \eqref{eq:B} holds throughout $A$ and that each $a\in A$
admits a radius $R=R(a)>0$ satisfying \eqref{eq:local}. Then $f$ has a unique
continuous extension $g:G\to Y$, and $g$ is a homeomorphism onto a
domain $G'$ in $Y$.
\end{proposition}

\begin{proof}
Put $g=f$ on $D$ and $g(a)=\lim_{D\ni x\to a}f(x)$ for $a\in A$
by Lemma~\ref{lem:limit}. Given $u_j\to u$ in $G$, choose $x_j\in D$
with $\|x_j-u_j\|+\|f(x_j)-g(u_j)\|<1/j$. Then $x_j\to u$, so
$f(x_j)\to g(u)$ and $g(u_j)\to g(u)$. Uniqueness follows by density.
Since $g(A)\subset\partial D'$, it remains to check injectivity
on $A$. If $g(a)=g(b)$ for $a,b\in A$, take a sequence in $D$
tending to $b$. By \eqref{eq:uniqueapproach} it also tends to $a$,
so $a=b$.

Fix $a\in A$, $R$ as in \eqref{eq:local} and $L=C+2$. Since
$g$ is continuous, Lemmas~\ref{lem:terminate} and \ref{lem:lift}
apply. By \eqref{eq:osc} and continuity, for $0<t\le\kappa_L R$,
\[
 g\bigl(\cl B(a,t)\bigr)\subset\cl B(w_t,Cb_t)
 \subset\cl B(g(a),2Cb_t).
\]
Conversely, for $z\in B(w_t,Lb_t)\cap D'$, \eqref{eq:lift} gives
$f^{-1}(z)\in\cl B(a,C_Lt)$. Each remaining point of $B(w_t,Lb_t)$
equals $g(u)$ for some $u\in A\cap\cl B(a,C_Lt)$ by the second
part of Lemma~\ref{lem:lift}. Hence by \eqref{eq:osc},
\begin{equation}\label{eq:open}
 B(g(a),b_t)\subset B(w_t,Lb_t)
 \subset g\bigl(\cl B(a,C_Lt)\bigr)\qquad(0<t\le\kappa_LR).
\end{equation}
Given any neighborhood $U$ of $a$, choose $t$ so small that
$\cl B(a,C_Lt)\subset U$. Then $B(g(a),b_t)\subset g(U)$.
Thus $g$ is open at each point of $A$. On $D$ it is open since
$D'$ is open in $Y$. Consequently $G'=g(G)$ is a domain and
$g^{-1}$ is continuous.
\end{proof}

\subsection{The covering condition in the extended image}\label{sec:radius}
Suppose henceforth that $G\subsetneq X$, $A\ne\varnothing$ and
that \eqref{eq:N}, \eqref{eq:bound} and \eqref{eq:B} hold.
By Lemma~\ref{lem:detour} and the observation following it, $D$
is a dense subdomain of $G$. Let $g:G\to G'$ be the homeomorphism
of Proposition~\ref{prop:homeo} and put
\[
 h=g^{-1},\qquad A'=g(A)=G'\setminus D' .
\]
To apply Lemma~\ref{lem:transfer}, we must pass from the
scale $b_t$, defined using $D'$, to the boundary distance in
$G'$. The gap between the radii $Cb_t$ and $(C+2)b_t$ gives
the required lower bound. We keep the convention
$\delta_Y\equiv\infty$.

\begin{lemma}\label{lem:inner}
Suppose that \eqref{eq:local} holds at $a\in A$ with radius $R$.
Choose $p_t,w_t,b_t$ as in \eqref{eq:pt} and \eqref{eq:wt}.
There exist $C\ge1$, $\alpha>0$ and $0<\theta<1/8$, depending
only on $\Phi$, such that for $0<s\le t\le\theta R$,
\begin{align}
 b_s&\le C(s/t)^\alpha b_t,\label{eq:power}\\
 g\bigl(\cl B(a,t)\bigr)&\subset\cl B(w_t,Cb_t),\qquad
 B(w_t,(C+2)b_t)\subset G'.\label{eq:inner}
\end{align}
In particular, for $\|x-a\|\le t$,
\begin{equation}\label{eq:innerk}
 \delta_{G'}(g(x))\ge 2b_t,\qquad
 k_{G'}(g(x),w_t)\le C/2\quad\text{if }G'\ne Y .
\end{equation}
The same assertions hold for $h$ at $a'\in A'$ whenever
\eqref{eq:local} holds there with $(G,A,D)$ replaced by
$(G',A',D')$, even if $G'=Y$.
\end{lemma}

\begin{proof}
Take $C$ as in Lemma~\ref{lem:terminate}, $L=C+2$ and
$\theta=\kappa_L$. Then \eqref{eq:osc} gives \eqref{eq:power}
and, by continuity, the first inclusion in \eqref{eq:inner}.
The second follows from \eqref{eq:open}, by Lemma~\ref{lem:lift}.
On $[g(x),w_t]$ we have $\delta_{G'}\ge2b_t$. As the segment has
length at most $Cb_t$, integration gives \eqref{eq:innerk} if
$G'\ne Y$. The argument applies equally to $h$ under the local
hypothesis, since $h|_{D'}=f^{-1}$ satisfies \eqref{eq:bound} and
$h$ is continuous on $G'$.
\end{proof}

The difficulty in applying this lemma to $h$ is that
\eqref{eq:N} is known only for $A$. We first prove that $g$
is uniformly continuous on the part of $A$ in each bounded
$k_G$-ball. This gives \eqref{eq:local} for $h$ with a radius
that may initially depend on the point.

\begin{lemma}\label{lem:trace}
Let $K=A\cap\cl B_{k_G}(p,R)$, where $p\in G$ and $0<R<\infty$.
Then $g|_K$ is uniformly continuous in the norm metrics and
$g(K)\in\net_\mu$.
\end{lemma}

\begin{proof}
We may assume that $K\ne\varnothing$. Put
\[
 \delta_*=e^{-R-1}\delta_G(p),\qquad t_0=\theta\delta_*/2,\qquad
 L=2(R+1)e^{R+1}\delta_G(p).
\]
At each $a\in K$ take the local radius $\delta_*/2$ and denote
the quantities in \eqref{eq:pt} and \eqref{eq:wt} by $p_t(a)$
and $b_t(a)$. We show that the points $p_{t_0}(a)$ have bounded
$k_D$-diameter.

Given $a,b\in K$, join each to $p$ in $G$ by a path of
quasihyperbolic length at most $R+1$. Adjoining the segments
$[p_{t_0}(a),a]$ and $[b,p_{t_0}(b)]$ gives a path $\gamma$ from
$p_{t_0}(a)$ to $p_{t_0}(b)$. By \eqref{eq:segment} and
\eqref{eq:ball}, $\gamma\subset\cl B_{k_G}(p,R+1)$,
$\delta_G\ge\delta_*$ on $\gamma$, and $\ell(\gamma)\le L+2t_0$.

Set $l=t_0/32$. By compactness of the trace of $\gamma$ and
\eqref{eq:N}, there is an $l/8$-net of
\[
 \gamma\cup\bigl(A\cap\cl B_{k_G}(p,R+2)\bigr)
\]
of cardinality less than $\mu$. By Riesz's lemma choose a unit
vector $v$ at distance greater than $3/4$ from the closed linear
span of the net. For $x\in\gamma$ and $u\in A\cap\cl B_{k_G}(p,R+2)$,
approximation of both points by the net gives
\[
 \|x+lv-u\|\ge 3l/4-2(l/8)=l/2 .
\]
Every other point of $D^c$ is at distance at least $\delta_*/2$
from $\gamma$ by \eqref{eq:segment}. Thus $d\ge l/2$ on $\gamma+lv$.
On the two segments joining corresponding endpoints we have
$d\ge t_0/16-l=l$. Consequently
\[
 k_D(p_{t_0}(a),p_{t_0}(b))\le 2+2(L+2t_0)/l=:M_R .
\]
Fix $a_*\in K$. By \eqref{eq:bound} and \eqref{eq:basic},
$b_{t_0}(a)\le e^{\Phi(M_R)}b_{t_0}(a_*)=:B_R$ for all $a\in K$.
For $0<s=\|a-b\|\le t_0$, Lemma~\ref{lem:inner} now gives
\[
 \|g(a)-g(b)\|\le2Cb_s(a)\le2C^2B_R(s/t_0)^\alpha.
\]
Hence $g|_K$ is uniformly continuous, and $g(K)\in\net_\mu$
by \eqref{eq:N}.
\end{proof}

To obtain a radius comparable to $\delta_{G'}(y)$, put
\begin{equation}\label{eq:rho}
 \rho(y)=\sup\{0<r<\delta_{G'}(y):
             A'\cap\cl B(y,r)\in\net_\mu\}.
\end{equation}
For $y\in G'$ the continuity of $h$ puts the preimage of a
sufficiently small closed ball about $y$ in a bounded $k_G$-ball.
Thus $\rho(y)>0$ by Lemma~\ref{lem:trace}. Since $\net_\mu$ is
closed under taking subsets, each $0<s<\rho(y)$ is admissible
in \eqref{eq:rho}. The inclusion
$\cl B(z,s-\|z-y\|)\subset\cl B(y,s)$ yields
\begin{equation}\label{eq:rho-lower}
 \rho(z)\ge s-\|z-y\|\qquad(\|z-y\|<s<\rho(y)).
\end{equation}
In particular, $\rho$ is bounded below by a positive number in
a neighborhood of each point of $G'$.

\begin{lemma}\label{lem:radius}
If \eqref{eq:N} holds, then for every $y\in G'$,
\begin{equation}\label{eq:rhoest}
 \rho(y)\ge \delta_{G'}(y)/10 .
\end{equation}
\end{lemma}

\begin{proof}
Suppose that $r_0=\rho(y_0)<\delta_{G'}(y_0)/10$ for some $y_0\in G'$.
Given $y_j$ and $r_j=\rho(y_j)$, choose, if possible,
$y_{j+1}\in B(y_j,3r_j)$
with $\rho(y_{j+1})<r_j/2$. Since
$3\sum_{i=0}^j r_i<6r_0$, all these balls lie in $B(y_0,6r_0)$.
An infinite sequence would converge to a point of
$\cl B(y_0,6r_0)\subset G'$, contrary to \eqref{eq:rho-lower}.
At the last point $y$ we therefore have, with $r=\rho(y)$,
\begin{equation}\label{eq:selected}
 \delta_{G'}(y)>4r,\qquad \rho(z)\ge r/2\quad(z\in B(y,3r)).
\end{equation}

Fix $0<\tau<\min\{1/100,\theta/20\}$. We claim that
\[
 E=A'\cap\cl B(y,(1+\tau)r)\in\net_\mu.
\]
This contradicts the definition of $r$. By Lemma~\ref{lem:trace}
it suffices to prove that $h(E)$ has finite $k_G$-diameter.

Given $a_1',a_2'\in E$, we move both points towards $y$ and
then translate the joining segment off $A'$. The first move
allows us to use a net in a ball of radius strictly less than $r$.
Put
\[
 v_i=y+(1-3\tau)(a_i'-y)\quad(i=1,2),\qquad
 K'=A'\cap\cl B(y,(1-\tau/2)r).
\]
Since $K'\in\net_\mu$, choose a $\tau r/64$-net of $K'$ of
cardinality less than $\mu$. By Riesz's lemma there is a unit
vector $u$ at distance greater than $3/4$ from the closed linear
span of the net and $v_1,v_2$. Set $q_i=v_i+\tau r u$. Since
$\|v_i-y\|\le(1-2\tau)r$, we have
\begin{equation}\label{eq:qi}
 \|q_i-y\|\le(1-\tau)r,\qquad
 \|q_i-a_i'\|\le5\tau r,\qquad d'(q_i)\ge\tau r/2 .
\end{equation}
In fact the last inequality holds on all of $[q_1,q_2]$.
Its distance from $K'$ is at least $(3/4-1/64)\tau r$, while
the rest of $(D')^c$ lies outside $\cl B(y,(1-\tau/2)r)$ by
\eqref{eq:selected}. Thus
\begin{equation}\label{eq:pair}
 k_{D'}(q_1,q_2)\le 2\|q_1-q_2\|/(\tau r)\le4/\tau .
\end{equation}

Now $\rho(a_i')\ge r/2$ by \eqref{eq:selected}. Apply
Lemma~\ref{lem:inner} to $h$ at $a_i'$ with $R=r/4$ and
$t=5\tau r\le\theta R$. By \eqref{eq:qi}, $q_i$ satisfies
\eqref{eq:pt} at this scale. Hence \eqref{eq:innerk} yields
$k_G(h(a_i'),h(q_i))\le C/2$. It follows from \eqref{eq:pair} that
\[
 k_G(h(a_1'),h(a_2'))\le C+k_D(h(q_1),h(q_2))
 \le C+\Phi(4/\tau).
\]
Thus $h(E)$ has bounded $k_G$-diameter, as required.
\end{proof}

We next show that $G'\ne Y$. Indeed, if $G'=Y$, then
$\rho\equiv\infty$ by Lemma~\ref{lem:radius}. Fix
$a'\in A'$. For $t\ge1$, choose $R>t/\theta$ and apply
Lemma~\ref{lem:detour} to obtain $q_t\in D'$ with
$\|q_t-a'\|\le t$ and $d'(q_t)\ge t/16$. Put $b_t^*=d(h(q_t))$.
Keeping $q_1$ fixed, we apply the local assertion of
Lemma~\ref{lem:inner} to $h$. By \eqref{eq:power} and
\eqref{eq:innerk},
\[
 0<b_1^*\le Ct^{-\alpha}b_t^*
 \le (C/2)t^{-\alpha}\delta_G(h(a')).
\]
Since $G$ is proper, letting $t\to\infty$ gives a contradiction.

\begin{proof}[Proof of Theorem~\ref{thm:positive}]
By Lemma~\ref{lem:detour}, $D$ is a dense subdomain of $G$.
Necessity follows from continuity. Assume \eqref{eq:B} and
$A\ne\varnothing$. With $\Phi(t)=(1+\ph(1))(1+t)$,
Proposition~\ref{prop:homeo} and the preceding argument give a
homeomorphism $g:G\to G'$ onto a proper domain.
By \eqref{eq:N} in $G$ and Lemma~\ref{lem:radius} in $G'$,
we may apply Lemma~\ref{lem:inner} to $g$ at $a\in A$ with $R=\delta_G(a)/20$ and to $h$ at
$a'\in A'$ with $R=\delta_{G'}(a')/20$. For $0<s\le T\le\theta R$
and $x,z\in\cl B(a,s)$, \eqref{eq:power}--\eqref{eq:innerk} yield
\begin{equation}\label{eq:near}
 \delta_{G'}(g(x))\ge 2b_T,\qquad
 \|g(x)-g(z)\|\le 2Cb_s\le 2C^2(s/T)^\alpha b_T .
\end{equation}
In \eqref{eq:near} take $x=a$, $T=\theta\delta_G(a)/20$ and
$s=t\delta_G(a)$, where $0<t\le\theta/20$. It follows that
\[
 \|g(a)-g(z)\|\le C^2(20/\theta)^\alpha t^\alpha\delta_{G'}(g(a))
 \qquad (\|z-a\|\le t\delta_G(a)).
\]
This proves the first inclusion in \eqref{eq:transfer}. Applying
the same argument to $h$ gives the second. Lemma~\ref{lem:transfer}
now yields solidity with the asserted dependence.

For each $y\in G'$ and $T>0$ we have
\[
 h\bigl(A'\cap\cl B_{k_{G'}}(y,T)\bigr)
 \subset A\cap\cl B_{k_G}(h(y),\ph_1(T)).
\]
Thus \eqref{eq:N} holds for $A'$ by Lemma~\ref{lem:trace}.
If $A$ satisfies \eqref{eq:P}, the right side is compact and
the left side relatively closed in $G$, proving \eqref{eq:P}
for $A'$. Condition \eqref{eq:density} is preserved by homeomorphisms.

Finally, suppose $f$ is freely $\ph$-quasiconformal. For any
subdomain $G_0\subsetneq G$, $G_0\setminus A$ is a dense
subdomain by Lemma~\ref{lem:detour}. Since $k_G\le k_{G_0}$,
$A\cap G_0$ satisfies \eqref{eq:N} in $G_0$. The restriction
of $f$ to $G_0\setminus A$ is $\ph$-solid and satisfies
\eqref{eq:B} by continuity of $g$. By uniqueness its solid
extension is $g|_{G_0}$. The control in \eqref{eq:phi1} is
independent of $G_0$, as required.
\end{proof}

\subsection{Sharp estimates for the extension}\label{sec:sharp}
The proof of Theorem~\ref{thm:positive} gives a power estimate
with an unspecified exponent $\alpha$. When $\Phi(t)=Mt+c$,
we can determine the optimal exponent for $c=0$. For $c>0$
we can retain the additive constant after extension.

\begin{theorem}\label{thm:sharp}
Let $G,D',A,D$ be as in Theorem~\ref{thm:positive}, and let
$f:D\to D'$ be $(M,c)$-coarsely quasihyperbolic. A finite-valued
homeomorphic extension $g:G\to G'$ onto a domain exists if and only
if \eqref{eq:B} holds. Then $G'$ is proper and $g(A)$ satisfies
\eqref{eq:N} in $G'$. If $c>0$, the extension is
$(M_1,c)$-coarsely quasihyperbolic with $M_1=M_1(M,c)$.
If $c=0$, the extension is solid with common control function
\begin{equation}\label{eq:sharpcontrol}
 \psi_M(v)=C(M)\max\{v^{1/M},v\}.
\end{equation}
For $c>0$ the additive constant $c$ cannot be decreased. For $c=0$
the exponent $1/M$ is optimal at small distances. More precisely,
for each $p>1/M$ there is an $M$-quasihyperbolic mapping $f$
whose extension $g$ admits no constants $C,v_0>0$ such that
\[
 k_{G'}(g(x),g(z))\le C k_G(x,z)^p
 \qquad (x,z\in G,\ 0<k_G(x,z)\le v_0).
\]
Both sharpness assertions hold even when $A$ is a nondegenerate
closed segment in the unit ball of an infinite-dimensional Hilbert space.
\end{theorem}

For $x\in D\cap\cl B(a,t)$ and $p_t$ as in \eqref{eq:pt},
\eqref{eq:basic} gives $k_D(x,p_t)\ge\log(t/d(x))-\log16$.
The coefficient $12$ in \eqref{eq:detour} would give a loss
in the exponent. To obtain $1/M$ we need the coefficient of
$\log(t/d(x))$ in the upper bound to be one as well. We achieve
this by choosing a direction at distance arbitrarily close to one
from a suitable subspace.

\begin{lemma}\label{lem:unitlog}
Let $G$ be a proper domain in an infinite-dimensional Banach space of
density $\mu$. Let $p,q\in G$, $b=\delta_G(q)$, $J\ge1$ and
$\|p-q\|\le Jb$. If
\[
 G^c\cap\cl B(q,(J+3/2)b)\in\net_\mu,
\]
then
\begin{equation}\label{eq:unitlog}
 k_G(p,q)\le 2J+4+\log^+\!\frac b{\delta_G(p)},
 \qquad \log^+u=\max\{0,\log u\}.
\end{equation}
\end{lemma}

\begin{proof}
A translation and rescaling give $q=0$, $b=1$. Set
$m=\min(1,\delta_G(p))$ and $l=1/2$. For $0<\eta<m/16$
choose an $\eta$-net of the indicated complement of size less
than $\mu$. Take a unit vector $v$ at distance greater than
$1-\eta$ from the closed linear span of $p$ and the net.
Join the successive points $p,p+lv,lv,0$. The path lies in
$\cl B(0,J+1/2)$, so its distance to the complement of
$\cl B(0,J+3/2)$ is at least one. For each point $w$ of $G^c$
in the latter ball, choose a net point within $\eta$ of $w$.
The choice of $v$ gives $\|p+sv-w\|\ge(1-\eta)s-\eta$.
Together with the Lipschitz property of $\delta_G$ this gives
\[
 \delta_G(p+sv)\ge\max\{m-s,(1-\eta)s-\eta\}
 \qquad(0\le s\le l).
\]
On the middle leg the lower bound is $(1-\eta)l-\eta$, and on
the last one it is $1-s$ at $sv$. Split the first leg at $m/2$.
These bounds give
\[
 k_G(p,0)\le
 2\log 2+\int_{m/2}^{1/2}\frac{ds}{(1-\eta)s-\eta}
 +\frac{J}{(1-\eta)/2-\eta}.
\]
Letting $\eta\downarrow0$ gives $2\log2+\log(1/m)+2J$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sharp}]
Necessity follows from continuity. Assume \eqref{eq:B} and
$A\ne\varnothing$, the case $A=\varnothing$ being clear.
Proposition~\ref{prop:homeo} and the argument following
Lemma~\ref{lem:radius} give a homeomorphism $g:G\to G'$ with
$G'\ne Y$. In particular, \eqref{eq:near} holds in both directions
with the respective radii $\delta_G(a)/20$ and $\delta_{G'}(a')/20$.
We first prove a coarse estimate which retains $c$ when $c>0$
and gives \eqref{eq:N} for $A'$ in both cases. We can then
apply Lemma~\ref{lem:unitlog} in both $D$ and $D'$ to improve
the exponent in \eqref{eq:power}.

\step{Step 1. The coarse quasihyperbolic estimate.}
Set $\eta_0=c$ if $c>0$ and $\eta_0=1$ if $c=0$.
Write $\lambda=\theta/80$. Choose $0<\xi<1/8$ depending only
on $M,c$ such that
\[
 3\xi\le\lambda,\qquad C^2(3\xi/\lambda)^\alpha\le\min\{1/2,\eta_0/2\}.
\]
Put $v=k_G(x,z)$, $R_x=\delta_G(x)$, $v_0=\xi/4$. For
$v\le v_0$ we have $\|x-z\|\le 2vR_x$. If
$\dist(x,A)>\xi R_x$, then $d(x)\ge\xi R_x$ and
$\|x-z\|\le d(x)/2$. By \eqref{eq:segment},
\[
 k_{G'}(g(x),g(z))\le k_{D'}(f(x),f(z))
 \le M k_D(x,z)+c\le 4Mv/\xi+c .
\]
Otherwise choose $a\in A$ with $\|a-x\|\le2\xi R_x$. Then
$x,z\in\cl B(a,3\xi R_x)$ and $\delta_G(a)\ge(1-2\xi)R_x$, so
$\lambda R_x\le\theta\delta_G(a)/20$.
Taking $s=3\xi R_x$ and $T=\lambda R_x$ in \eqref{eq:near} gives
\[
 \frac{\|g(x)-g(z)\|}{\delta_{G'}(g(x))}
 \le C^2(3\xi/\lambda)^\alpha\le\min\{1/2,\eta_0/2\}.
\]
Thus $k_{G'}(g(x),g(z))\le\eta_0$ by \eqref{eq:segment}.

In either case the bound for $v\le v_0$ is $4Mv/\xi+\eta_0$.
For arbitrary $v$, subdivide a joining path of quasihyperbolic
length $l$ into at most $1+l/v_0$ pieces of quasihyperbolic
length at most $v_0$. Summing and letting $l\downarrow v$ gives
\begin{equation}\label{eq:keepc}
 k_{G'}(g(x),g(z))\le (4M/\xi+\eta_0/v_0)v+\eta_0.
\end{equation}
The inverse has the same bound. This proves the claim for $c>0$.
In both cases, the inverse sends each bounded $k_{G'}$-ball into a
bounded $k_G$-ball. Lemma~\ref{lem:trace} now gives \eqref{eq:N}
for $A'$ in $G'$.

\step{Step 2. Comparison of relative boundary distances.}
We retain the assumption $c\ge0$. Put
$\gamma=\min\{\theta/20,1/100\}$. We claim that for $a\in A$,
$x\in D$ and $\|x-a\|\le t\le\gamma\delta_G(a)$,
\begin{equation}\label{eq:depthsharp}
 K^{-1}\left(\frac{d(x)}{t}\right)^M
 \le\frac{d'(f(x))}{b_t}
 \le K\left(\frac{d(x)}{t}\right)^{1/M},
 \qquad K=K(M,c).
\end{equation}
Indeed, $\|x-p_t\|\le2t\le32d(p_t)$ and $d(p_t)\le t$.
For $q=p_t$ and $J=32$ the closed ball in
Lemma~\ref{lem:unitlog} lies in $\cl B(a,35t)$.
Since $35t\le 7\delta_G(a)/20$, its intersection with $D^c$
belongs to $\net_\mu$ by \eqref{eq:N} and \eqref{eq:segment}. In the image take $q=w_t$, $J=C$.
By \eqref{eq:inner}, the corresponding closed ball is inside
$B(w_t,(C+2)b_t)\subset G'$ and is contained in a bounded
$k_{G'}$-ball about $w_t$. Its intersection with $(D')^c$ belongs to
$\net_\mu$ by the conclusion just proved. Thus, writing
$u=d(x)/t\le1$ and $u'=d'(f(x))/b_t\le 1+C$, we obtain
\begin{align*}
 \log(1/u)-\log16&\le k_D(x,p_t)\le \log(1/u)+68,\\
 \log(1/u')&\le k_{D'}(f(x),w_t)
 \le\log(1/u')+2C+4+\log(1+C).
\end{align*}
Applying \eqref{eq:bound} in the two directions gives
\begin{equation}\label{eq:twologs}
 \frac{\log(1/u)-\log16-c}{M}-L_C
 \le \log(1/u')\le M\log(1/u)+68M+c,
\end{equation}
where $L_C=2C+4+\log(1+C)$. This proves \eqref{eq:depthsharp}
with $\log K=\max\{68M+c,L_C+(\log16+c)/M\}$.
In particular, taking $x=p_s$ and using $d(p_s)\le s$ yields
\begin{equation}\label{eq:improved}
 b_s/b_t\le K(s/t)^{1/M}\qquad(0<s\le t\le\gamma\delta_G(a)).
\end{equation}

\step{Step 3. The modulus of continuity when $c=0$.}
Assume now that $c=0$. Put $u=\|x-z\|/R_x$, $r=\dist(x,A)/R_x$,
$\lambda_0=\gamma/4$ and $T=\lambda_0 R_x$. We distinguish three
cases according to the size of $r$ and show that, for
$0<u\le\lambda_0/4$,
\[
 \frac{\|g(x)-g(z)\|}{\delta_{G'}(g(x))}\le C_1(M)u^{1/M}.
\]
If $r\le2u$, choose $a\in A$ with $\|x-a\|\le3uR_x$.
Then $\delta_G(a)\ge R_x/2$ and $x,z\in\cl B(a,s)$ with
$s=4uR_x\le T$. Apply \eqref{eq:inner} at $s$ and
\eqref{eq:innerk} at $T$. By \eqref{eq:improved},
\[
 \frac{\|g(x)-g(z)\|}{\delta_{G'}(g(x))}
 \le\frac{2Cb_s}{2b_T}\le CK(4u/\lambda_0)^{1/M}.
\]

If $2u<r<\lambda_0/2$, choose $a$ with $\|x-a\|\le2rR_x$.
Here $d(x)=rR_x$, so $k_D(x,z)\le2u/r$. Using
$e^s-1\le se^M$ for $0\le s\le M$ and applying
\eqref{eq:depthsharp} at $T$, we have
\begin{align*}
 \frac{\|g(x)-g(z)\|}{\delta_{G'}(g(x))}
 &\le\frac{d'(f(x))}{2b_T}(e^{2Mu/r}-1)\\
 &\le KMe^M(r/\lambda_0)^{1/M}u/r
 \le KMe^M\lambda_0^{-1/M}u^{1/M}.
\end{align*}
If $r\ge\lambda_0/2$, we have $d(x)\ge\lambda_0R_x/2$.
By \eqref{eq:segment}, $k_{G'}(g(x),g(z))\le4Mu/\lambda_0\le M$,
which gives the desired bound by \eqref{eq:basic}.

For all sufficiently small $v=k_G(x,z)$, we have $u\le2v$ and
$C_1(M)(2v)^{1/M}\le1/2$. Applying \eqref{eq:segment} in $G'$
now yields
\[
 k_{G'}(g(x),g(z))\le2C_1(M)(2v)^{1/M}.
\]
For the remaining $v$ the right side of \eqref{eq:keepc} is
bounded by a constant times $v$. The same proof applies to $h$,
giving \eqref{eq:sharpcontrol}. Sharpness follows from the
next two examples.
\end{proof}

We first consider a radial stretching about the midpoint of the
deleted segment. The stretching factor cancels against the change
in boundary distance in $D$. In $G$, the midpoint is an interior
point and the exponent of the stretching appears in the estimate
for $k_G$.

\begin{example}\label{ex:optimal}
Let $G$ be the unit ball of an infinite-dimensional real Hilbert
space, take a unit vector $e$ and put $A=[-e/2,e/2]$.
For $M\ge1$ set $\beta=1/M$, $g(0)=0$ and
\begin{equation}\label{eq:radial}
 g(x)=
 \begin{cases}
 (2\|x\|)^{\beta-1}x,&0<\|x\|<1/2,\\
 x,&1/2\le\|x\|<1 .
 \end{cases}
\end{equation}
This is a homeomorphism of $G$ preserving $A$. If $x\in D=G\setminus A$ and $\|x\|<1/2$, then
$\|g(x)\|=(2\|x\|)^\beta/2<1/2$. For each of $x,g(x)$ the nearest
point on the line $\R e$ belongs to $A$ and is closer than the
outer sphere. Hence $d(x)=\dist(x,\R e)$ and
$d(g(x))=(2\|x\|)^{\beta-1}d(x)$. The radial and tangential
derivative factors are $\beta(2\|x\|)^{\beta-1}$ and
$(2\|x\|)^{\beta-1}$. Consequently, for $0<\|x\|<1/2$ and $x\in D$,
\[
 \beta\,\frac{\|v\|}{d(x)}
 \le \frac{\|Dg(x)v\|}{d(g(x))}
 \le \frac{\|v\|}{d(x)} .
\]
Outside this ball the mapping is
the identity. On the separating sphere the two formulas agree,
and an absolutely continuous path has zero radial speed almost
everywhere on the level set $\|x\|=1/2$. Integration along
rectifiable paths, whose compact images in $D$ avoid zero, gives
$M$-quasihyperbolicity on $D$, using the reciprocal factors for
the inverse. Yet, as $r\downarrow0$,
\[
 k_G(0,re)=-\log(1-r)\sim r,\qquad
 k_G(0,g(re))\sim 2^{\beta-1}r^\beta .
\]
The first equality follows by radial integration and
\eqref{eq:basic}. Thus for every $p>1/M$,
\[
 \frac{k_G(g(0),g(re))}{k_G(0,re)^p}
 \sim 2^{\beta-1}r^{\beta-p}\longrightarrow\infty
 \qquad (r\downarrow0).
\]
This proves sharpness at small distances. In particular, if $M>1$,
taking $p=1$ shows that the additive constant zero cannot in
general be retained after extension.
\end{example}

To see the sharpness of the additive constant in
Theorem~\ref{thm:sharp}, we retain $G$ and $A$ and modify the
identity near $\partial G$.

\begin{example}\label{ex:additive}
Let $c>0$. Use the radial parameter $t=-\log(1-\|x\|)$. On every
ray with $t\ge\log4$ the distance to $A$ is at least $1/4$, so
$d(x)=1-\|x\|$. Put $T_j=\log4+(2c+3)j$, $\eps_j=1/(j+1)$
for $j\ge1$. Let $P$ be the identity on $[0,\log4]$ and interpolate
linearly from $(\log4,\log4)$ through the successive nodes
\[
 P(T_j)=T_j-c/2,\qquad
 P(T_j+\eps_j)=T_j+\eps_j+c/2 .
\]
Since $T_{j+1}-T_j-c-\eps_j>0$, $P$ is strictly increasing and onto $[0,\infty)$,
and $|P(t)-t|\le c/2$. Replace $t$ by $P(t)$ on each ray.
The resulting homeomorphism fixes $A$ pointwise. On $D$ every
point moves by at most $c/2$ in $k_D$ by radial integration.
Thus the triangle inequality gives
\[
 \bigl|k_D(g(x),g(z))-k_D(x,z)\bigr|\le c\qquad(x,z\in D),
\]
where $g$ denotes this homeomorphism. Hence $g|_D$ is
$(1,c)$-coarsely quasihyperbolic. By radial integration and
\eqref{eq:basic}, two points of the same ray with parameters $T_j,T_j+\eps_j$
have $k_G$-distance $\eps_j$ and their images have distance
$\eps_j+c$. Since $\eps_j\to0$, no finite multiplicative constant
allows an additive error strictly below $c$ for the extension.
\end{example}

\subsection{The case of a pole}\label{sec:pole}
An inversion about any point of $Y\setminus D'$ takes the
value at a pole to zero. To avoid introducing a pole elsewhere,
we first extend $f$ across the remaining points of $A$ and
choose the center outside the enlarged image domain.

\begin{corollary}\label{cor:pole}
Under the geometric hypotheses of Theorem~\ref{thm:positive},
let $f:D\to D'$ be $\ph$-solid. Then $f$ has at most one pole
in $A$. There is a mapping $J$, either the identity or an
inversion $J_b$ with $b\notin D'$, such that $J\circ f$ has
a finite-valued solid extension to $G$ with control depending
only on $\ph$. If $f$ is freely $\ph$-quasiconformal, the
extension is freely quasiconformal with the same dependence.
\end{corollary}

\begin{proof}
If there is no pole, take $J$ to be the identity and apply
Theorem~\ref{thm:positive}. Suppose that $a_0$ is a pole. For
any $y_*\in Y\setminus D'$, Lemma~\ref{lem:inversion} shows that
$J_{y_*}\circ f$ is $\psi$-solid with $\psi(t)=\Lambda\ph(\Lambda t)$.
Since this mapping tends to zero at $a_0$, the local conclusion
\eqref{eq:uniqueapproach} gives
\begin{equation}\label{eq:infinity}
 x_j\in D,\quad\|f(x_j)\|\to\infty
 \quad\Longrightarrow\quad x_j\to a_0 .
\end{equation}
In particular, $a_0$ is the only pole in $A$.

Set $G_0=G\setminus\{a_0\}$ and $A_0=A\cap G_0$.
Then $G_0$ is a domain, $G_0\setminus A_0=D$, and
$k_G\le k_{G_0}$ on $G_0$. Hence $A_0$ satisfies \eqref{eq:N}
in $G_0$. By \eqref{eq:infinity}, \eqref{eq:B} holds on $A_0$.
Theorem~\ref{thm:positive} gives a solid extension
$g_0:G_0\to G'_0$ with $G'_0\subsetneq Y$.

Choose $b\in Y\setminus G'_0$. Then $J_b\circ f$ tends to
$J_b(g_0(a))$ at each $a\in A_0$ and to zero at $a_0$. Hence
\eqref{eq:B} holds on all of $A$ for $J_b\circ f$.
Theorem~\ref{thm:positive} now gives the desired extension.
The freely quasiconformal assertion follows since
Lemma~\ref{lem:inversion} applies on every subdomain of $D'$.
\end{proof}

\begin{remark}\label{rem:coarsepole}
For an $(M,c)$-coarsely quasihyperbolic homeomorphism satisfying
the hypotheses on the domains and \eqref{eq:N}, inversion gives
the common bound $\Lambda Mt+\Lambda c$. The same proof applies,
using \eqref{eq:uniqueapproach} and Theorem~\ref{thm:sharp} first
on $G_0$ and then on $G$. The estimates are for $J\circ f$.
\end{remark}

\section{Subsets of finite-dimensional affine subspaces}\label{sec:uniform}

Sections~\ref{sec:eucl} and~\ref{sec:open} give the extension in
Theorem~\ref{thm:flat}. In finite dimensions the control obtained
so far depends on $n=\dim X$. We remove this dependence by counting
the balls needed to cover parts of the deleted set in the affine
$m$-plane containing it. For $n$ larger than a bound determined by
$m$ and $\ph$, representatives of the corresponding covering sets in
the image lie in a proper affine subspace. A transverse direction
then gives the local estimates of Section~\ref{sec:open}.

\subsection{Reduction to local estimates}\label{sec:flat-reduction}

Let $G,D',A$ and $f$ be as in Theorem~\ref{thm:flat}, and let
$F$ be an affine $m$-plane containing $A$. We may assume $A\ne\varnothing$.
Suppose first that $X$ is infinite dimensional. By \eqref{eq:ball}
each $A\cap\cl B_{k_G}(p,r)$ is closed and bounded in $F$, hence
compact. Thus \eqref{eq:N} holds, and Lemma~\ref{lem:detour}
and the ball chain argument following it show that $D=G\setminus A$
is a dense subdomain of $G$. If $Y$ were finite dimensional, then
$D'$ and hence $D$ would be locally compact. This is impossible
for a nonempty open subset of the infinite-dimensional space $X$.
Theorem~\ref{thm:positive} and Corollary~\ref{cor:pole} now give
both assertions with control depending only on $\ph$.

Let $n=\dim X<\infty$. Since $m\le n-2$, we have
$\mathcal H^{n-1}(A)=0$. By Corollary~\ref{cor:fixedn},
$D=G\setminus A$ is a dense subdomain of $G$, $\dim Y=n$, and the
extension exists with control depending on $n$ and $\ph$. If
\eqref{eq:B} fails, replace $f$ by its composition with the
inversion in that corollary, taken in the original norm of $Y$.
In either case denote the resulting mapping, its extension and
the inverse of the extension by
\[
 f:D\longrightarrow D',\qquad g:G\longrightarrow G',\qquad h=g^{-1}.
\]
Here $D',G'\subsetneq Y$ are domains. By Lemma~\ref{lem:inversion}
we may use the same control function $\psi(t)=\Lambda\ph(\Lambda t)$
for $f$ in both cases. By \eqref{eq:coarse}, \eqref{eq:bound}
holds with
\[
 \Phi(t)=Mt+c,\qquad M=c=1+\psi(1).
\]
We can retain the controls from Corollary~\ref{cor:fixedn} for
finitely many values of $n$. By Lemma~\ref{lem:transfer} it
therefore suffices to prove \eqref{eq:transfer} for
$n>n_0(m,M,c)$ with constants depending only on $M$ and $c$.

\subsection{Local estimates near the affine subspace}\label{sec:flat-forward}

Write $d=\delta_D$, $d'=\delta_{D'}$, $R_a=\delta_G(a)$ and
$\Delta_a=\delta_{G'}(g(a))$ for $a\in A$. We choose a common direction for all
the points $a\in A$. Fix $\xi\in X^*$ of norm
one vanishing on $F-F$. By finite dimensionality there is a unit
vector $\nu$ with $\xi(\nu)=1$. For $0<t<R_a/2$ put
\[
 p_t(a)=a+t\nu,\qquad w_t(a)=f(p_t(a)),\qquad b_t(a)=d'(w_t(a)).
\]
Since $\xi(p_t(a)-b)=t$ for every $b\in A$ and
$\delta_G(p_t(a))\ge R_a-t>t$, we have $d(p_t(a))=t$.

We shall prove that for all sufficiently large $n$ there are $C,C_*\ge1$,
$\alpha>0$ and $0<\theta<1/(8C_*)$,
depending only on $M,c$, such that for $0<s\le t\le\theta R_a$,
\begin{align}
 b_s(a)&\le C(s/t)^\alpha b_t(a),\label{eq:flat-power}\\
 g(\cl B(a,t))&\subset\cl B(w_t(a),Cb_t(a)),\label{eq:flat-image}\\
 B(w_t(a),(C+2)b_t(a))&\subset g(\cl B(a,C_*t)).\label{eq:flat-lift}
\end{align}

Put $R=R_a/2$. If $n>m+2$, the affine hull of $F$ and any two
points of $D\cap B(a,R/8)$ is proper. As in Lemma~\ref{lem:detour}, a unit vector at distance
greater than $3/4$ from its direction space gives \eqref{eq:detour}
for the two points. To carry out the corresponding
construction in $D'$, we count the sets in Lemma~\ref{lem:cover}.

Let $T>0$, $S=\Phi(T)$, $D_0=\Phi(12\log7)$ and
$x\in D\cap B(a,e^{-S}R/32)$. By \eqref{eq:bound}, the preimage
of $\cl B_{k_{D'}}(f(x),T)$ lies in $\cl B_{k_D}(x,S)$. For $z$ in
the latter ball, \eqref{eq:ball} gives
\[
 \|z-a\|\le e^S\|x-a\|<R/32,\qquad
 e^{-S}d(x)\le d(z)\le e^Sd(x).
\]
In particular, $d(z)=\dist(z,A)$. Divide the range of $d(z)$ into dyadic
intervals $[u,2u]$ starting at $e^{-S}d(x)$. In each layer choose
$a_z\in A$ with $\|z-a_z\|<5u/2$. Since
$\|z-x\|\le(e^S-1)d(x)$, all the $a_z$ lie in
$F\cap B(x,4e^Sd(x))$.

Take a maximal $u/2$-separated set among the $a_z$ in a layer.
The balls in $F$ of radius $u/4$ about its points are disjoint
and lie in the ball of radius $8e^Sd(x)+u/4$ about any one of
them. Comparing $m$-dimensional volumes in $F$, we see that the
cardinality of the separated set is at most
\[
 \left(\frac{8e^Sd(x)+u/4}{u/4}\right)^m
 \le (1+32e^{2S})^m,
\]
since $u\ge e^{-S}d(x)$. The bound also holds for $m=0$.
By maximality we can assign each $z$ in the layer to a selected
point within $u/2$ of $a_z$. Two points assigned to the same
one are less than $6u$ apart and both have boundary distance
at least $u$. Thus their $k_D$-distance is at most $12\log7$
by \eqref{eq:detour}. By \eqref{eq:bound} the images of the
resulting sets have $k_{D'}$-diameter at most $D_0$. Counting
the layers, we obtain a cover of $\cl B_{k_{D'}}(f(x),T)$ by
at most
\begin{equation}\label{eq:qnumber}
 Q(T)=\bigl(2+\lceil 2S/\log2\rceil\bigr)(1+32e^{2S})^m
\end{equation}
such sets. In particular, the bound is independent of $n$.

Choose one representative from each nonempty set. Together with
$f(x)$ and a prescribed point they span an affine subspace of
dimension at most $Q(T)+1$. For $\ell\ge24$ put $\eta_0=1/512$ and
\begin{equation}\label{eq:flat-budget}
 \lambda(\ell)=\frac{\eta_0}{4\ell e^{D_0}},\qquad
 T(\ell)=\frac{\ell}{\lambda(\ell)},\qquad
 \eps(\ell)=\frac{e^{-\Phi(T(\ell))}}{32}.
\end{equation}
If $n>Q(T(\ell))+2$, this affine space is proper. The proof of
Lemma~\ref{lem:approx} gives \eqref{eq:approx} with $L=\ell$,
$\eta=\eta_0$ whenever $\|x-a\|<\eps(\ell)R$.

We use this approximation twice, taking $c_*=1$ in both
applications of the construction in Proposition~\ref{prop:paths}.
Together with \eqref{eq:detour}
on $D\cap B(a,R/8)$, it supplies the transverse directions needed
in the proofs of Sections~\ref{sec:osc} and~\ref{sec:homeo}.
First put
\[
 \ell_1=24,\qquad
 \eps_0=\min\{\eps(\ell_1),e^{-\Phi(16)}/16\}.
\]
For $x_0\in D\cap B(a,\eps_0R)$, the construction in
Proposition~\ref{prop:paths}\,\textup{(1)} gives \eqref{eq:double}.
Iterate as in \eqref{eq:doubling} until $x_i$ first leaves
$B(a,\eps_0R)$. By \eqref{eq:bound} and \eqref{eq:ball},
$\|x_{i+1}-a\|\le e^{\Phi(16)}\|x_i-a\|<R/8$ at each step,
including the last. The iteration must terminate since $g$ is
bounded on the compact ball $\cl B(a,R/8)$, whereas the boundary
distances of the images double at each step.

As in Section~\ref{sec:osc}, the preimages satisfy \eqref{eq:chain}
with constants depending only on $\Phi$. Let $C_0$ be the
corresponding constant in Lemma~\ref{lem:chain} and put
$\kappa=c_0=\eps_0/(2C_0)$. If $\|x_0-a\|\le t\le\kappa R$,
the first and last preimages are at least $\eps_0R/2$ apart.
Hence \eqref{eq:sum} gives \eqref{eq:high}. Comparing the first
$x_i$ with $d(x_i)\ge t$ to $p_t(a)$ as in the proofs of
Lemmas~\ref{lem:exit} and~\ref{lem:terminate} gives \eqref{eq:osc}.
Its second estimate gives \eqref{eq:flat-power}. The first gives
\eqref{eq:flat-image} since $D\cap B(a,t)$ is dense in
$\cl B(a,t)$ and $g$ is continuous.

With $C$ now fixed, put
\[
 L=C+2,\qquad \ell_2=8L+16,\qquad
 \eps_1=\min\{\eps(\ell_2),e^{-\Phi(16+4L)}/16\}.
\]
Take $C_L$ as in the proof of Lemma~\ref{lem:lift} and choose
$0<\kappa_L\le\kappa$ to satisfy \eqref{eq:scale} with the present
$\eps_1$ and $c_0$ and to ensure $C_L\kappa_L<1/8$.
Fix $0<t\le\kappa_LR$ and $z\in B(w_t(a),Lb_t(a))$.
For $\|X_i-a\|<\eps_1R$ we may
include $z$ in the affine subspace used to approximate $(D')^c$
near $f(X_i)$. Thus the construction in
Proposition~\ref{prop:paths}\,\textup{(3)} gives \eqref{eq:approach}
whenever its distance conditions hold.
Starting at $X_0=p_t(a)$, form the sequence
\eqref{eq:reverse}--\eqref{eq:iterate} as in the proof of
Lemma~\ref{lem:lift}. Each step from $B(a,\eps_1R)$ ends in
$B(a,R/8)$ since $e^{\Phi(16+4L)}\eps_1<1/8$. Hence
\eqref{eq:detour} holds for every pair of preimages up to and
including the new term. The induction leading to \eqref{eq:stay}
therefore keeps all $X_j$, $j\ge0$, in $B(a,\eps_1R)$.

If $z\in D'$, the sequence terminates and \eqref{eq:lift}
gives $f^{-1}(z)\in\cl B(a,C_Lt)$. Otherwise \eqref{eq:stay}
gives a convergent sequence of preimages with limit
$u\in\cl B(a,C_Lt)$, and $g(u)=z$ by continuity. This proves the second
inclusion in \eqref{eq:open} in the present setting. Taking
$C_*=C_L$ and $\theta=\kappa_L/2$ gives $C_*\theta<1/8$ and
$\theta R_a=\kappa_L R$. All these constants depend only on $M,c$.
We have thus proved
\eqref{eq:flat-power}--\eqref{eq:flat-lift} whenever
\begin{equation}\label{eq:mindim}
 n>\max\{m+2,\,Q(T(\ell_1))+2,\,Q(T(\ell_2))+2\}.
\end{equation}

\subsection{Comparison of boundary distances}

Put $t_a=\theta R_a$ and $\beta(a)=b_{t_a}(a)$. To apply
Lemma~\ref{lem:transfer}, we need to compare the distance from
$w_{t_a}(a)$ to $\partial D'$ with the distance from $g(a)$ to $\partial
G'$. Since $\nu$ is fixed, $\beta$ is a positive continuous function on
$A$. By \eqref{eq:flat-image} and \eqref{eq:flat-lift},
\[
 B(g(a),2\beta(a))\subset B(w_{t_a}(a),(C+2)\beta(a))
 \subset g(\cl B(a,C_*t_a))\subset G'.
\]
Thus $2\beta(a)\le\Delta_a$. The reverse inequality up to a
constant is the main step in the proof of Theorem~\ref{thm:flat}.

\begin{lemma}\label{lem:flat-compare}
There are $C_3=C_3(M,c)$ and $n_0=n_0(m,M,c)$ such that
$\Delta_a\le C_3\beta(a)$ for all $a\in A$ whenever $n>n_0$.
\end{lemma}

\begin{proof}
\setcounter{claim}{0}
We argue by contradiction. At a suitably chosen point $a$ with
large $\Delta_a/\beta(a)$ we shall construct a chain in $D$
through $p_{t_a}(a)$. In one direction the boundary distance in
$D$ doubles at each step. In the other the points approach
$G^c$. The boundary distance in $G$ will then be much larger
than $R_a$ at one endpoint and much smaller at the other.
By Lemma~\ref{lem:chain}, at least one endpoint of the image
chain must lie near $g(a)$. We show that the corresponding
preimage must have boundary distance comparable to $R_a$.

Put
\[
 L_0=1+1/\theta,\qquad S_0=16+4L_0,\qquad S=\Phi(S_0).
\]
Let $C_2$ denote the constant $C_0$ in Lemma~\ref{lem:chain}
corresponding to $S$, $(\log 2)/M$ and $(c+\log8)/M$.
For $l\ge1$ put $K(l)=(1+\lceil32l\rceil)\Phi(1)$. Choose
\[
 l_0=C+C_2^2+1,\qquad B_1=K(l_0),\qquad
 N=\min\{j\in\mathbb N:2^j\theta>e^{B_1}\}.
\]
For $\ell=8L_0+16$ take $\lambda=\lambda(\ell)$ and $T=T(\ell)$
as in \eqref{eq:flat-budget}. Set
\[
 H=NS+\Phi(T)+1,\qquad L=100(C+e^H+l_0).
\]
We prove the lemma with $C_3=10L$. All the constants chosen so
far depend only on $M,c$.

We first choose the center of the construction so that $\beta$
has a uniform lower bound on the relevant part of $A$.
Suppose $\Delta_{a_0}>10L\beta(a_0)$ for some $a_0\in A$. Starting at $a_0$, choose
$a_{i+1}\in A$ with
\[
 \|g(a_{i+1})-g(a_i)\|<L\beta(a_i),\qquad
 \beta(a_{i+1})<\beta(a_i)/2
\]
as long as possible. An infinite sequence of images would be Cauchy, since
\[
 \sum_{i\ge0}\|g(a_{i+1})-g(a_i)\|
 < 2L\beta(a_0)<\Delta_{a_0}.
\]
Its limit would therefore belong to $G'$ and hence to $A'=g(A)=G'\setminus D'$, contradicting
positivity and continuity of $\beta\circ h$ there. At the last
point $a$ write $R=R_a$, $y=g(a)$ and $\beta=\beta(a)$. We have
$\Delta_a>8L\beta$ and $\beta(b)\ge\beta/2$ whenever
$b\in A$ and $g(b)\in B(y,L\beta)$.

\begin{claim}\label{clm:flat-patch}
For every $1\le l\le L/2$ we have
\begin{equation}\label{eq:flat-patch}
 k_G(a,h(v))\le K(l)
 \qquad (v\in\cl B(y,l\beta)).
\end{equation}
\end{claim}

\noindent\emph{Proof of Claim~\ref{clm:flat-patch}.} Subdivide $[y,v]$
into at most $1+\lceil32l\rceil$ segments of length at most $\beta/32$.
For consecutive division points $u,u'$ with $d'(u)\ge\beta/8$,
\eqref{eq:segment} gives $k_{D'}(u,u')\le\log(4/3)<1$. Hence
\[
 k_G(h(u),h(u'))\le k_D(h(u),h(u'))\le\Phi(1).
\]
If $d'(u)<\beta/8$, then $\delta_{G'}(u)\ge\Delta_a-l\beta>\beta$. Hence
some $g(b)\in A'$ satisfies $\|g(b)-u\|<\beta/6$. Since $g(b)\in
B(y,L\beta)$, the choice of $a$ gives $\beta(b)\ge\beta/2$. Both $u$ and
$u'$ lie in $B(g(b),\beta(b))$. By \eqref{eq:flat-image} and
\eqref{eq:flat-lift}, $h(u)$ and $h(u')$ belong to $B(b,R_b/8)$. Their
$k_G$-distance is at most $2\log(8/7)<1$. Summing over the segments gives
\eqref{eq:flat-patch}.

We next transfer a finite net from the affine subspace $F$ to
the part of $A'$ near $y$. Claim~\ref{clm:flat-patch} bounds
the size of the region in $F$ on which we need to control $g$.

\begin{claim}\label{clm:flat-net}
For every $0<\eta<1$, the set $A'\cap\cl B(y,L\beta/2)$ admits an
$\eta\beta$-net $\mathcal P$ of cardinality at most $P(L,\eta)$, where
$P(L,\eta)$ depends only on $m,M,c,L,\eta$.
\end{claim}

\noindent\emph{Proof of Claim~\ref{clm:flat-net}.}
By \eqref{eq:flat-patch} the inverse image is contained in
$E=A\cap\cl B_{k_G}(a,B_*)$, $B_*=K(L/2)$. As in Lemma~\ref{lem:trace}, put
\[
 \delta_*=e^{-B_*-1}R,\qquad \tau=\theta\delta_*/256 .
\]
For $b\in E$, join $a$ to $b$ by a path of quasihyperbolic length
at most $B_*+1$ in $G$. Along it
$\delta_*\le\delta_G\le e^{B_*+1}R$, so its norm length is at
most $(B_*+1)e^{B_*+1}R$. Divide the path into arcs of
length $\tau$, except possibly for a shorter last arc. Replace
each division point $x$ by $x+\tau\nu$ or $x-\tau\nu$ according
as $\xi(x-a)\ge0$ or $\xi(x-a)<0$. This gives $p_\tau(a)$ and
$p_\tau(b)$ at the endpoints. Each new point $u$ satisfies
\[
 \dist(u,A)\ge|\xi(u-a)|\ge\tau,\qquad
 \delta_G(u)\ge\delta_*-\tau .
\]
For consecutive new points $u,v$ we have $\|u-v\|\le3\tau$.
If $d(u)\ge6\tau$, then $k_D(u,v)\le\log2$ by \eqref{eq:segment}.
Otherwise choose $b_0\in A$ with $\|u-b_0\|<7\tau$. Both points
lie in $B(b_0,10\tau)$, and $10\tau<\delta_G(b_0)/16$ since
$\delta_G(b_0)\ge\delta_*-8\tau$. Since $\min\{d(u),d(v)\}\ge\tau$, \eqref{eq:detour} gives
$k_D(u,v)\le12\log4$. Summing, we obtain
\begin{equation}\label{eq:tracestep}
 k_D(p_\tau(a),p_\tau(b))\le M_*:=
 12\left(1+\frac{(B_*+1)e^{B_*+1}R}{\tau}\right)\log 4.
\end{equation}
Here $M_*$ depends only on $B_*,\theta$. By \eqref{eq:tracestep}
and \eqref{eq:bound}, $k_{D'}(w_\tau(a),w_\tau(b))\le\Phi(M_*)$.
Since $\tau\le t_a,t_b$, \eqref{eq:ball} and \eqref{eq:flat-power} yield
\[
 b_\tau(b)\le e^{\Phi(M_*)} b_\tau(a)\le C e^{\Phi(M_*)}\beta .
\]
If $b,b'\in E$ and $\|b-b'\|\le \rho\tau$ with $0<\rho\le1$, then
\eqref{eq:flat-image} and \eqref{eq:flat-power} give
\[
 \|g(b)-g(b')\|\le 2Cb_{\rho\tau}(b)
 \le 2C^2\rho^\alpha b_\tau(b)
 \le 2C^3e^{\Phi(M_*)}\rho^\alpha\beta.
\]
Choose $\rho$ depending only on $\Phi,L,\eta$ so that the last term is
less than $\eta\beta$. The image under $g$ of a maximal
$\rho\tau$-separated subset of $h(A'\cap\cl B(y,L\beta/2))$ is the
required net. Since $E\subset F\cap\cl B(a,e^{B_*}R)$, comparison of
volumes in $F$, as in \eqref{eq:qnumber}, gives $|\mathcal P|\le
P(L,\eta)$ with
\begin{equation}\label{eq:Pbound}
 P(L,\eta)=\left(1+\frac{2e^{B_*}R}{\rho\tau}\right)^m
 =\left(1+\frac{512e^{2B_*+1}}{\rho\theta}\right)^m.
\end{equation}

We use the net twice, first to estimate $k_{D'}$ between points
of the image chain and then to construct the chain itself.
Apply Claim~\ref{clm:flat-net} with $\eta=e^{-H}/1000$.
In addition to \eqref{eq:mindim}, assume that
\begin{equation}\label{eq:flat-last}
 n>3+\bigl(2+\lceil 2H/\log2\rceil\bigr)P(L,\eta).
\end{equation}
By \eqref{eq:qnumber} and \eqref{eq:Pbound} the two lower bounds
for $n$ are dominated by an integer $n_0$ depending only on $m,M,c$.

Choose $z\in G^c$ with $\|z-a\|=R$, using finite dimensionality. Put
\[
 x_0=p_{t_a}(a),\qquad y_0=f(x_0),\qquad
 \mathcal B=\cl B_{k_{D'}}(y_0,H).
\]

\begin{claim}\label{clm:flat-detour}
For all $v,w\in\mathcal B$, writing $l=\|v-w\|$ and $u=\min\{d'(v),d'(w)\}$, we have
\begin{equation}\label{eq:flat-detour}
 k_{D'}(v,w)\le12\log(1+l/u).
\end{equation}
\end{claim}

\noindent\emph{Proof of Claim~\ref{clm:flat-detour}.} Since
$d'(y_0)=\beta$ and $\|y_0-y\|\le C\beta$, it follows from \eqref{eq:ball}
that, for every $v\in\mathcal B$,
\[
 e^{-H}\beta\le d'(v)\le e^H\beta,\qquad
 \|v-y\|\le(C+e^H)\beta .
\]
If $l\le u/2$, the assertion follows from \eqref{eq:segment}. Assume that
$l>u/2$. By \eqref{eq:flat-last}, the affine hull of $\mathcal
P\cup\{v,w\}$ is a proper affine subspace of $Y$. Since
$\Delta_a>8L\beta$, the set $(D')^c\cap\cl B(y,L\beta/2)$ coincides with
$A'\cap\cl B(y,L\beta/2)$. By Claim~\ref{clm:flat-net} each point of this
set lies within $\eta\beta<u/32$ of the affine hull.

Choose a unit vector at distance greater than $3/4$ from the direction
space of the hull. As in Lemma~\ref{lem:detour}, translate $[v,w]$ a
distance $l$ in this direction and join the corresponding endpoints by
segments. The resulting path lies in $\cl B(y,3(C+e^H)\beta)$. Thus every
point of $(D')^c$ outside $\cl B(y,L\beta/2)$ is at distance greater than
$l+u$ from the path. At distance $s$ from the corresponding endpoint on
either end segment,
the boundary distance is at least
\[
 \max\{u-s,3s/4-\eta\beta\}
 \ge\begin{cases}
 u/2,& 0\le s\le u/2,\\
 s/2,& u/2\le s\le l.
 \end{cases}
\]
On the middle segment it is at least $l/2$. Integration gives
\[
 k_{D'}(v,w)\le4+4\log(2l/u)\le12\log(1+l/u).
\]

\begin{claim}\label{clm:flat-chain}
Put $r_i=2^{-i}\theta R$. There is a sequence
$(x_i)_{-N}^N$ in $D$ through the given $x_0$ such that
\begin{align}
 d(x_i)&=r_i\quad(-N\le i\le0),\notag\\
 r_i/8\le d(x_i)&\le\|x_i-z\|\le r_i\quad(1\le i\le N),
 \label{eq:flat-levels}\\
 k_D(x_i,x_{i+1})&\le S_0\quad(-N\le i<N).\label{eq:flat-steps}
\end{align}
\end{claim}

\noindent\emph{Proof of Claim~\ref{clm:flat-chain}.} We apply the covering
argument of Section~\ref{sec:flat-forward} to $f^{-1}$, using $\mathcal P$
in place of the separated sets in $F$. If $x\in D$ and
$k_{D'}(f(x),y_0)\le NS$, then by the choice of $H$,
\[
 f\bigl(\cl B_{k_D}(x,T)\bigr)
 \subset \cl B_{k_{D'}}(y_0,NS+\Phi(T))\subset\mathcal B.
\]
Divide the image into at most $2+\lceil 2H/\log2\rceil$ layers $u\le
d'(v)\le2u$, starting at $u=e^{-H}\beta$. A point of $(D')^c$ nearest to
$v$ is at distance at most $(C+2e^H)\beta<L\beta/2$ from $y$ and therefore
belongs to $A'$. It follows that $v$ is within $2u+\eta\beta<3u$ of some
point of $\mathcal P$. By \eqref{eq:flat-detour}, points in the same layer
assigned to the same net point have $k_{D'}$-diameter at most $12\log7$.
Their inverse images cover $\cl B_{k_D}(x,T)$ by sets of $k_D$-diameter at
most $D_0$. By \eqref{eq:flat-last}, one representative from each nonempty
set, together with $x$ and $z$, spans a proper affine subspace $P$ of $X$.

For $w\in D^c\cap\cl B(x,\ell d(x))$, let $q=x+s(w-x)$ be the first point
of $[x,w]$ with $d(q)=\lambda d(x)$. As in the proof of
Lemma~\ref{lem:approx}, we have $s\ge(1-\lambda)/\ell$ and
$k_D(x,q)\le\ell/\lambda=T$. Comparing $q$ with the representative of a
covering set containing it, we obtain
\[
 \dist(w,P)=s^{-1}\dist(q,P)
 \le 2\ell(e^{D_0}-1)\lambda d(x)\le\eta_0d(x).
\]

As $x,z\in P$, the construction of Proposition~\ref{prop:paths} applies in
$D$ with initial point $x$ and prescribed point $z$. We proceed from
$x_0$ in each direction, writing $y_i=f(x_i)$ and maintaining
$k_{D'}(y_i,y_0)\le |i|S$. This holds at $i=0$. If it holds at $i$
and $|i|<N$, then $|i|S+\Phi(T)<H$, so the preceding covering
argument applies at $x=x_i$.

For the step from $i$ to $i-1$ with $i\le0$, use \eqref{eq:double}
to obtain $d(x_{i-1})=2d(x_i)=r_{i-1}$. For the step from $i$ to
$i+1$ with $i\ge0$, use \eqref{eq:approach} with $r=r_i$ and
$L=L_0$. Initially $d(x_0)=r_0$ and $\|x_0-z\|\le L_0r_0$.
Since $z\in G^c$, each such step gives
\[
 r_{i+1}/8=r_i/16\le d(x_{i+1})\le\|x_{i+1}-z\|\le r_{i+1}.
\]
Thus the distance conditions for the next step are satisfied.
In either direction, if $x_j$ is the new point, then $|j|=|i|+1$
and $k_D(x_i,x_j)\le S_0$. By \eqref{eq:bound},
\[
 k_{D'}(y_j,y_0)\le\Phi(S_0)+|i|S=|j|S.
\]
This completes the induction through $N$ steps in each direction.

\step{Completion of the proof.}
By Claim~\ref{clm:flat-chain}, $y_i\in\mathcal B$ and
$d(x_i)/d(x_j)\ge 2^{j-i}/8$ for $i<j$. Hence
\eqref{eq:flat-steps}, \eqref{eq:basic} and \eqref{eq:bound} give
\[
 k_{D'}(y_i,y_{i+1})\le S,\qquad
 k_{D'}(y_i,y_j)\ge \frac{\log2}{M}|i-j|-\frac{c+\log8}{M}.
\]
In view of Claim~\ref{clm:flat-detour}, Lemma~\ref{lem:chain}
applies to $(y_i)_{-N}^N$ with constant $C_2$. Let $h_i=d'(y_i)$
and let $i_-,i_+$ maximize $h_i$ on $[-N,0]$ and $[0,N]$,
respectively. Apply \eqref{eq:sum} on each half and
\eqref{eq:middle} at $0$ on $[i_-,i_+]$. Since $h_0=\beta$,
\[
 \min\{\|y_{-N}-y_0\|,\|y_N-y_0\|\}
 \le C_2\min\{h_{i_-},h_{i_+}\}
 \le C_2^2\beta .
\]
As $\|y_0-y\|\le C\beta$, at least one of $y_{-N},y_N$ lies in
$B(y,l_0\beta)$. By Claim~\ref{clm:flat-patch} and \eqref{eq:ball}, the corresponding
endpoint $x_i$ satisfies
$e^{-B_1}R\le\delta_G(x_i)\le e^{B_1}R$. But by \eqref{eq:flat-levels},
\[
 \delta_G(x_{-N})\ge d(x_{-N})=2^N\theta R>e^{B_1}R,\qquad
 \delta_G(x_N)\le\|x_N-z\|\le 2^{-N}\theta R<e^{-B_1}R .
\]
This contradiction proves the lemma.
\end{proof}

\Needspace{8\baselineskip}
\subsection{A common control function in all dimensions}

\begin{proof}[Proof of Theorem~\ref{thm:flat}]
We verify the two inclusions in Lemma~\ref{lem:transfer}. Let $n>n_0$ and
$a\in A$. By \eqref{eq:flat-power}, \eqref{eq:flat-image} and
$2\beta(a)\le\Delta_a$, for $0<u\le\theta$ we have
\[
 g(B(a,uR_a))\subset \cl B(g(a),2Cb_{uR_a}(a))
 \subset \cl B(g(a),C^2(u/\theta)^\alpha\Delta_a).
\]
For the inverse inclusion we use the same transverse segment at every
scale. Since $d(a+t\nu)=t$ for $0<t\le t_a$, integration on this
segment and \eqref{eq:basic} give, for $0<s\le t_a$,
\[
 k_D(p_s(a),p_{t_a}(a))=\log(t_a/s).
\]
Hence \eqref{eq:bound}, \eqref{eq:basic} and
Lemma~\ref{lem:flat-compare} yield
\[
 b_s(a)\ge e^{-c}(s/t_a)^M\beta(a)
 \ge \frac{e^{-c}}{C_3}(s/t_a)^M\Delta_a .
\]
For $0<u\le e^{-c}/C_3$ set $s=t_a(C_3e^c u)^{1/M}$. Then
$u\Delta_a\le b_s(a)$. By \eqref{eq:flat-image} and
\eqref{eq:flat-lift},
\[
 h(B(g(a),u\Delta_a))\subset \cl B(a,C_*s)
 =\cl B\bigl(a,C_*\theta(C_3e^c u)^{1/M}R_a\bigr).
\]
This proves \eqref{eq:transfer} with
$\gamma=\min\{\alpha,1/M\}$ and $t_0=\min\{\theta,e^{-c}/C_3\}$.
Apply Lemma~\ref{lem:transfer} to the
$\psi$-solid restriction. For $n>n_0$ this gives a control function
$\omega$ depending only on $\ph$.

Write $\omega_n$ for the control
function in Corollary~\ref{cor:fixedn} and $\omega_\infty$ for a
common control in Theorem~\ref{thm:positive} and
Corollary~\ref{cor:pole}. We may take
\begin{equation}\label{eq:flat-final}
 \ph_1(t)=\omega_\infty(t)+\omega(t)+\sum_{n=m+2}^{n_0}\omega_n(t).
\end{equation}
Since $n_0$ depends only on $m$ and $\ph$, this finite sum
is a control function with the required dependence.
\end{proof}

\section{Removability in Hilbert spaces}\label{sec:half}

Let $H$ be an infinite-dimensional real Hilbert space and put
$\mu=\hdim H$. We use the Hilbert norm on all products.
For $G$ and $F$ as in Theorem~\ref{thm:affine}, the inequality
$\hdim F<\mu$ implies the covering condition \eqref{eq:N}, so the
extension follows from Section~\ref{sec:open}. When $\hdim F=\mu$,
we construct a bi-Lipschitz mapping whose extension takes a point
of $G\cap F$ to the boundary of its image. The construction rests
on the following proposition.

\begin{proposition}\label{prop:half}
Let $E$ and $K$ be real Hilbert spaces with
$\hdim E=\hdim K\ge\aleph_0$. There is an $L$-bi-Lipschitz homeomorphism
\begin{equation}\label{eq:half}
 \Psi:E\oplus_2 K\longrightarrow E\times[0,\infty)
\end{equation}
such that $\Psi(y,0)=(y,0)$ and the last coordinate of
$\Psi(y,z)$ is $\|z\|$. The constant $L$ is absolute.
\end{proposition}

For separable $E$ and $K$, we can take $\Psi$ to be the inverse
of the mapping
constructed by Hamad \cite[Theorem~1.2]{Hamad}. In his application
to nonseparable spaces \cite[Section~4]{Hamad} the normal space $K$
is still separable. Here we allow $\hdim E=\hdim K$ to be any
infinite cardinal. We first deduce
Theorem~\ref{thm:affine} and then give the construction in
Section~\ref{sec:dyadic}.

\subsection{Removability of closed affine subspaces}\label{sec:classproof}

Under $\Psi$, the distance to $E\times\{0\}$ becomes the height
above the boundary of the half-space. Thus, to obtain a
counterexample for a deleted set $A$, it suffices to find a
suitable affine subspace whose intersection with $G$ lies in $A$.

\begin{proposition}\label{prop:obstruction}
Let $G\subset H$ be a domain and $A$ a relatively closed subset
of $G$ such that $D=G\setminus A$ is a dense subdomain. Suppose
that $a\in A$ and $E$ is a closed linear subspace of $H$ with
\begin{equation}\label{eq:flat}
 G\cap(a+E)\subset A,\qquad
 \hdim E=\hdim E^\perp=\hdim H .
\end{equation}
Then there is an $L$-bi-Lipschitz mapping $g:G\to E\oplus_2\R$
such that $g(D)$ is a proper domain and $g$ fails to be open
precisely at the points of $G\cap(a+E)$. Here $L$ is as in
Proposition~\ref{prop:half}. If $G$ is bounded, so is $g(D)$.
\end{proposition}

\begin{proof}
Take $K=E^\perp$ in Proposition~\ref{prop:half} and set
\[
 g(x)=\Psi(x-a),\qquad x\in G.
\]
The last coordinate of $g(x)$ equals $\dist(x,a+E)$.
Since $\Psi$ is a homeomorphism onto the closed half-space, it
maps the complement of $E\times\{0\}$ homeomorphically onto the
open half-space. Thus $g$ is open on $G\setminus(a+E)$ and
$g(D)$ is a domain in that half-space. On its boundary we have
\begin{equation}\label{eq:contact}
 g(G)\cap(E\times\{0\})=\{(x-a,0):x\in G\cap(a+E)\}.
\end{equation}
As $g(G)\subset E\times[0,\infty)$, each point in \eqref{eq:contact}
lies on $\partial g(G)$. The bound on $g(D)$ for bounded $G$ follows from
$\|g(x)\|\le L\|x-a\|$.
\end{proof}

We record where the codimension assumption enters the proof.

\begin{lemma}\label{lem:connected}
Let $G$ be a domain in a real Hilbert space $H$ and let $F$
be a closed affine subspace of codimension at least two.
Then $G\setminus F$ is a dense subdomain of $G$.
\end{lemma}

\begin{proof}
Fix $a\in F$ and let $\pi(x)$ be the orthogonal projection of
$x-a$ onto $N=(F-a)^\perp$. If $B\subset G$ is a ball and
$x,z\in B\setminus F$, choose $w\in B$ such that
\[
 \pi(w)\notin\{-s\pi(x):s\ge0\}\cup\{-s\pi(z):s\ge0\}.
\]
Such a point exists since $\pi(B)$ is an open ball in $N$ and
$\dim N\ge2$. Neither $[\pi(x),\pi(w)]$ nor $[\pi(w),\pi(z)]$
contains $0$, and so $[x,w]\cup[w,z]\subset B\setminus F$.
Any two points of $G\setminus F$ can be joined in $G$ by a
finite chain of balls. As $F$ has empty interior, each successive
overlap contains a point outside $F$. Applying the preceding
argument in each ball proves the assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:affine}]
By Lemma~\ref{lem:connected}, $D$ is a dense subdomain of $G$.
Since $D$ is nowhere locally compact, every Banach space containing
a domain homeomorphic to $D$ is infinite dimensional.

Assume \textup{(1)}. If $F$ is finite dimensional, its intersection
with each closed $k_G$-ball is closed and bounded by \eqref{eq:ball},
hence compact. This gives \eqref{eq:P}. If $F$ is infinite
dimensional, then
\begin{equation}\label{eq:cardinal}
 \dens A\le\hdim F<\hdim H=\dens H.
\end{equation}
Indeed, an orthonormal basis is separated and its rational
linear span is dense. Hence the density of an infinite-dimensional
Hilbert space equals its Hilbert dimension, and density is
monotone for metric subspaces. This proves \eqref{eq:density}.
In either case \eqref{eq:N} holds, so Theorem~\ref{thm:positive}
and Corollary~\ref{cor:pole} give \textup{(2)} and \textup{(3)},
respectively.

We next show that either \textup{(2)} or \textup{(3)} implies
\textup{(4)}. Let $f:D\to D'\subset Y$ be an $L$-bi-Lipschitz homeomorphism onto
a domain. The incompleteness of $D$ implies $D'\ne Y$.
By completeness of $Y$, $f$ has a unique continuous extension
$g:G\to Y$, which is $L$-bi-Lipschitz onto its image. Now $f$
is $L^2$-quasihyperbolic and satisfies \eqref{eq:B}. Hence
\textup{(2)} gives the openness of $g(G)$.

Under \textup{(3)}, it remains to consider the case in which
$J_b\circ f$, $b\notin D'$, extends to a homeomorphism $h$ of
$G$ onto a domain $G'$. If $g(a)=b$ for
some $a\in A$, then
\[
 \|h(x)\|=\|f(x)-b\|^{-1}\longrightarrow\infty
       \qquad (D\ni x\to a),
\]
contrary to the continuity of $h$. Thus $b\notin g(G)$, and by
density $h=J_b\circ g$. Consequently $g(G)=J_b^{-1}(G')$ is open.

Finally, assume \textup{(4)} and suppose, to the contrary, that
$\hdim F=\mu$. Choose $a\in G\cap F$ and partition
an orthonormal basis of $F-a$ into two sets of cardinality $\mu$.
Let $E$ be the closed linear span of the first set. Then
$a+E\subset F$, and the second set lies in $E^\perp$.
Thus \eqref{eq:flat} holds even if $F$ has finite codimension.
Take $g$ as in Proposition~\ref{prop:obstruction}. The restriction
$g|_D$ maps $D$ onto a domain, but its unique continuous extension
$g$ satisfies $g(a)\in\partial g(G)$, contrary to \textup{(4)}.

If $G$ is bounded, all the bi-Lipschitz mappings just considered
have bounded image. The same argument therefore proves the
equivalences with the stated restriction.
\end{proof}

\begin{remark}\label{rem:free}
The proof shows that \eqref{eq:N} is equivalent to each of the
four conditions in Theorem~\ref{thm:affine}. The equivalences
persist if both the mappings and their extensions in \textup{(2)}
and \textup{(3)} are required to be freely quasiconformal. Indeed,
Theorem~\ref{thm:positive} and Corollary~\ref{cor:pole} preserve
this property quantitatively. For the converse, the restriction
$g|_D$ in Proposition~\ref{prop:obstruction} is $L^2$-quasihyperbolic
on each subdomain by the observation following
Definition~\ref{def:fqc}.
\end{remark}

Removability up to an inversion depends on the ambient space. Let $F$ be a separable
infinite-dimensional closed subspace of a nonseparable $H$ and
take $G=B_H(0,1)$. Then \eqref{eq:density} holds, although
\eqref{eq:P} fails. Indeed, for any orthonormal sequence $(e_j)$
in $F$, \eqref{eq:segment} gives
\[
 \{e_j/2:j\ge1\}\subset F\cap\cl B_{k_G}(0,\log 2).
\]
These points are $1/\sqrt2$ apart, so this intersection is not
compact. Nevertheless $G\cap F$ is removable up to an inversion
by Theorem~\ref{thm:affine}. If instead the ambient space is
$F\oplus_2\R^2$, the same $F$ gives a negative answer to the first
part of Problem~\ref{q:vaisala}. We describe the mapping explicitly.

\begin{example}\label{ex:two}
Let $H_1,H_2$ be copies of the real Hilbert space $\ell^2$, and put
\begin{equation}\label{eq:twomodel}
 \begin{split}
 H&=H_1\oplus_2 H_2\oplus_2\R^2,\qquad G=B_H(0,1),\\
 F&=H_1\oplus H_2\oplus\{0\},\qquad
 E=H_1\oplus\{0\}\oplus\{0\}.
 \end{split}
\end{equation}
Write $A=G\cap F$ and $D=G\setminus F$. We construct a bi-Lipschitz
homeomorphism of $D$ onto a bounded domain whose unique continuous
extension to $G$ fails to be open precisely at the points of $G\cap E$.

Since $\codim F=2$, Lemma~\ref{lem:connected} shows that $D$ is a
dense subdomain of $G$. Identify $E$ with $H_1$ and put
$K=E^\perp=H_2\oplus_2\R^2$. Then
\[
 \hdim E=\hdim K=\aleph_0 .
\]
Take $\Psi$ as in Proposition~\ref{prop:half} for these spaces
$E$ and $K$, and put $Y=H_1\oplus_2\R$. For $x=(x_1,x_2,v)\in G$ set
\[
 g(x)=\Psi(x_1,(x_2,v)),\qquad f=g|_D,\qquad D'=f(D).
\]
Thus $g$ is $L$-bi-Lipschitz onto its image, and the last coordinate
of $g(x)$ is
\begin{equation}\label{eq:height2}
 h(x)=\bigl(\|x_2\|^2+\|v\|^2\bigr)^{1/2}.
\end{equation}

We first show that $D'$ is a bounded domain in $Y$. By
Proposition~\ref{prop:half}, $\Psi$ is a homeomorphism onto the
closed half-space and $\Psi^{-1}(H_1\times\{0\})=E$. Thus its restriction
\[
 \Psi|_{H\setminus E}:H\setminus E\longrightarrow H_1\times(0,\infty)
\]
is a homeomorphism onto the open half-space. As $E\subset F$, the
set $D$ is open and connected in $H\setminus E$. Thus $D'$ is
open and connected in the open half-space and hence is a domain
in $Y$. Since $g(0)=0$, we have $\|g(x)\|\le L\|x\|<L$, so that
$D'\subset B_Y(0,L)$.

For every subdomain $U$ of $D$, the restriction $f|_U$ is an
$L$-bi-Lipschitz homeomorphism onto the domain $f(U)$. By the
observation following Definition~\ref{def:fqc},
\[
 L^{-2}k_U(x,z)\le k_{f(U)}(f(x),f(z))\le L^2k_U(x,z)
 \qquad (x,z\in U).
\]
In particular, $f$ is solid and satisfies \eqref{eq:B}.

By the density of $D$ in $G$, the only continuous extension of $f$
to $G$ is $g$. By \eqref{eq:height2} and the identity
$\Psi(x_1,0)=(x_1,0)$,
\[
 g(G)\cap(H_1\times\{0\})=g(G\cap E)=B_{H_1}(0,1)\times\{0\}.
\]
Since $g(G)\subset H_1\times[0,\infty)$, every neighborhood of
each point on the right meets the complement of $g(G)$. Thus
$g(G\cap E)\subset\partial_Y g(G)$. On the other hand, $g$ is open
on $G\setminus E$. Hence $g$ fails to be open precisely on
$G\cap E$, a proper subset of $A$. In particular, $f$ has no solid
extension to $G$.

Finally, let $b\in Y\setminus D'$. If $b\in g(G)$, then $g(a)=b$
for some $a\in A$, and
\[
 \|J_b(f(x))\|=\frac{1}{\|f(x)-g(a)\|}\longrightarrow\infty
 \qquad (D\ni x\to a).
\]
If $b\notin g(G)$, the only continuous extension of $J_b\circ f$
is $J_b\circ g$. Since $J_b$ is a homeomorphism of $Y\setminus\{b\}$
onto $Y\setminus\{0\}$, the openness of $J_b(g(G))$ would imply
that of $g(G)$, a contradiction. Thus $A$ remains nonremovable
even up to an inversion. Figure~\ref{fig:height} shows the height
in \eqref{eq:height2} on a two-dimensional section.
\end{example}

\begin{figure}[htbp]
\centering
% Sections of the scalar height on the open unit disc.
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,line cap=round,line join=round,
 axis/.style={draw=GuideInk,line width=.59pt,-{Stealth[length=4.6pt,width=3.65pt]}},
 guide/.style={draw=MeshInk!67,line width=.44pt,dash pattern=on 2.3pt off 2.1pt},
 rim/.style={draw=MeshInk,line width=.7pt,dash pattern=on 2.9pt off 2.1pt},
 cut/.style={draw=BallInk,line width=1.47pt,dash pattern=on 5pt off 2.4pt,
             preaction={draw=white,solid,line width=2.62pt}},
 slice/.style={draw=PathInk,line width=1.44pt,
               preaction={draw=white,line width=2.75pt}},
 open/.style={circle,draw=#1,fill=white,line width=.88pt,inner sep=0pt,minimum size=4.2pt},
 dotmark/.style={circle,fill=#1,draw=white,line width=.68pt,inner sep=0pt,minimum size=5.35pt},
 key/.style={text=PathInk,anchor=base},
 inner sep=1.6pt]
 \pgfmathsetmacro{\endS}{sqrt(3)/2}
 % Three common levels h=1/4, 1/2, 3/4 are traced in all panels.
 \begin{scope}[shift={(2.37,.06)},x=1.98cm,y=1.98cm]
  \shade[inner color=white,outer color=SeaMid!59] (0,0) circle[radius=1];
  \foreach \r in {.25,.5,.75}
    \draw[MeshInk!62,line width=.42pt] (0,0) circle[radius=\r];
  \draw[rim] (0,0) circle[radius=1];
  \draw[GuideInk,line width=.57pt] (-1.12,0)--(-1,0);
  \draw[axis] (1,0)--(1.17,0) node[right] {$s$};
  \draw[axis] (0,-1.11)--(0,1.235) node[above] {$t$};
  \foreach \k in {-1,1} \draw[cut] (0,0)--(\k,0);
  \draw[slice] (-\endS,.5)--(\endS,.5);
  \foreach \k in {-1,1} {
    \node[open=BallInk] at (\k,0) {};
    \node[open=PathInk] at ({\k*\endS},.5) {};
  }
  \node[dotmark=PathInk] at (0,.5) {};
  \node[dotmark=PaperInk] at (0,0) {};
  \node[below left=1.6pt] at (0,0) {$0$};
  \node[text=PathInk,font=\footnotesize] at (-.112,.357) {$\tfrac12$};
 \end{scope}
 % Project (s,t,h) to (2.38s, 2.80h + 1.47t). The rim is not included.
 \begin{scope}[shift={(7.91,-2.03)},x=2.38cm,y=1cm]
  \def\Hcone{2.80}
  \def\Dcone{1.47}
  \pgfmathsetmacro{\tauCone}{asin(\Dcone/\Hcone)}
  \pgfmathsetmacro{\aCone}{cos(\tauCone)}
  \pgfmathsetmacro{\bCone}{\Hcone-\Dcone*sin(\tauCone)}
  \shade[shading=Qcone] (0,0)--(\aCone,\bCone)
    arc[start angle=-\tauCone,end angle=180+\tauCone,x radius=1,y radius=\Dcone]--cycle;
  \shade[shading=Qinner] (0,\Hcone) ellipse[x radius=1,y radius=\Dcone];
  % The far portion of each level circle is drawn more lightly.
  \foreach \r in {.25,.5,.75}{
    \draw[MeshInk!57,line width=.34pt,dash pattern=on 1.6pt off 1.55pt]
        ({\r*\aCone},{\r*\bCone})
        arc[start angle=-\tauCone,end angle=180+\tauCone,x radius=\r,y radius={\r*\Dcone}];
    \draw[MeshInk!85,line width=.53pt]
        ({-\r*\aCone},{\r*\bCone})
        arc[start angle=180+\tauCone,end angle=360-\tauCone,x radius=\r,y radius={\r*\Dcone}];
  }
  \foreach \az in {25,55,125,155,222,240,255,285,300,318}{
    \draw[MeshInk!53,line width=.31pt]
      ({.16*cos(\az)},{.16*(\Hcone+\Dcone*sin(\az))})--({cos(\az)},{\Hcone+\Dcone*sin(\az)});
  }
  \draw[SeaDeep!85!PathInk,line width=.74pt] (-\aCone,\bCone)--(0,0)--(\aCone,\bCone);
  \draw[rim] (\aCone,\bCone)
       arc[start angle=-\tauCone,end angle=180+\tauCone,x radius=1,y radius=\Dcone];
  \draw[draw=white,line width=1.6pt] (-\aCone,\bCone)
       arc[start angle=180+\tauCone,end angle=360-\tauCone,x radius=1,y radius=\Dcone];
  \draw[rim,MeshInk!78!PathInk,line width=.82pt] (-\aCone,\bCone)
       arc[start angle=180+\tauCone,end angle=360-\tauCone,x radius=1,y radius=\Dcone];
  \draw[GuideInk!72,line width=.48pt,dash pattern=on 2.45pt off 2pt] (0,0)--(0,4.27);
  \draw[axis] (0,4.27)--(0,4.54) node[above] {$h$};
  \foreach \k in {-1,1} \draw[cut] (0,0)--(\k,\Hcone);
  \draw[slice,domain=-\endS:\endS,samples=85] plot (\x,{\Hcone*sqrt(\x*\x+.25)+.5*\Dcone});
  \foreach \k in {-1,1}{
    \node[open=BallInk] at (\k,\Hcone) {};
    \node[open=PathInk] at ({\k*\endS},{\Hcone+.5*\Dcone}) {};
  }
  \node[dotmark=PaperInk] at (0,0) {};
  \node[dotmark=PathInk] at (0,{.5*(\Hcone+\Dcone)}) {};
  \node[below=2.5pt] at (0,0) {$0$};
 \end{scope}
 % Two profiles with s on the common horizontal axis.
 \begin{scope}[shift={(13.47,-1.65)},x=2.14cm,y=3.55cm]
  \shade[bottom color=white,top color=SeaMid!27] (-1,0) rectangle (1,1);
  \draw[guide] (-1,0)--(-1,1)--(1,1)--(1,0);
  \foreach \r in {.25,.5,.75}
     \draw[MeshInk!43,line width=.36pt] (-1,\r)--(1,\r);
  \draw[axis] (-1.12,0)--(1.15,0) node[right] {$s$};
  \draw[axis] (0,-.05)--(0,1.17) node[above] {$h$};
  \node[above left=1pt,text=GuideInk] at (0,1) {$1$};
  \foreach \k in {-1,1}{
    \draw[GuideInk,line width=.54pt] (\k,.017)--(\k,-.017) node[below=1pt] {$\k$};
  }
  \foreach \k in {-1,1} \draw[cut] (0,0)--(\k,1);
  \draw[slice,domain=-\endS:\endS,samples=85] plot (\x,{sqrt(\x*\x+.25)});
  \foreach \k in {-1,1}{
    \node[open=BallInk] at (\k,1) {};
    \node[open=PathInk] at ({\k*\endS},1) {};
  }
  \node[dotmark=PaperInk] at (0,0) {};
  \node[dotmark=PathInk] at (0,.5) {};
  \node[below left=1.75pt] at (0,0) {$0$};
  \node[below left=2pt,text=GuideInk] at (0,.5) {$\tfrac12$};
  \node[text=PathInk,inner sep=1pt] at (-.325,.847) {$t=\tfrac12$};
  \node[text=BallInk,inner sep=1pt] at (.674,.338) {$t=0$};
 \end{scope}
 \node[key] at (2.37,-2.96) {\textbf{(a)}\enspace $s^2+t^2<1$};
 \node[key] at (7.91,-2.96) {\textbf{(b)}\enspace $h=\sqrt{s^2+t^2}$};
 \node[key] at (13.47,-2.96) {\textbf{(c)}\enspace $|s|,\quad \sqrt{s^2+\tfrac14}$};
\end{tikzpicture}
\caption{In Example~\ref{ex:two} take $x=(0,se,tu)$ for unit vectors $e\in H_2$ and $u\in\R^2$.
In (a), $G\cap F$ cuts out the open diameter $t=0$ and $G\cap E$ meets the section only at the origin.
Panel (b) shows the graph of the height of $g$. The dashed and solid curves in (c) correspond to $t=0$ and $t=1/2$, respectively. The fine lines mark the levels $1/4$, $1/2$ and $3/4$ in all three panels.}\label{fig:height}
\end{figure}

\subsection{A bi-Lipschitz mapping onto a closed half-space}\label{sec:dyadic}

To prove Proposition~\ref{prop:half}, write $z\ne0$ as $z=ru$, where $r>0$ and
$u$ lies on the unit sphere $S_K$ of $K$. At each fixed height $r$,
the first coordinate $x$ of $\Psi(y,ru)=(x,r)$ must determine
both $y$ and $u$. We use the coordinate changes and the dyadic
recurrence of Hamad~\cite[Sections~2 and~3]{Hamad}. We shall
identify $E$ with a countable Hilbert sum in such a way that
$x_j,x_{j+1}$ determine $y_j$ and a product of orthogonal
operators recovers $u$. We allow $K$ to be nonseparable.
Throughout this subsection $C$ denotes an absolute constant
independent of the Hilbert dimension of $K$, and its value may
change from one occurrence to the next.

Let $\mathfrak g$ be the real Hilbert space of skew-adjoint
Hilbert--Schmidt operators on $K$, and let
$\mathcal A=L^2([0,1];\mathfrak g)$ be the Bochner space.
For $a\in\mathcal A$ define $W(a)$ by the initial value problem
\begin{equation}\label{eq:pathode}
 W_a'(t)=a(t)W_a(t),\qquad W_a(0)=I,\qquad W(a)=W_a(1).
\end{equation}
Since $\|A\|_{\op}\le\|A\|_{\HS}$ for $A\in\mathfrak g$,
the inclusion of $\mathfrak g$ into the space of bounded
operators on $K$ is continuous. Hence $a$ is strongly measurable
in the operator norm and $\int_0^1\|a(t)\|_{\op}\,dt\le\|a\|_{\mathcal A}$.
For every operator-valued path $V$ continuous in this norm,
$t\mapsto a(t)V(t)$ is therefore Bochner integrable. This
allows us to solve the integral equation
\begin{equation}\label{eq:pathint}
 W_a(t)=I+\int_0^t a(v)W_a(v)\,dv.
\end{equation}
Iterating \eqref{eq:pathint} gives a series whose term of order
$j$ is an integral over $0<v_1<\cdots<v_j<t$. Its norm is at most
\[
 \frac{1}{j!}\left(\int_0^t\|a(v)\|_{\op}\,dv\right)^j
 \le\frac{\|a\|_{\mathcal A}^j}{j!}.
\]
The series converges uniformly. Applying the same estimate to
the difference of two solutions gives uniqueness. The solution
is absolutely continuous in the operator norm and satisfies
\eqref{eq:pathode} almost everywhere by differentiation of the
Bochner integral.

Since $a^*=-a$, we have $(W_a^*W_a)'=0$ almost everywhere,
and hence $W_a^*W_a=I$. To prove surjectivity, set
$U=W_aW_a^*-I$. Then $U(0)=0$ and $U'=aU-Ua$ almost
everywhere. Integrating, we obtain
\[
 \|U(t)\|_{\op}\le
 2\int_0^t\|a(v)\|_{\op}\,\|U(v)\|_{\op}\,dv .
\]
Gr\"onwall's inequality gives $U=0$. Thus $W_a(t)$ is orthogonal
for every $t$. Integrating $(W_a^*W_c)'=W_a^*(c-a)W_c$
and using $\|W_a(t)-W_c(t)\|_{\op}=\|I-W_a(t)^*W_c(t)\|_{\op}$,
we obtain
\begin{equation}\label{eq:pathstability}
 \sup_{0\le t\le1}\|W_a(t)-W_c(t)\|_{\op}
 \le \|a-c\|_{\mathcal A}.
\end{equation}

We shall use Hamad's coordinate change
\cite[Lemma~2.2 and Proposition~2.3]{Hamad} with estimates
uniform in $K$. At $s=1$ the vector $W(T_{1,b}a)b$ is independent
of $b$. This will allow us to recover $y_j$ from two consecutive
coordinates of $x$.

\begin{lemma}\label{lem:coordinate}
There are $e\in S_K$ and bijections $T_{s,b}:\mathcal A\to\mathcal A$,
$0\le s\le1$, $b\in S_K$, such that
\begin{equation}\label{eq:cancel}
 T_{0,b}=\id,\qquad W(T_{1,b}a)b=W(a)e .
\end{equation}
For either choice of sign put $P_{s,b}=T_{s,b}^{\pm1}-\id$.
There is an absolute constant $C$ such that, for all
$a,c\in\mathcal A$, $s,t\in[0,1]$ and $b,d\in S_K$,
\begin{equation}\label{eq:disp}
 \begin{split}
 \|P_{s,b}(a)\|_{\mathcal A}&\le C,\\
 \|P_{s,b}(a)-P_{t,d}(c)\|_{\mathcal A}
 &\le C\bigl(\|a-c\|_{\mathcal A}+|s-t|+\|b-d\|\bigr).
 \end{split}
\end{equation}
\end{lemma}

\begin{proof}
We first obtain a Lipschitz retraction of $\cl B_K(0,1)$ onto
$S_K$ with a bound independent of $K$. Write $K=\ell^2\oplus_2K_1$.
By Benyamini and Sternfeld \cite{BS}, there is a Lipschitz retraction
$R_0:\cl B_{\ell^2}(0,1)\to S_{\ell^2}$, which we fix once and
for all. See also Bolibok \cite{B04} for an explicit construction.
For $v=(z,w)\in\cl B_K(0,1)$, set
\[
 t=\max\{\|z\|,1-\|w\|\},\qquad
 V_0(v)=(tR_0(z/t),w),
\]
where the first component is zero if $t=0$. We have
$\|V_0(v)\|^2\ge(1-\|w\|)^2+\|w\|^2\ge1/2$.
On $S_K$ we have $t=\|z\|$, so $V_0(v)=v$.
For $v'=(z',w')$ with corresponding parameter $t'\le t$,
writing $L_0=\operatorname{Lip}(R_0)$, we have
\[
 \|tR_0(z/t)-t'R_0(z'/t')\|
 \le (1+L_0)|t-t'|+L_0\|z-z'\|.
\]
Indeed, if $t'>0$, then
$t\|z/t-z'/t'\|\le\|z-z'\|+t-t'$ since $\|z'\|\le t'$.
If $t'=0$, the left hand side of the displayed inequality
equals $t$. Since $t$ is $1$-Lipschitz and $\|V_0(v)\|\ge1/\sqrt2$,
the map $R(v)=V_0(v)/\|V_0(v)\|$ is a retraction onto $S_K$ with
Lipschitz constant bounded in terms of $L_0$ alone. Put $e=R(0)$.

We next construct a Lipschitz map $b\mapsto p_b$ from $S_K$
to $\mathcal A$ such that $W(p_b)b=e$. Let $m$ be the
least integer greater than $4\operatorname{Lip}(R)$.
For each $b\in S_K$ join $b$ to $e$ by the polygonal path $w_b$
with vertices
\[
 w_b(j/m)=R((1-j/m)b),\qquad 0\le j\le m.
\]
Consecutive vertices are at distance at most
$\operatorname{Lip}(R)/m<1/4$. Thus
$3/4\le\|w_b(t)\|\le1$ and $\|w_b'\|_\infty\le\operatorname{Lip}(R)$.
The maps $b\mapsto w_b$ and $b\mapsto w_b'$ have Lipschitz
constants in $L^\infty$ at most $\operatorname{Lip}(R)$ and
$2m\operatorname{Lip}(R)$, respectively. Write
$(u\otimes v)z=\langle z,v\rangle u$ and put
\[
 p_b=\frac{w_b'\otimes w_b-w_b\otimes w_b'}{\|w_b\|^2}.
\]
This operator is skew-adjoint almost everywhere. Since
$\|u\otimes v\|_{\HS}=\|u\|\|v\|$ and $m\le4\operatorname{Lip}(R)+1$,
the preceding bounds give $\|p_b\|_{\mathcal A}\le C$ and
$\|p_b-p_d\|_{\mathcal A}\le C\|b-d\|$. For $j/m<t<(j+1)/m$ we have
\[
 p_b\frac{w_b}{\|w_b\|}
 =\frac{w_b'}{\|w_b\|}
  -\frac{\langle w_b',w_b\rangle w_b}{\|w_b\|^3}
 =\left(\frac{w_b}{\|w_b\|}\right)' .
\]
Both $W_{p_b}(t)b$ and $w_b(t)/\|w_b(t)\|$ therefore solve
$v'=p_bv$, $v(0)=b$. Uniqueness gives $W(p_b)b=e$ at $t=1$.

It remains to realize the product $W(a)W(p_b)$ as the endpoint
of a path of the form \eqref{eq:pathode}. For $p\in\mathcal A$ put
\[
 L_p(a)=a+W_a pW_a^*,\qquad \widehat p=-W_p^*pW_p .
\]
The products are taken pointwise in $t$. Multiplication on
either side by a bounded operator is continuous in the
Hilbert--Schmidt norm, and orthogonal conjugation preserves
$\mathfrak g$ and its norm. Thus both expressions are strongly
measurable and belong to $\mathcal A$. By the product rule
and uniqueness in \eqref{eq:pathode}, we have the path identities
\[
 W_{L_p(a)}=W_aW_p,\qquad W_{\widehat p}=W_p^*.
\]
Consequently
\[
 L_{\widehat p}(L_p(a))
 =a+W_a\bigl(p+W_p\widehat pW_p^*\bigr)W_a^*=a .
\]
Since $\widehat{\widehat p}=p$, this also gives
$L_p(L_{\widehat p}(a))=a$. Hence $L_p^{-1}=L_{\widehat p}$.
Taking $T_{s,b}=L_{s p_b}$, we have $T_{0,b}=\id$ and
$W(T_{1,b}a)b=W(a)W(p_b)b=W(a)e$.

To prove \eqref{eq:disp}, we use the orthogonal invariance of the
Hilbert--Schmidt norm and \eqref{eq:pathstability} to obtain
\[
 \|W_a pW_a^*-W_c qW_c^*\|_{\mathcal A}
 \le\|p-q\|_{\mathcal A}
    +2\|q\|_{\mathcal A}\|a-c\|_{\mathcal A}.
\]
The same bound holds with $W_a,W_c$ replaced by their adjoints.
In particular,
\[
 \|\widehat p-\widehat q\|_{\mathcal A}
 \le (1+2\|q\|_{\mathcal A})\|p-q\|_{\mathcal A},
 \qquad \|\widehat p\|_{\mathcal A}=\|p\|_{\mathcal A}.
\]
Thus $(s,b)\mapsto s p_b$ and $(s,b)\mapsto\widehat{s p_b}$
are bounded Lipschitz maps with absolute bounds. Applying the
conjugation estimate to each of them gives \eqref{eq:disp} for
both choices of sign.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:half}]
Let $(e_i)_{i\in I}$ be an orthonormal basis of $K$ and fix a
total order on $I$. The operators
$(e_i\otimes e_j-e_j\otimes e_i)/\sqrt2$, $i<j$, form an
orthonormal basis of $\mathfrak g$. Indeed, for $A\in\mathfrak g$,
\[
 \|A\|_{\HS}^2
 =\sum_{j\in I}\sum_{i\in I}|\langle Ae_j,e_i\rangle|^2
 =2\sum_{i<j}|\langle Ae_j,e_i\rangle|^2 .
\]
Even when $I$ is uncountable, at most countably many entries
are nonzero. Retaining finitely many pairs of opposite entries
therefore gives approximations in the Hilbert--Schmidt norm.
Taking tensor products with a countable orthonormal basis of
$L^2[0,1]$ gives an orthonormal basis of $\mathcal A$. To see
completeness, approximate the scalar and operator factors of each
simple function $\sum_l\mathbf 1_{B_l}A_l$ by finite linear
combinations of their respective basis elements, and use the
density of simple functions in the Bochner space.
Since $I$ is infinite, the set of pairs $i<j$ has cardinality $|I|$
and $\aleph_0|I|=|I|$. Hence
\[
 \hdim\ell^2(\Z;\mathcal A)=\hdim\mathcal A=|I|=\hdim E.
\]
We identify $E$ isometrically with $\ell^2(\Z;\mathcal A)$.

\step{The mapping at positive heights.}Fix $r>0$. For $j\in\Z$ put
\[
 \lambda_j=2^{-j},\qquad s_j=\max\{0,\min\{1,r/\lambda_j-1\}\}.
\]
Choose $k\in\Z$ with $\lambda_k\le r\le 2\lambda_k$.
Then $s_j=0$ for $j<k$ and $s_j=1$ for $j>k$. Thus as $r$
varies in this interval only $s_k$ can change.

Let $y=(y_j)\in E$ and $u\in S_K$. We shall show that the
relation $\Psi(y,ru)=(x,r)$ is uniquely determined by the system
\begin{equation}\label{eq:dyad}
 y_j=\lambda_j T_{s_j,b_j}(x_j/\lambda_j),\qquad
 b_{j-1}=W(y_j/\lambda_j)b_j \quad(j\in\Z),
\end{equation}
where $b_j\in S_K$ and $b_j\to u$ as $j\to-\infty$.
Indeed, put $D_j(y)=W(y_j/\lambda_j)^*$. The recurrence
$b_j=D_j(y)b_{j-1}$ can be solved independently of $x$.
Using $W(0)=I$, \eqref{eq:pathstability} and
$\sum_{j\le n}\lambda_j^{-2}=4/(3\lambda_n^2)$, we obtain by
the Cauchy--Schwarz inequality
\begin{equation}\label{eq:tail}
 \sum_{j\le n}\|W(y_j/\lambda_j)-I\|_{\op}
 \le\sum_{j\le n}\frac{\|y_j\|_{\mathcal A}}{\lambda_j}
 \le\frac{2\|y\|}{\sqrt3\,\lambda_n}.
\end{equation}
We can therefore define $Q_n(y)$ by the operator norm limit
\begin{equation}\label{eq:product}
 Q_n(y)=\lim_{l\to-\infty}D_n(y)D_{n-1}(y)\cdots D_l(y).
\end{equation}
Indeed, for $l'<l\le n$, replacing $D_{l'}(y),\ldots,D_{l-1}(y)$
one at a time by $I$ changes the product in norm by at most
$\sum_{l'\le j<l}\|D_j(y)-I\|_{\op}$, since all the other factors
are orthogonal. This bound tends to zero as $l\to-\infty$
by \eqref{eq:tail}. Continuity of multiplication and of the
adjoint in the operator norm gives
$Q_n(y)^*Q_n(y)=Q_n(y)Q_n(y)^*=I$. Moreover,
\[
 Q_n(y)=D_n(y)Q_{n-1}(y),\qquad
 \|Q_n(y)-I\|_{\op}
 \le\sum_{j\le n}\|D_j(y)-I\|_{\op}
 \le \frac{2\|y\|}{\sqrt3\,\lambda_n}.
\]
Thus $Q_n(y)\to I$ as $n\to-\infty$. Put
\begin{equation}\label{eq:recover}
 b_n=Q_n(y)u,\qquad
 x_n=\lambda_n T_{s_n,b_n}^{-1}(y_n/\lambda_n),\qquad
 \Psi(y,ru)=(x,r).
\end{equation}
Then \eqref{eq:dyad} holds and $b_n\to u$ as $n\to-\infty$.
For two solutions with the same $y$ the distance between the
corresponding directions is independent of $n$. If the limits
agree, this distance is zero. Thus $(b_n)$, and hence $x$, are
uniquely determined. Since $x_j=y_j$ for $j<k$, the bound
in \eqref{eq:disp} for $T_{s_j,b_j}^{-1}-\id$ gives
\begin{equation}\label{eq:move}
 \|y-x\|\le C\Big(\sum_{j\ge k}\lambda_j^2\Big)^{1/2}
 =2C\lambda_k/\sqrt3\le 2Cr/\sqrt3 .
\end{equation}
In particular $x\in E$. We complete the definition of $\Psi$ by putting
$\Psi(y,0)=(y,0)$.

\step{The inverse.}Let $x\in E$ and $r>0$. If $\Psi(y,ru)=(x,r)$,
then for each $j\ge k$ we have $s_{j+1}=1$. Applying
\eqref{eq:dyad} at $j+1$ and then \eqref{eq:cancel}, we obtain
\begin{equation}\label{eq:explicitb}
 b_j=W\bigl(T_{1,b_{j+1}}(x_{j+1}/\lambda_{j+1})\bigr)b_{j+1}
     =W(x_{j+1}/\lambda_{j+1})e .
\end{equation}
The last expression specifies all $b_j$ for $j\ge k$ without
any choice of a limiting direction at $+\infty$. Define
\[
 y_j=
 \begin{cases}
  x_j, & j<k,\\
  \lambda_j T_{s_j,b_j}(x_j/\lambda_j), & j\ge k .
 \end{cases}
\]
By \eqref{eq:disp} we again have \eqref{eq:move}, so $y\in E$.
For $j>k$, the choice of $b_{j-1}$ in \eqref{eq:explicitb}
gives $W(y_j/\lambda_j)b_j=W(x_j/\lambda_j)e=b_{j-1}$.
At $j=k$ put $b_{k-1}=W(y_k/\lambda_k)b_k$.
Since $Q_{k-1}(y)=Q_{k-1}(x)$, the only possible direction is
\begin{equation}\label{eq:inverse-direction}
 u=Q_{k-1}(x)^* W(y_k/\lambda_k)b_k .
\end{equation}
This is a unit vector and $Q_{k-1}(y)u=b_{k-1}$. The recurrence
$Q_j(y)=D_j(y)Q_{j-1}(y)$ gives $Q_j(y)u=b_j$ for every $j\ge k$.
For $j<k-1$ put $b_j=Q_j(y)u$. Then $b_j\to u$ as
$j\to-\infty$, and the recurrence holds for every $j$.
For $j<k$ the first equation in \eqref{eq:dyad} holds since
$T_{0,b_j}=\id$. Substitution in \eqref{eq:recover}
therefore returns the given $x$. All choices were forced, so
$\Psi^{-1}(x,r)=(y,ru)$. At height zero $\Psi^{-1}(x,0)=(x,0)$.

At a common endpoint $r=2\lambda_k=\lambda_{k-1}$, we have
$s_k=1$ and $s_{k-1}=0$. Hence $b_{k-1}=W(x_k/\lambda_k)e$
and $y_{k-1}=x_{k-1}$. Thus the formulas obtained with indices
$k$ and $k-1$ agree.

\step{Estimates at a fixed height.}Fix $r>0$ and let $\Delta$
denote the difference of corresponding quantities for two pairs
$(y,u)$ and $(y',u')$. We first estimate the inverse.
For $j\ge k$, use $\lambda_j/\lambda_{j+1}=2$ in
\eqref{eq:explicitb} and apply \eqref{eq:pathstability} and
\eqref{eq:disp} to obtain
\[
 \lambda_j\|\Delta b_j\|\le2\|\Delta x_{j+1}\|_{\mathcal A},
 \qquad
 \|\Delta y_j\|_{\mathcal A}\le
 C\bigl(\|\Delta x_j\|_{\mathcal A}+\|\Delta x_{j+1}\|_{\mathcal A}\bigr).
\]
Since $y_j=x_j$ for $j<k$, we obtain $\|\Delta y\|\le C\|\Delta x\|$.
Changing one factor at a time in the finite products in
\eqref{eq:product} and passing to the limit, we get
\begin{equation}\label{eq:telescoping}
 \|\Delta Q_n\|_{\op}\le
 \sum_{j\le n}\frac{\|\Delta y_j\|_{\mathcal A}}{\lambda_j}
 \le\frac{2\|\Delta y\|}{\sqrt3\,\lambda_n}.
\end{equation}
Since $u=Q_k(y)^*b_k$, it follows from \eqref{eq:telescoping} that
\[
 \|\Delta u\|\le
 \frac{2\|\Delta y\|}{\sqrt3\,\lambda_k}
 +\frac{2\|\Delta x_{k+1}\|_{\mathcal A}}{\lambda_k}.
\]
Hence $r\|\Delta u\|\le C\|\Delta x\|$ since $r\le2\lambda_k$.

For the reverse estimate, we obtain from \eqref{eq:recover} and
the first inequality in \eqref{eq:telescoping} that
\[
 \lambda_n\|\Delta b_n\|
 \le\lambda_n\|\Delta u\|+
       \sum_{j\le n}2^{j-n}\|\Delta y_j\|_{\mathcal A}.
\]
For each $l\ge0$, the sequence
$(\|\Delta y_{n-l}\|_{\mathcal A})_{n\ge k}$ has $\ell^2$-norm
at most $\|\Delta y\|$. Writing $l=n-j$ in the sum and using
the triangle inequality in $\ell^2$, we obtain
\[
 \Big(\sum_{n\ge k}\lambda_n^2\|\Delta b_n\|^2\Big)^{1/2}
 \le \frac{2r}{\sqrt3}\|\Delta u\|
       +\sum_{l\ge0}2^{-l}\|\Delta y\|
 =\frac{2r}{\sqrt3}\|\Delta u\|+2\|\Delta y\|.
\]
Since \eqref{eq:disp} gives
\[
 \|\Delta x_n\|_{\mathcal A}
 \le C\bigl(\|\Delta y_n\|_{\mathcal A}+\lambda_n\|\Delta b_n\|\bigr)
       \qquad(n\ge k),
\]
and $x_n=y_n$ for $n<k$, we conclude that
\begin{equation}\label{eq:level}
 C^{-1}\|\Delta x\|\le\|\Delta y\|+r\|\Delta u\|
 \le C\|\Delta x\| .
\end{equation}

\step{Estimates at different heights.}Let
$r,r'\in[\lambda_k,2\lambda_k]$. If we fix $y,u$, then all
directions in \eqref{eq:recover} are independent of $r$.
Only $x_k$ can change, and \eqref{eq:disp} gives
$\|\Delta x_k\|_{\mathcal A}\le C\lambda_k|\Delta s_k|=C|r-r'|$.
If we fix $x$, then $b_j$ is fixed for every $j\ge k$
by \eqref{eq:explicitb}. Thus among the coordinates of $y$
only $y_k$ can change, with
$\|\Delta y_k\|_{\mathcal A}\le C|r-r'|$.
In \eqref{eq:inverse-direction} both $Q_{k-1}(x)$ and $b_k$
are now fixed. Hence \eqref{eq:pathstability} gives
$\|u-u'\|\le\|\Delta y_k\|_{\mathcal A}/\lambda_k$, so that
\[
 \|ru-r'u'\|\le |r-r'|+2\lambda_k\|u-u'\|
       \le |r-r'|+2\|\Delta y_k\|_{\mathcal A}.
\]
Consequently
\[
 \|\Psi(y,ru)-\Psi(y,r'u)\|+\|\Psi^{-1}(x,r)-\Psi^{-1}(x,r')\|
 \le C|r-r'|.
\]
Between any two positive heights there are only finitely many
dyadic endpoints. Subdividing at these points and summing gives
the same bound, since the lengths of the subintervals add up
to $|r-r'|$. For $\Psi(y,ru)=(x,r)$ we have
\[
 \|\Psi(y,ru)-\Psi(y,0)\|
 =\|\Psi^{-1}(x,r)-\Psi^{-1}(x,0)\|
 =\bigl(\|x-y\|^2+r^2\bigr)^{1/2}\le Cr
\]
by \eqref{eq:move}. Thus both estimates extend to height zero.

For the inverse, first vary $x$ at fixed height and then vary
the height. By \eqref{eq:level} and the preceding estimates,
\[
 \|\Psi^{-1}(x,r)-\Psi^{-1}(x',r')\|
 \le C\bigl(\|x-x'\|+|r-r'|\bigr).
\]
For $\Psi$ put $h=\min\{r,r'\}$. Compare the images of
$(y,hu)$ and $(y',hu')$ at height $h$, using the identity map
when $h=0$. The two radial increments have total length
$(r-h)+(r'-h)=|r-r'|$.
It follows that
\[
 \|\Psi(y,ru)-\Psi(y',r'u')\|
 \le C\bigl(\|y-y'\|+h\|u-u'\|+|r-r'|\bigr).
\]
This proves the required Lipschitz bound, since
\[
 \|ru-r'u'\|^2=(r-r')^2+rr'\|u-u'\|^2
 \ge (r-r')^2+h^2\|u-u'\|^2 .\qedhere
\]
\end{proof}

\subsection{Nonremovable spheres and Lipschitz graphs}\label{sec:patch}

The obstruction in Proposition~\ref{prop:obstruction} extends
along the whole of $G\cap(a+E)$. For the application to ellipsoids
we need an obstruction confined to an arbitrarily small neighborhood.
Taking $a=0$ and inverting about a point outside $E$ turns $E$
into a punctured sphere. We use the inversion argument of Ives
\cite[Lemmas~1.1 and~1.2]{Ives} as in \cite[Section~4]{Hamad}.

\begin{proposition}\label{prop:sphere}
Let $G=B_H(0,2)$. There is a sphere $\Sigma\subset G$ in a
closed subspace of $H$ of infinite dimension and infinite
codimension such that $\dist(\Sigma,\partial G)=1$ and
$G\setminus\Sigma$ is a dense subdomain of $G$. Moreover,
$G\setminus\Sigma$ admits a bi-Lipschitz homeomorphism onto a
bounded domain whose continuous extension to $G$ fails to be
open at every point of $\Sigma$.
\end{proposition}

\begin{proof}
Split $H=E\oplus_2K$ with both factors of Hilbert dimension
$\hdim H$. Take a unit vector $p\in K$, viewed as a vector of
$H$, and put $q=\Psi(p)$. Its last coordinate is $1$. Write
$e_*=(0,1)\in E\oplus_2\R$. With the inversions of
Section~\ref{sec:invert}, define
\[
 T(x)=J_q\bigl(\Psi(J_p^{-1}(x))\bigr)\quad(x\ne0),\qquad T(0)=0 .
\]
The Hilbert space identity
\[
 \|J_p(x)-J_p(z)\|=\frac{\|x-z\|}{\|x-p\|\,\|z-p\|}
\]
follows by squaring. For distinct nonzero $x,z$ write
$v=J_p^{-1}(x)$ and $w=J_p^{-1}(z)$. Applying the identity twice gives
\begin{equation}\label{eq:threefactors}
 \frac{\|T(x)-T(z)\|}{\|x-z\|}
 =\frac{\|\Psi(v)-\Psi(w)\|}{\|v-w\|}
  \frac{\|v-p\|}{\|\Psi(v)-q\|}
  \frac{\|w-p\|}{\|\Psi(w)-q\|}.
\end{equation}
Since $q=\Psi(p)$, each of the three factors lies in $[1/L,L]$.
For $x\ne0$ we also have
\[
 \|T(x)\|=\frac{1}{\|\Psi(J_p^{-1}(x))-\Psi(p)\|},
 \qquad \|J_p^{-1}(x)-p\|=\frac1{\|x\|}.
\]
Thus $L^{-1}\|x\|\le\|T(x)\|\le L\|x\|$. Together with
\eqref{eq:threefactors}, this proves that $T$ is $L^3$-bi-Lipschitz
on $H$.

Set $\Sigma=J_p(E)\cup\{0\}$. Substituting the inverse formulas
gives
\begin{align}
 \Sigma&=\{x\in E\oplus\R p:\|x+p/2\|=1/2\},\label{eq:sigma}\\
 T(H)&=\{w\in E\oplus_2\R:\|w+e_*/2\|\ge1/2\},
 \qquad T(\Sigma)=\partial T(H).\label{eq:exterior}
\end{align}
Indeed, for $x\ne0$, $p+x/\|x\|^2\in E$ precisely when
$x\in E\oplus\R p$ and $\langle x,p\rangle=-\|x\|^2$.
For $w\ne0$, the last coordinate of $q+w/\|w\|^2$ is
nonnegative precisely when $\|w\|^2+\langle w,e_*\rangle\ge0$.
Equality corresponds to the hyperplane $\Psi(E)$. Both sphere
identities include the added point $0$.

By Lemma~\ref{lem:connected}, $G\setminus(E\oplus\R p)$ is
connected and dense in $G$, and hence so is $G\setminus\Sigma$.
By \eqref{eq:exterior}, $T$ maps $H\setminus\Sigma$
homeomorphically onto the exterior of the closed ball of centre
$-e_*/2$ and radius $1/2$. In particular, $T(G\setminus\Sigma)$
is a domain and is bounded since $T(0)=0$. The unique continuous
extension of this restriction is $T|_G$. As $T(\Sigma)\subset
\partial T(H)$, none of its points is interior to $T(G)$. Finally,
by \eqref{eq:sigma} the maximum norm on $\Sigma$ is $1$, attained
at $-p$. Thus $\dist(\Sigma,\partial G)=1$.
\end{proof}

By \eqref{eq:segment}, $\Sigma\subset\cl B_{k_G}(0,\log 2)$.
Hence quasihyperbolic boundedness alone cannot replace the
covering condition in Theorem~\ref{thm:positive}.

We can now prescribe a point of nonopenness on a Lipschitz graph.
A similarity first places the sphere in the domain of the graph,
and a bi-Lipschitz change of variables then takes it onto the graph.

\begin{lemma}\label{lem:patch}
Let $G\subsetneq H$ be a domain and let $A$ be relatively closed in
$G$ such that $D=G\setminus A$ is a dense subdomain. Suppose that
$M$ is a closed linear subspace of
$H$ with $\hdim M=\mu$ and that for some $m\in M$ and $\rho>0$
there is a Lipschitz mapping $u:B_M(m,\rho)\to M^\perp$ such that
\[
 \{x+u(x):x\in B_M(m,\rho)\}\subset A .
\]
Let $G_0$ be an open neighborhood of $a=m+u(m)$ in $G$. Then
there is a bi-Lipschitz mapping $g:G\to H$ such that $g(D)$ is
a proper domain, $g(a)\in\partial g(G)$, and $g$ is open at
every point of $G\setminus(A\cap G_0)$. The bi-Lipschitz constant
is at most $L^3(1+\operatorname{Lip}u)$, where $L$ is as in
Proposition~\ref{prop:half}.
\end{lemma}

\begin{proof}
Write $M=M_0\oplus_2 M_1$ with $\hdim M_0=\hdim M_1=\mu$ and
choose a unit vector $e\in M_0$. For $0<r<\rho/4$ put
\[
 S=\{m+re+rv:v\in M_0,\ \|v\|=1\}.
\]
Then $m\in S$ and $S\subset\cl B_M(m,2r)$. Choose $r$ small
enough that $S_u=\{x+u(x):x\in S\}\subset G_0$, using
$\|x+u(x)-a\|\le2r(1+\operatorname{Lip}u)$ on $S$.

Both $E\oplus\R p$ in \eqref{eq:sigma} and $M_0$ have Hilbert
dimension $\mu$, as do their orthogonal complements. Choose an
orthogonal operator $V$ on $H$ taking $E\oplus\R p$ onto $M_0$.
Then the similarity $R(x)=m+re+2rV(x+p/2)$ takes $\Sigma$ onto $S$.
Identifying $E\oplus_2\R$ isometrically with $H$, put
\[
 P(x)=2r\,T(R^{-1}x).
\]
The factors $2r$ and $(2r)^{-1}$ cancel in the bi-Lipschitz
inequalities. Thus \eqref{eq:exterior} gives an $L^3$-bi-Lipschitz
mapping of $H$ onto the closed exterior of a ball. It takes
$S$ onto the boundary sphere and $H\setminus S$ onto the open
exterior.

Let $\pi$ be the metric projection of $M$ onto $\cl B_M(m,\rho/2)$.
It is $1$-Lipschitz. Thus $\widetilde u=u\circ\pi$ agrees with
$u$ on $S$ and $\operatorname{Lip}\widetilde u\le\operatorname{Lip}u$.
The homeomorphism of $H$ given by
\[
 Q(x+y)=x+y-\widetilde u(x),\qquad x\in M,\quad y\in M^\perp,
\]
has inverse $Q^{-1}(x+y)=x+y+\widetilde u(x)$. Hence $Q$ is
$(1+\operatorname{Lip}u)$-bi-Lipschitz and $Q^{-1}(S)=S_u$.
Put $g=(P\circ Q)|_G$. Since $P\circ Q$ maps $H\setminus S_u$
homeomorphically onto the open exterior of the ball and
$a\in S_u\subset A\cap G_0$, $g(D)$ is a proper domain and
$g$ is open off $S_u$. Each point of $g(S_u)$ lies on the
boundary sphere and hence belongs to $\partial g(G)$.
\end{proof}

\subsection{Removable ellipsoids}\label{sec:spectral}

For ellipsoids the covering condition \eqref{eq:N} is also necessary.
Indeed, on each spectral subspace separated from zero the defining
operator is bounded below. If one such subspace has Hilbert dimension
$\mu$, the ellipsoid contains a relative ball to which
Lemma~\ref{lem:patch} applies. Otherwise the spectral projections
provide the nets required in \eqref{eq:N}.

For a bounded linear operator $T$ between real Hilbert spaces, write
$|T|=(T^*T)^{1/2}$ and denote its spectral projections by
$\mathbf 1_I(|T|)$.

\begin{theorem}\label{thm:operator}
Let $Z$ and $H$ be real Hilbert spaces with $H$ infinite dimensional,
and let $T:Z\to H$ be a bounded linear operator. Suppose that
$G\subsetneq H$ is a domain, $A=G\cap T(\cl B_Z(0,1))$ is
nonempty and $D=G\setminus A$ is a dense subdomain.
Then the covering condition \eqref{eq:N} and each of the extension
properties \textup{(2)}--\textup{(4)} in Theorem~\ref{thm:affine}
for this $D$ are equivalent to the spectral condition
\begin{equation}\label{eq:spectralcriterion}
 \hdim\bigl(\mathbf 1_{[\eps,\infty)}(|T|)Z\bigr)<\hdim H
 \qquad (\eps>0).
\end{equation}
For separable $H$ this is equivalent to compactness of $T$.
\end{theorem}

\begin{proof}\label{proof:operator}
Put $B=\cl B_Z(0,1)$. Since $T(B)$ is weakly compact, $A$ is
relatively closed in $G$. The argument in the proof of Theorem~\ref{thm:affine} gives
the implications from \eqref{eq:N} to \textup{(2)} and \textup{(3)}
and from either of these to \textup{(4)}. It remains to deduce
\eqref{eq:N} from \eqref{eq:spectralcriterion} and to show that
\textup{(4)} fails when \eqref{eq:spectralcriterion} fails.

For $\eps>0$, let $P_\eps=\mathbf 1_{[\eps,\infty)}(|T|)$ and
$Z_\eps=P_\eps Z$. By the spectral theorem and $\|Tz\|=\||T|z\|$,
\begin{equation}\label{eq:spectralparts}
 \|T(I-P_\eps)\|\le\eps,\qquad
 \|Tz\|\ge\eps\|z\|\quad(z\in Z_\eps).
\end{equation}

Suppose that \eqref{eq:spectralcriterion} holds. For each $\eps>0$,
$TP_\eps(B)$ is compact if $Z_\eps$ is finite dimensional.
Otherwise its density is at most $\hdim Z_\eps<\mu$. In either
case $TP_\eps(B)$ has an $\eps$-net of cardinality less than $\mu$.
Since $P_\eps(B)\subset B$, the same set is a $2\eps$-net in $T(B)$
by \eqref{eq:spectralparts}. Thus $T(B)\in\net_\mu$, and
\eqref{eq:N} follows by heredity.

Conversely, if the dimension condition fails, choose $\eps>0$
with $\hdim Z_\eps\ge\mu$. The second bound in
\eqref{eq:spectralparts} shows that $M=T(Z_\eps)$ is closed and
that $T|_{Z_\eps}$ has a bounded inverse on $M$. Thus
$\hdim M=\hdim Z_\eps=\mu$, by equality of densities and $M\subset H$.
Choose $z_0\in B$ with $a=Tz_0\in G$ and $\|z_0\|<1$.
Such a choice is possible since a point of $B$ mapping into $G$
may be multiplied by a scalar sufficiently close to $1$ from below.
Choose
\[
 0<s<\min\{\delta_G(a),\eps(1-\|z_0\|)\}.
\]
For $v\in M$ with $\|v\|<s$, write $v=Tz$ with $z\in Z_\eps$.
Then $\|z_0+z\|\le\|z_0\|+\|v\|/\eps<1$. Consequently
\begin{equation}\label{eq:opflat}
 a+B_M(0,s)\subset G\cap T(B)=A .
\end{equation}
The density of $D$ forces $M\ne H$. We first see directly
from \eqref{eq:opflat} why the covering condition fails. Take an
orthonormal basis $(e_i)_{i\in I}$ of $M$. By \eqref{eq:segment},
the points $a_i=a+(s/2)e_i$ belong to
\[
 A\cap\cl B_{k_G}\left(a,-\log\left(1-\frac{s}{2\delta_G(a)}\right)\right).
\]
Distinct members have distance $s/\sqrt2$. No ball of radius
$s/4$ contains two of them. Every $s/4$-net of this intersection
therefore has cardinality at least $|I|=\mu$, contrary to \eqref{eq:N}.

To disprove \textup{(4)}, write $a=m+w$ with $m\in M$ and
$w\in M^\perp$. The relative ball in \eqref{eq:opflat} is the
graph of the constant mapping $x\mapsto w$ over $B_M(m,s)$.
By Lemma~\ref{lem:patch}, there
is a bi-Lipschitz mapping $g:G\to H$ such that $g(D)$ is a
domain and $g(a)\in\partial g(G)$. Thus \textup{(4)} fails.

Finally, if $H$ is separable, \eqref{eq:spectralcriterion} says
that every $Z_\eps$ is finite dimensional. Then $T$ is a norm
limit of the finite-rank operators $TP_\eps$ by
\eqref{eq:spectralparts}. Conversely, if some $Z_\eps$ contains
an orthonormal sequence, its image under $T$ is
$\sqrt{2}\eps$-separated, which precludes compactness.
\end{proof}

The same criterion applies to freely quasiconformal mappings.
Indeed, the extensions in Section~\ref{sec:open} preserve free
quasiconformality, and the counterexample given by Lemma~\ref{lem:patch}
is bi-Lipschitz, with bounded image whenever $G$ is bounded.

In the separable case the nets in \eqref{eq:N} are finite.
For a general $H$, even on a single quasihyperbolic ball, their
cardinalities need not admit a common bound less than $\dens H$.

\begin{example}\label{ex:singular}
Let $H_n=\ell^2(\aleph_n)$ for $n\ge1$ and put
\[
 Z=\Big(\bigoplus_{n\ge1}H_n\Big)_{\ell^2},\qquad
 H=Z\oplus_2\R^2,\qquad Tz=((2^{-n}z_n)_{n\ge1},0).
\]
Here $\hdim H=\aleph_\omega=\sup_n\aleph_n$. Take $G=B_H(0,2)$
and $A=T(\cl B_Z(0,1))$. The complement of $Z\oplus\{0\}$ in
$G$ is connected and dense by Lemma~\ref{lem:connected}, so
$G\setminus A$ is a dense subdomain. Each $Z_\eps$ is the sum of
the finitely many blocks with $2^{-n}\ge\eps$. Hence the extension
properties of Theorem~\ref{thm:operator} hold.

All scales can be tested on one quasihyperbolic ball. Indeed,
$\|T\|=1/2$, so \eqref{eq:segment} gives
$A\subset\cl B_{k_G}(0,\log(4/3))$. In the $n$th block, $A$
contains $2^{-n}e_i$ for every member of an orthonormal basis of
$H_n$. Their pairwise distances are $\sqrt2\,2^{-n}$. It follows that
\[
 \#\mathcal P_n\ge\aleph_n
 \quad\text{for every }2^{-n-2}\text{-net }\mathcal P_n\text{ of }A.
\]
The first block alone shows that $A$ is not compact. Taking the
supremum over all blocks and using $\dens A\le\dens H$ gives $\dens A=\aleph_\omega$. Thus neither
\eqref{eq:P} nor \eqref{eq:density} holds, although \eqref{eq:N}
holds at every scale. No cardinal smaller than $\dens H$ bounds
the required cardinalities at all scales.
\end{example}

\clearpage
\phantomsection\pdfbookmark[1]{References}{qrefs}


\begin{thebibliography}{99}
\fontsize{9.6}{11.5}\selectfont
\setlength{\itemsep}{.75pt}
\setlength{\parskip}{0pt}
\setlength{\emergencystretch}{2em}

\bibitem{AV}
P.~Alestalo and J.~\Va, \emph{\href{https://www.acadsci.fi/mathematica/Vol22/alestalo.pdf}{Uniform domains of higher order III}},
Ann. Acad. Sci. Fenn. Math. \textbf{22} (1997), 445--464.

\bibitem{BS}
Y.~Benyamini and Y.~Sternfeld, \emph{\href{https://doi.org/10.2307/2044990}{Spheres in infinite-dimensional normed spaces are Lipschitz contractible}},
Proc. Amer. Math. Soc. \textbf{88} (1983), 439--445.

\bibitem{B04}
K.~Bolibok, \emph{\href{https://doi.org/10.1090/S0002-9939-03-07150-8}{Minimal displacement and retraction problems in infinite-dimensional Hilbert spaces}},
Proc. Amer. Math. Soc. \textbf{132} (2004), 1103--1111.

\bibitem{GO}
F.~W.~Gehring and B.~G.~Osgood, \emph{\href{https://doi.org/10.1007/BF02798768}{Uniform domains and the quasi-hyperbolic metric}},
J. Analyse Math. \textbf{36} (1979), 50--74.

\bibitem{GP}
F.~W.~Gehring and B.~P.~Palka, \emph{\href{https://doi.org/10.1007/BF02786713}{Quasiconformally homogeneous domains}},
J. Analyse Math. \textbf{30} (1976), 172--199.

\bibitem{Hamad}
S.~Hamad, \emph{\href{https://hexagonmath.org/2612.01715v1}{A bi-Lipschitz homeomorphism between the unit ball and the unit sphere of a Hilbert space}},
Hexagon preprint 2612.01715v1 (2026), \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.

\bibitem{Hatcher}
A.~Hatcher, \emph{\href{https://pi.math.cornell.edu/~hatcher/AT/AT.pdf}{Algebraic Topology}},
Cambridge University Press, Cambridge, 2002.

\bibitem{HHW}
Y.~He, M.~Huang and X.~Wang, \emph{\href{https://doi.org/10.5186/aasfm.2021.4650}{Bilipschitz mappings and quasihyperbolic mappings in real Banach spaces}},
Ann. Fenn. Math. \textbf{46} (2021), 771--779.

\bibitem{HLZ24}
Y.~He, L.~Li and Q.~Zhou, \emph{\href{https://doi.org/10.4064/sm231011-19-4}{On the inverse problem for free quasiconformality in Banach spaces}},
Studia Math. \textbf{277} (2024), 151--168.

\bibitem{HVW13}
M.~Huang, M.~Vuorinen and X.~Wang, \emph{\href{https://doi.org/10.1016/j.jmaa.2013.05.046}{On the subinvariance of uniform domains in Banach spaces}},
J. Math. Anal. Appl. \textbf{407} (2013), 527--540.

\bibitem{HVW}
M.~Huang, M.~Vuorinen and X.~Wang, \emph{\href{https://doi.org/10.1007/s11785-016-0566-z}{On removability properties of $\psi$-uniform domains in Banach spaces}},
Complex Anal. Oper. Theory \textbf{11} (2017), 35--55.

\bibitem{Ives}
D.~Ives, \emph{\href{https://cmuc.karlin.mff.cuni.cz/pdf/cmuc1003/ives.pdf}{A note on Lipschitz isomorphisms in Hilbert spaces}},
Comment. Math. Univ. Carolin. \textbf{51} (2010), 427--430.

\bibitem{JS}
P.~W.~Jones and S.~K.~Smirnov, \emph{\href{https://doi.org/10.1007/BF02384320}{Removability theorems for Sobolev functions and quasiconformal maps}},
Ark. Mat. \textbf{38} (2000), 263--279.

\bibitem{KLSV14}
R.~Kl\'en, Y.~Li, S.~K.~Sahoo and M.~Vuorinen, \emph{\href{https://doi.org/10.1007/s00605-013-0576-0}{On the stability of $\varphi$-uniform domains}},
Monatsh. Math. \textbf{174} (2014), 231--258.

\bibitem{Koch}
H.~Koch, \emph{\href{https://www.math.uni-bonn.de/ag/ana/WiSe1920/V3B1_WiSe_1920/FA/notes_final.pdf}{Notes on Functional Analysis and Partial Differential Equations}},
lecture notes, Universit\"at Bonn, winter term 2019.

\bibitem{LPZ22}
Y.~Li, S.~Ponnusamy and Q.~Zhou, \emph{\href{https://doi.org/10.1017/S1446788719000582}{Sphericalization and flattening preserve uniform domains in nonlocally compact metric spaces}},
J. Aust. Math. Soc. \textbf{112} (2022), 68--89.

\bibitem{LVW15}
Y.~Li, M.~Vuorinen and X.~Wang, \emph{\href{https://doi.org/10.2298/FIL1502315L}{On John domains in Banach spaces}},
Filomat \textbf{29} (2015), 315--333.

\bibitem{RT12}
A.~Rasila and J.~Talponen, \emph{\href{https://doi.org/10.5186/aasfm.2012.3719}{Convexity properties of quasihyperbolic balls on Banach spaces}},
Ann. Acad. Sci. Fenn. Math. \textbf{37} (2012), 215--228.

\bibitem{TV}
P.~Tukia and J.~\Va, \emph{\href{https://doi.org/10.5186/aasfm.1981.0626}{Lipschitz and quasiconformal approximation and extension}},
Ann. Acad. Sci. Fenn. Ser. A I Math. \textbf{6} (1981), 303--342.

\bibitem{V69}
J.~\Va, \emph{\href{https://doi.org/10.1512/iumj.1970.19.19006}{Removable sets for quasiconformal mappings}},
J. Math. Mech. \textbf{19} (1969), 49--51.

\bibitem{V88}
J.~\Va, \emph{\href{https://doi.org/10.2748/tmj/1178228081}{Uniform domains}},
Tohoku Math. J. (2) \textbf{40} (1988), 101--118.

\bibitem{V90}
J.~\Va, \emph{\href{https://www.acadsci.fi/mathematica/Vol15/vol15pp355-379.pdf}{Free quasiconformality in Banach spaces I}},
Ann. Acad. Sci. Fenn. Ser. A I Math. \textbf{15} (1990), 355--379.

\bibitem{V91}
J.~\Va, \emph{\href{https://www.acadsci.fi/mathematica/Vol16/vol16pp255-310.pdf}{Free quasiconformality in Banach spaces II}},
Ann. Acad. Sci. Fenn. Ser. A I Math. \textbf{16} (1991), 255--310.

\bibitem{V92}
J.~\Va, \emph{\href{https://www.acadsci.fi/mathematica/Vol17/vol17pp393-408.pdf}{Free quasiconformality in Banach spaces III}},
Ann. Acad. Sci. Fenn. Ser. A I Math. \textbf{17} (1992), 393--408.

\bibitem{V99}
J.~\Va, \emph{\href{https://doi.org/10.4064/-48-1-55-118}{The free quasiworld. Freely quasiconformal and related maps in Banach spaces}},
Banach Center Publ. \textbf{48} (1999), 55--118.

\bibitem{V05}
J.~\Va, \emph{\href{https://www.acadsci.fi/mathematica/Vol30/vaisala.pdf}{Hyperbolic and uniform domains in Banach spaces}},
Ann. Acad. Sci. Fenn. Math. \textbf{30} (2005), 261--302.

\bibitem{VGR}
S.~K.~Vodop'yanov, V.~M.~Gol'dstein and Yu.~G.~Reshetnyak, \emph{\href{https://doi.org/10.1070/RM1979v034n01ABEH002871}{On geometric properties of functions with generalized first derivatives}},
Russian Math. Surveys \textbf{34} (1979), no.~1, 19--74.

\bibitem{ZLR21}
Q.~Zhou, Y.~Li and A.~Rasila, \emph{\href{https://doi.org/10.1007/s00605-021-01554-4}{A note on \Va's problem concerning free quasiconformal mappings}},
Monatsh. Math. \textbf{196} (2021), 607--616.

\bibitem{ZP23}
Q.~Zhou and S.~Ponnusamy, \emph{\href{https://doi.org/10.4064/sm210825-7-3}{Gromov hyperbolicity in the free quasiworld. I}},
Studia Math. \textbf{268} (2023), 23--49.

\bibitem{ZR21}
Q.~Zhou and A.~Rasila, \emph{\href{https://doi.org/10.4064/sm191215-22-10}{Quasim\"obius invariance of uniform domains}},
Studia Math. \textbf{261} (2021), 1--24.
\end{thebibliography}
\end{document}